\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\title[Odd-order and simple critical zeros of $\mathrm{GL}_2$ $L$-functions]{Odd-order and simple critical zeros of $\mathrm{GL}_2$ $L$-functions}
\author[Axiom Math]{Axiom Math\\Lead Investigator: Jesse Thorner}
\hypersetup{pdftitle={Odd-order and simple critical zeros of GL(2) L-functions},
 pdfauthor={Axiom Math}, pdfkeywords={automorphic L-functions, critical zeros, simple zeros, mollification, shifted convolution, Weil's explicit formula}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\ract}{\mathsf{R}}
\newcommand{\levwt}{\mathsf{w}}
\DeclareMathOperator{\coeff}{coeff}
\DeclareMathOperator{\Orb}{Orb}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ntr}{\overline{tr}}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\cond}{cond}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\begin{document}
\begin{abstract}
We prove that for every fixed unitary cuspidal automorphic representation of $\mathrm{GL}_2$ over $\mathbb Q$, the lower limiting proportion of distinct odd-order zeros on the critical line is greater than $9.07213672\%$ and the lower limiting proportion of simple zeros on that line is greater than $2.240743011\%$. This is the first time that a positive proportion of the nontrivial zeros of a $\mathrm{GL}_2$ $L$-function lie on the critical line and are simple. The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

The classical problem of locating zeros of an $L$-function on the critical line has a second aspect: determining how many of those zeros are simple. The functional equation pairs zeros across the line and makes the completed function real on the line after multiplication by a phase. A critical-line zero therefore changes the sign of this real function precisely when it has odd order. This is the distinction behind the two counts we study. A zero of order three contributes to sign changes just as a simple zero does, even though it counts only toward the first of our two bounds. Levinson's method~\cite{Levinson} supplies an argument for the odd-order count. To obtain a bound for simple zeros, we treat the odd-order count as additional information in a separate application of Weil's explicit formula.

\subsection{Odd-order zeros and simple zeros}

Let $\pi$ be a fixed unitary cuspidal automorphic representation of $\mathrm{GL}_2(\mathbb A_{\mathbb Q})$, where $\mathbb A_{\mathbb Q}$ is the ring of adeles of $\mathbb Q$. Write $\widetilde\pi$ for its contragredient and $\Lambda(s,\pi)$ for the completed standard $L$-function in unitary normalization, so that its critical line is $\Re s=1/2$. Let $N_\pi(X)$ count all its zeros with $0<\Im s\le X$, with multiplicity. In the same height range let $O_\pi(X)$ count distinct critical-line zeros of odd order and let $S_\pi(X)$ count simple critical-line zeros.

\begin{theorem}\label{thm:main}
For every such $\pi$,
\begin{equation}\label{eq:main-proportions}
 \liminf_{X\to\infty}\frac{O_\pi(X)}{N_\pi(X)}>0.0907213672,
 \qquad
 \liminf_{X\to\infty}\frac{S_\pi(X)}{N_\pi(X)}>0.02240743011.
\end{equation}
The first inequality also holds if its numerator counts all critical-line zeros with multiplicity.
\end{theorem}

The theorem applies to holomorphic and Maa\ss{} newforms of every level and nebentypus, including dihedral forms. We prove the bounds on dyadic intervals first and deduce the stated form in Section~\ref{sec:final}. Since the reflection in the functional equation preserves the ordinate rather than negating it, the corresponding result for absolute heights is best expressed using the contragredient.

\begin{corollary}\label{cor:both-heights}
Both strict bounds in Theorem~\ref{thm:main} also hold when all three counts are taken over $0<|\Im s|\le X$.
\end{corollary}

\begin{proof}
By unitarity, conjugation identifies the negative-ordinate zeros of $\Lambda(s,\pi)$ with the positive-ordinate zeros of $\Lambda(s,\widetilde\pi)$, preserving multiplicities and the critical line. Apply Theorem~\ref{thm:main} to both representations. For either numerator, choose a constant strictly between the stated bound and the smaller of the two lower limits. The two one-sided inequalities with that constant hold for all sufficiently large $X$, so they hold after the numerators and denominators are added.
\end{proof}

\subsection{Two estimates for the mollified second moment}

A mollifier is a short Dirichlet sum that approximates the reciprocal of the $L$-function in a mean-square estimate. Here the integer frequencies are weighted by sums over the primes dividing their indices. Let $M$ be the length parameter. We also use rational frequencies $m/\mathfrak q$ with $m\mathfrak q\le M$, where $\mathfrak q$ has at most two distinct prime factors. The moment with two independent complex shifts gives the mean squares of differential polynomials by differentiation. We may take $M$ to be any fixed power of $2T$ with exponent strictly between $0$ and $1/4$.

\begin{theorem}\label{thm:intro-moment}
Use the finite-order central-character normalization of Section~\ref{sec:normalization}. Fix $0<\xi<1/8$ and $R>0$, and take $M=(2T)^{2\xi}$. Let $\psi$ be the sum of the integer and fractional pieces defined in Section~\ref{sec:mollifier}, with the support restrictions there and with the admissible smooth mollifier functions fixed. Let $W_T$ be the smooth height weight of that section. Put $\sigma_0=1/2-R/(2\log 2T)$ and
\[
 \mathfrak M(a,b)\coloneqq\frac1T\int_{\mathbb R}W_T(t)|\psi(\sigma_0+it)|^2
 L\Bigl(\frac12+it+\frac{a}{\log M},\pi\Bigr)
 L\Bigl(\frac12-it+\frac{b}{\log M},\widetilde\pi\Bigr)\,dt.
\]
Uniformly on $|a+R\xi|,|b+R\xi|\le R\xi/4$, the moment $\mathfrak M(a,b)$ is the sum of the two diagonal main terms, with error $o(1)$. The sum is
\begin{equation}\label{eq:intro-shift}
 \frac{F_{\mathfrak w}(a,b)-e^{-(a+b)/\xi}F_{\mathfrak w}(-b,-a)}{a+b},
\end{equation}
where $F_{\mathfrak w}$ is the integral functional of the smooth mollifier weights defined in Section~\ref{sec:mollifier}.
\end{theorem}

The off-diagonal terms admit a power saving throughout the range $\xi<1/8$. The following bound quantifies that part of the moment estimate.

\begin{proposition}\label{prop:intro-offdiag}
For the same mollifier, height weight, and shift range as in Theorem~\ref{thm:intro-moment}, and for every $\varepsilon>0$, the unnormalized off-diagonal contribution in each of the two approximate-functional-equation sums is
\[
 O_{\pi,\varepsilon}\bigl(T^{1/2+\varepsilon}(M^2+T^\theta M^{2-4\theta})\bigr),
 \qquad \theta=7/64,
\]
uniformly on the shift range, with the mollifier weights fixed.
\end{proposition}

Theorem~\ref{thm:offdiag} gives the bound as a sum of absolute values over reduced frequencies. Before adding $\varepsilon$, the two exponents of $T$ are $1/2+4\xi$ and $1/2+\theta+4\xi(1-2\theta)$, both strictly less than one. Choosing $\varepsilon$ smaller than both savings and dividing by $T$ makes the off-diagonal contribution uniformly $o(1)$. Separately, the proof of Proposition~\ref{prop:main-term} evaluates the two diagonal terms uniformly on the same shift bidisc. Together these estimates give Theorem~\ref{thm:intro-moment}. For the weights used in Theorem~\ref{thm:main}, Proposition~\ref{prop:cap} bounds the differentiated mean square explicitly.

The exceptional spectrum consists here of the cuspidal components with Laplace eigenvalue $1/4-\mathfrak s_j^2$ for $\mathfrak s_j>0$. For the off-diagonal estimate we need a bound for the projection of a product of two rescaled vectors onto these components. The gain comes from averaging the products, whose levels vary even though the original representation is fixed.

\begin{proposition}\label{prop:intro-exceptional}
Consider the product vectors in Section~\ref{sec:exceptional} with level $q$ in a range $B<q\le 2B$, where $B\ge1/2$. For each coprime pair $(\mathfrak a,\mathfrak b)$ indexing such a product, write $\Psi_{\mathfrak a,\mathfrak b}$ for the product and $\pr_j$ for the orthogonal projection onto an exceptional cuspidal copy at its level. For every nonnegative weight family $\levwt=(\levwt_{\mathfrak a,\mathfrak b})$ and every $\varepsilon>0$,
\begin{equation}\label{eq:intro-exceptional}
 \sum_{\mathfrak a,\mathfrak b} \levwt_{\mathfrak a,\mathfrak b}
   \sum_{j\ \mathrm{exc}} B^{\mathfrak s_j}\|\pr_j\Psi_{\mathfrak a,\mathfrak b}\|_2^2
 \ll B^{1/2+\varepsilon}\|\levwt\|_2.
\end{equation}
The projection norms use invariant probability measure. The right-hand norm is the Euclidean norm of the weights.
\end{proposition}

This is the case of Sobolev order zero of Theorem~\ref{thm:exc}. That theorem also bounds the differentiated projections needed in the shifted-convolution expansion. The implied constants depend polynomially on finitely many norms of the original vectors.

\subsection{From odd order to simplicity}

A positive proportion of odd-order zeros supplies information on multiplicities even before one knows how many of these zeros are simple. A nonsimple odd-order zero has multiplicity at least three, whereas a distinct off-line pair accounts for at least two zeros. To use this difference, we restrict Weil's Hermitian form to a finite space of Fourier modes. Let $\mathcal N,\mathcal O,\mathcal S$ denote the total, distinct odd-order critical, and simple critical counts on $T\le\Im s\le 2T$, respectively.

\begin{proposition}\label{prop:intro-index}
For the compression $G_0$ of Weil's form defined in Section~\ref{sec:index}, the number of positive eigenvalues is at most
\begin{equation}\label{eq:intro-index}
 \mathcal S+\tfrac12(\mathcal N-\mathcal O)+o(\mathcal N).
\end{equation}
Let $n_0$ count the distinct nonsimple critical zeros plus the distinct off-line pairs $\{\rho,1-\bar\rho\}$ in the enlarged height interval $[T-\sqrt T,2T+\sqrt T]$. Write $n_+(G_0)$ for the number of positive eigenvalues, counted with multiplicity. After discarding the largest $\min\{n_0,n_+(G_0)\}$ positive eigenvalues, both the number and the sum of the remaining positive eigenvalues are at most $\mathcal S+o(\mathcal N)$.
\end{proposition}

This is Lemma~\ref{lem:index}. The gain from $\mathcal O$ in \eqref{eq:intro-index} reflects a count with multiplicity in $\mathcal N$ and without multiplicity in $\mathcal O$. The trace calculation supplies a lower bound in the opposite direction. Proposition~\ref{prop:explicit} writes the compressed form as an archimedean term and a sum of restricted prime-power translations, up to a vanishing error in operator norm. The following consequence of Proposition~\ref{prop:rule} describes the trace calculation for that sum.

\begin{proposition}\label{prop:intro-trace}
For the products in Proposition~\ref{prop:rule}, normalize the trace by
\[
 \ntr\coloneqq\mathfrak d^{-1}\tr,\qquad
 \mathfrak d\coloneqq\frac{T\alpha\log T}{2\pi},\qquad 0<\alpha<1.
\]
First take $T\to\infty$ at fixed smooth data and fixed $\alpha$. At this
stage the path integrals retain the smooth row weights and the Fourier
factor from Section~\ref{sec:trace}. Next let the two smooth window
functions tend to one and the restriction cutoffs tend to their indicators.
Finally let $\alpha\uparrow1$. The following rule gives the normalized
trace in these successive limits.

For the limiting trace calculation, expand each product linearly into
words in the translations, the multiplication operators and the identity.
Represent $G_0$ by $2I+WK_1W$, where $WK_1W$ is the unrestricted
translation matrix of Section~\ref{sec:explicit}. The replacement of the
archimedean term by $2I$ is a rule for these trace limits. Only pairings
of translation steps of opposite sign and equal magnitude contribute.
A multiplication has step zero and imposes its restriction on the current
position without entering a pair. The identity neither moves nor restricts
the path.

For each pairing let $s_i$ be the signed first step of its $i$-th pair.
Let $\Delta$ be the maximum minus the minimum of the partial sums, including
zero and the extra positions imposed by the restrictions. Write
$(u)_+\coloneqq\max\{u,0\}$ for the positive part of a real number $u$.
The contribution of the pairing, before multiplying by the coefficient of
the word, is
\[
 \int(1-\Delta)_+\prod_i |s_i|\,ds_i,
\]
where the variables run over the permitted step intervals. The identity's
empty pairing contributes one, in agreement with $\ntr I\to1$ because
the compression uses $\mathfrak d+O(1)$ Fourier modes. Thus the archimedean
term alone has limiting normalized trace two.
\end{proposition}

The trace limits yield a criterion in terms of three statistics. Form the test matrices $\mathcal Y$ and $\mathcal J_1$ from fixed real coefficients $c_0,\ldots,c_{40}$ with $c_2>0$, as in Section~\ref{sec:trace}. In particular, $c_{19}$ is the coefficient of $G_0$ in $\mathcal J_1$. In the successive limits of Proposition~\ref{prop:intro-trace}, let $\kappa_1$ be the limiting normalized trace of $2\mathcal Y-\mathcal Y^2$, and let $\kappa_2,\kappa_3$ be the limiting normalized mean and variance of $\mathcal J_1$, as defined in Section~\ref{sec:orbits}.

\begin{proposition}\label{prop:intro-transfer}
Suppose $\liminf_{T\to\infty}\mathcal O/\mathcal N\ge\kappa_0$. Let $0<s_0<1/4$ and $2/3\le v_0<1$ with $c_{19}\le v_0$. If $\kappa_2>0$ and
\begin{equation}\label{eq:intro-transfer}
 \kappa_2+\sqrt{(1/(2s_0)-1)\kappa_3}<v_0+c_{19},
 \qquad
 \kappa_1>1-\kappa_0+2s_0v_0(2-v_0),
\end{equation}
then $\liminf_{T\to\infty}\mathcal S/\mathcal N>s_0$.
\end{proposition}

The variance $\kappa_3$ is nonnegative. The first inequality of \eqref{eq:intro-transfer} is therefore equivalent to requiring a positive gap $v_0+c_{19}-\kappa_2$ whose square exceeds $(1/(2s_0)-1)\kappa_3$. Together with $\kappa_2>0$ and the second inequality, these are precisely the hypotheses of Proposition~\ref{prop:tests}. In Section~\ref{sec:final} we take $\kappa_0$ from the odd-order estimate and verify the strict trace comparisons.

\subsection{Method of proof}

The odd-order bound comes from the change of argument of a differential polynomial $\mathcal A$ in the completed $L$-function. On the critical line its real part is a nonzero real multiple of the completed function made real by a constant phase. On each nonvanishing straight piece between sign changes or indentations around zeros of $\mathcal A$, the values of $\mathcal A$ lie in a closed half-plane. A continuous branch of its argument on that piece therefore takes values in an interval of length $\pi$. The left semicircular indentations contribute nonpositively as their radii shrink, as in Lemma~\ref{lem:crossings}. Littlewood's lemma then bounds the remaining change of argument by a mollified mean square.

The diagonal of that mean square distinguishes primes that occur on only one side from primes shared by both sides. This distinction determines which terms factor and which give covariances. Away from the diagonal, the exceptional spectrum is the part for which an estimate at each level would lose too much. A product correlation can instead be written as a Hecke pairing at a fixed level. Averaging the Hecke eigenvalues controls translated vectors whose projection onto the rotation-invariant line detects the exceptional contribution.

In Weil's form a critical zero contributes a positive semidefinite
form of rank at most one. An off-line pair contributes at most one
positive direction, even when both zeros are simple. We discard the
largest positive eigenvalues up to the combined count of distinct
nonsimple critical zeros and distinct off-line pairs. The sum of the
positive eigenvalues in the remaining spectral tail is then at most
the number of simple critical zeros in the enlarged height interval.

We use the explicit formula to compute the traces on the arithmetic
side of this comparison. In the leading terms, opposite translations
at the same prime cancel in pairs, so the entire path returns to its
starting point. The spatial restrictions determine which starting
points are allowed, while the Fourier multiplier imposes a separate
frequency cutoff. The same restricted operators give a new Hermitian
form by taking a congruence of the original form and subtracting a
positive semidefinite term. Section~\ref{sec:trace} gives the matrices
for both operations.
The mean and variance bound the relevant trace on the subspace spanned
by the remaining positive eigenvectors of the original form.

\subsection{Relation to previous work}

Levinson~\cite{Levinson} proved that more than one third of the zeros of the Riemann zeta function are on the critical line. Conrey~\cite{Conrey} raised that proportion to more than two fifths. In degree two, Hafner proved positive critical-line proportions for holomorphic and Maa\ss{} forms of level one~\cite{Hafner83,Hafner87}. Bernard~\cite[Corollary~1]{Bernard} obtained a proportion of at least $2.97\%$ for holomorphic newforms of even weight, squarefree level, and trivial nebentypus. For holomorphic and Hecke--Maa\ss{} newforms of arbitrary level with trivial nebentypus, Andersen and Thorner~\cite[Theorem~1.1]{AT} obtained a proportion greater than $6.96\%$ unconditionally and greater than $8.96\%$ under the generalized Ramanujan conjecture. Their shifted second moment~\cite[Theorem~3.1]{AT} uses an inverse-coefficient mollifier of length $T^\nu$ with $\nu<1/4-\theta/2$, where $\theta$ is an admissible Ramanujan exponent.

The shifted-convolution decomposition is due to Blomer and Harcos~\cite[Theorem~2]{BH}, with the corrections in~\cite{BHerr}. Zacharias~\cite[Section~4.2]{Zacharias} expresses a period as a Hecke pairing by regrouping its translated factors. The fixed-level correlation identity uses the same principle. We use the level-averaged large sieve of Deshouillers and Iwaniec~\cite[Theorem~7]{DI} in Pascadi's formulation with a common real phase~\cite[Theorem~J and (3.34)--(3.35)]{Pascadi}. This sieve estimates linear combinations of exceptional Fourier coefficients. The projection estimate here concerns instead the Sobolev norms of projections of the rescaled products. Both kinds of estimate enter the off-diagonal argument, in different places.

For simplicity, Booker, Cho and Kim~\cite[Theorem~1.1]{BCK} proved that each cuspidal $\mathrm{GL}_2$ $L$-function over $\mathbb Q$ has infinitely many simple zeros, without a critical-line condition. Alp\"oge and Furman~\cite[Theorems~A and~B]{AF} used a finite compression of Weil's form~\cite{Weil} to prove unconditional proportions of simple critical zeros for the zeta function and fixed primitive Dirichlet $L$-functions.

For the Riemann zeta function, Lamzouri~\cite[Theorem~1.1]{Lamzouri} gave a different unconditional proof that more than $67.25\%$ of the nontrivial zeros are simple and on the critical line, with all zeros counted with multiplicity in the denominator. He replaced the finite-dimensional matrix argument by a Hilbert space inequality and applied the unconditional form of Montgomery's pair correlation theorem due to Baluyot, Goldston, Suriajaya, and Turnage-Butterbaugh. His argument also shows that more than $88.76\%$ of the zeros are simple or lie on the critical line, or both. In the degree-two setting here, we instead use the odd-order bound from the mollified mean square together with several trace estimates for the compressed form.

For Theorem~\ref{thm:main}, we use degree-ten weights with rational coefficients for the integer-frequency piece of the mollifier. We certify the stated bounds by enclosing the mean square and computing the trace integrals and scalar comparisons with explicit error bounds.

The counts in Theorem~\ref{thm:main} and their dyadic counterparts refer to zeros of the completed function $\Lambda(s,\pi)$. Sections~\ref{sec:normalization} and~\ref{sec:crossings} fix the normalization and reduce the odd-order bound to a mean square. Sections~\ref{sec:index}--\ref{sec:orbits} derive the trace criterion for simplicity, and Sections~\ref{sec:mollifier}--\ref{sec:exceptional} establish the mollified moment. Section~\ref{sec:final} combines these estimates with the numerical inequalities. The appendices give the arithmetic for the mean-square bound, the trace limits, and the scalar comparisons.
\section{Normalization and reduction to dyadic intervals}\label{sec:normalization}

We fix the unitary normalization of the completed $L$-function and reduce Theorem~\ref{thm:main} to counts on intervals $[T,2T]$.

A twist by $|\det|^{iu}$, with $u$ fixed and real, translates the ordinates of the zeros by a fixed constant. It also adds $2u$ to the exponent of the unitary power defining the restriction of the central character $\omega_\pi$ to the positive reals. We choose $u$ so that this restriction is trivial, and hence may assume that $\omega_\pi$ has finite order. The bound for zeros in intervals of bounded length below shows that the translation does not affect the limiting proportions.

Let $\widetilde\pi$ be the contragredient, let $\mathfrak{q}_\pi$ be the conductor, and let $\mu_1,\mu_2$ be the archimedean parameters. We write
\[
 A_\pi(s)\coloneqq\mathfrak{q}_\pi^{s/2}\prod_{j=1}^2
 \pi^{-(s+\mu_j)/2}\Gamma\Bigl(\frac{s+\mu_j}2\Bigr),
 \qquad \Lambda(s,\pi)\coloneqq A_\pi(s)L(s,\pi).
\]
By Godement and Jacquet~\cite[Theorem~13.8]{GJ}, the completed function is entire and bounded in every fixed vertical strip. It satisfies the functional equation
\begin{equation}\label{eq:completion-fe}
 \Lambda(s,\pi)=\epsilon_\pi\Lambda(1-s,\widetilde\pi)
 =\epsilon_\pi\overline{\Lambda(1-\bar s,\pi)},
 \qquad |\epsilon_\pi|=1,
\end{equation}
where the second equality uses unitarity. The series $L(s,\pi)=\sum_{n\ge1}\lambda_\pi(n)n^{-s}$, normalized by $\lambda_\pi(1)=1$, converges absolutely for $\Re s>1$~\cite[Theorem~2.1(1)]{Lagarias}. On a sufficiently far right half-plane, absolute convergence and Stirling's formula give
\[
 |\Lambda(s,\pi)|\le\exp\bigl(O_\pi((1+|s|)\log(2+|s|))\bigr).
\]
The functional equation~\eqref{eq:completion-fe} gives the same bound on the reflected half-plane. Boundedness in the intervening strip then gives order at most one, as in~\cite[proof of Theorem~2.1(6)]{Lagarias}. Every zero $\rho$ of $\Lambda(s,\pi)$ satisfies $0<\Re\rho<1$ by~\cite[Theorem~2.1(3)]{Lagarias}.

The uncompleted function $L=\Lambda/A_\pi$ is entire because $1/A_\pi$ is entire. To obtain polynomial growth on a fixed vertical strip, enclose it between fixed edges $\sigma_-<0$ and $\sigma_+>1$. Absolute convergence bounds $L$ on the right edge. On the left edge the gamma products in the functional equation have the same exponential factors in absolute value, so Stirling's formula gives
\begin{equation}\label{eq:completion-ratio}
 \left|\frac{\overline{A_\pi(1-\bar s)}}{A_\pi(s)}\right|
 \ll_\pi (1+|t|)^{1-2\sigma_-}
 \qquad(s=\sigma_-+it,\quad |t|\ \text{large}).
\end{equation}
Thus $L$ has polynomial growth on the left edge as well. Throughout the strip, boundedness of $\Lambda$ and Stirling's formula for $1/A_\pi$ give $|L(\sigma+it,\pi)|\le\exp(O(1+|t|))$ uniformly. Choose $d_0<\sigma_-$ and an integer $m$ large enough that $L(s,\pi)/(s-d_0)^m$ is bounded on both edges. At each fixed $\eta>0$, multiply the quotient by $e^{\eta s^2}$ and apply the maximum principle on growing rectangles. The horizontal bounds tend to zero because the Gaussian decay dominates the exponential growth, and the bounds on the vertical edges remain bounded as $\eta\downarrow0$. Letting $\eta\downarrow0$ proves the polynomial bound for $L$. Cauchy's formula on a slightly larger strip gives a polynomial bound for each fixed derivative.

We use the Kim--Sarnak exponent $\theta=7/64$~\cite[Appendix~2]{Kim}.
The local bound of Blomer and Brumley~\cite[Theorem~1, $n=2$, and (1.1)]{BB}
applies at every place for arbitrary unitary central character. In particular,
the inverse roots of the local Euler factors have modulus at most $p^\theta$,
with zero roots allowed, and $\Re\mu_j\ge-\theta$.

The Rankin--Selberg $L$-function $L(s,\pi\times\widetilde\pi)$ has a simple
pole at $s=1$~\cite[\S~0.1]{JPSS}. See also the discussion following
Theorem~(4.8) in~\cite[\S~4, p.~554]{JS}. We use the Gelbart--Jacquet adjoint lift
$\Ad\pi$, which is cuspidal in the absence of a nontrivial self-twist
by~\cite[Theorem~9.3]{GelbartJacquet}. In the dihedral case the nontrivial
self-twist gives an isobaric, noncuspidal lift as described
in~\cite[\S~3.7]{GelbartJacquet}.

For the rest of the paper, let $\mathcal N$, $\mathcal O$ and $\mathcal S$ denote the counts corresponding to $N_\pi(X)$, $O_\pi(X)$ and $S_\pi(X)$, restricted to $T\le\Im s\le2T$. The argument principle gives
\begin{equation}\label{eq:RvM}
 \mathcal N=\frac1\pi\Delta_T^{2T}\arg A_\pi(1/2+it)+O_\pi(\log T)
 =\frac{T\log T}{\pi}+O_\pi(T).
\end{equation}
For the contour, choose a fixed right edge where absolute convergence gives $|L(s,\pi)-1|<1/2$, and take the reflected left edge. By the functional equation the two vertical changes of argument agree in the positive orientation. On the right edge the contribution of $L$ is bounded, and Stirling's formula gives the displayed change from $A_\pi$ on the critical line up to $O_\pi(\log T)$. The horizontal changes of argument of $L$ are $O_\pi(\log T)$ by Jensen's formula, as in Section~\ref{sec:crossings}; Stirling's formula gives the corresponding bound for $A_\pi$.

Jensen's formula on fixed disks centered on the right edge, using $|L-1|<1/2$ at the centre and polynomial growth on the disks, bounds the number of zeros in each interval of unit height at ordinate of size $T$ by $O_\pi(\log T)$. Thus the same estimate~\eqref{eq:RvM} holds for closed endpoints even if the contour has to be moved off zero ordinates. Shifting the ordinates or the endpoints by at most $\delta$ changes each count by $O_\pi((1+\delta)\log T)$, by covering the endpoint strips with intervals of unit height. Finally, if the lower limit of either dyadic ratio is strictly greater than a given bound, choose an intermediate constant that holds for all sufficiently large $T$. Summing the resulting inequalities over disjoint half-open dyadic intervals down to a fixed height gives the same intermediate constant for the full counts, up to a bounded initial count. The estimates for unit intervals justify the use of half-open intervals. This proves the reduction to dyadic intervals for both ratios in Theorem~\ref{thm:main}.

\section{Reduction to a mollified mean square}\label{sec:crossings}

We use the argument of a differential polynomial on the critical line to bound $\mathcal O$ from below by a mollified mean square, following Levinson~\cite{Levinson} and Conrey~\cite{Conrey}.

Fix $0<\xi<1/8$ and $R>0$, and set
\[
 M\coloneqq(2T)^{2\xi},\qquad \ell\coloneqq\log M,
 \qquad \sigma_0\coloneqq\frac12-\frac{R}{2\log 2T}.
\]
Define the coefficients $\mu_\pi(n)$ by $1/L(s,\pi)=\sum_{n\ge1}\mu_\pi(n)n^{-s}$ for $\Re s>1$. At an unramified prime $p\nmid\mathfrak q_\pi$, the values at $1,p,p^2$ are $1,-\lambda_\pi(p),\omega_\pi(p)$, and the values at higher powers vanish. Let $\psi$ be the finite Dirichlet polynomial of Section~\ref{sec:mollifier}. Put $\Xi(s)\coloneqq\epsilon_\pi^{-1/2}\Lambda(s,\pi)$, with either square root, so that $\Xi$ is real on the critical line. We use the function
\[
 \mathcal A(s)\coloneqq Q\Bigl(\frac12-\frac{\partial_s}{2\log 2T}\Bigr)\Xi(s),
\]
where $Q$ is the real polynomial of Section~\ref{sec:final}, with $Q(0)=1$ and $Q(x)+Q(1-x)=2c_*$ for a constant $c_*\ne0$. The latter identity makes $Q(1/2+u)-c_*$ odd in $u$. On the critical line, $\Xi^{(j)}(1/2+it)=i^{-j}(d/dt)^j\Xi(1/2+it)$, so the odd derivatives contribute only to the imaginary part. In particular, $\Re\mathcal A=c_*\Xi$ there.

\begin{lemma}\label{lem:crossings}
On the segment $T\le t\le2T$ of the critical line, the upward change of argument of $\mathcal A$ is at most $\pi(1+\mathcal O)$. At interior zeros of $\mathcal A$ the change is defined using shrinking left semicircular indentations, and at zero endpoints it is defined by straight one-sided limits.
\end{lemma}

\begin{proof}
Let $s_1,\ldots,s_r$ be the distinct interior zeros of $\mathcal A$ on the segment, of orders $m_1,\ldots,m_r$. Split the straight portions at every interior sign change of $\Xi$ that is not already at an indentation. On each resulting piece, $\Re\mathcal A=c_*\Xi$ has constant weak sign and $\mathcal A$ does not vanish in the interior. The argument therefore has a branch taking values in an interval of length $\pi$, and its change is at most $\pi$.

At a zero $s_{\mathrm z}$ of order $m$, write $\mathcal A(s)=(s-s_{\mathrm z})^ma(s)$ with $a(s_{\mathrm z})\ne0$. This factorization gives finite one-sided limits of the argument along the straight line. At a zero endpoint there is no semicircle. At an interior zero the angle of $s-s_{\mathrm z}$ decreases by $\pi$ along the left semicircle traversed upwards, so the contribution is $-m\pi+o(1)$ as the radius shrinks. Only odd-order zeros of $\Xi$ can change its sign. There are therefore at most $1+r+\mathcal O$ straight pieces, yielding a total change at most
\[
 \pi(1+r+\mathcal O)-\pi\sum_{j=1}^r m_j\le\pi(1+\mathcal O).
\]
\end{proof}

Define $G\coloneqq\mathcal A/(\epsilon_\pi^{-1/2}A_\pi)$. We choose $T_1\in(T,T+1)$ and $T_2\in(2T-1,2T)$ off the zero ordinates of the finitely many functions involved. Fix a sufficiently large right abscissa $\sigma_1$, and let $N_G$ count the zeros of $G$, with multiplicity, in the rectangle $1/2\le\Re s\le\sigma_1$, $T_1\le\Im s\le T_2$, including its left edge. The argument principle gives
\begin{equation}\label{eq:levinson}
 \mathcal O\ge\mathcal N-2N_G-O_{\pi,\sigma_1}(\log T).
\end{equation}

We first give the estimates for the noncritical sides of the rectangle. On the right edge, for $T\le t\le2T$, Stirling's formula and absolute convergence give
\[
 G(s)=1+O_\pi(2^{-\sigma_1/2})+o_{\sigma_1}(1),
 \qquad (G\psi)(s)=1+O_\pi(2^{-\sigma_1/2})+o_{\sigma_1}(1),
\]
with all other parameters fixed. Indeed, conjugation by multiplication by $A_\pi$ replaces $1/2-\partial_s/(2\log 2T)$ by
\[
 -\frac{\partial_s}{2\log 2T}+\frac12-\frac{(A_\pi'/A_\pi)(s)}{2\log 2T}.
\]
At the heights under consideration, the sum of the last two terms and each of its fixed normalized derivatives are $O(1/\log T)$ on the required strips. Iterating the product rule therefore writes $G$ as $Q(-\partial_s/(2\log 2T))L(s,\pi)$ plus a linear combination of $(\partial_s/\log T)^jL(s,\pi)$ with coefficients $O(1/\log T)$. The constant term of the principal Dirichlet series is one, and the nonconstant terms of $L$ and its fixed derivatives are $O(2^{-\sigma_1/2})$ by absolute convergence. For the integer part of $\psi$ the same estimate follows from the uniform bound in $m$ for the bracket in its definition. The fractional part tends to zero on the right edge as explained in Section~\ref{sec:mollifier}.

For the horizontal bounds, apply Jensen's formula to $(f(z+it)+\overline{f(\bar z+it)})/2$ on the disc $|z-\sigma_1|\le\sigma_1+3$, for $t=T_1,T_2$ and $f=G,G\psi$. At the centre the value is at least $1/2$ for sufficiently large $\sigma_1$ and $T$. On the disc the maximum is polynomial in $T$ by Stirling's formula, Cauchy's formula for derivatives, and the polynomial bound for the sum of absolute values of the coefficients of $\psi$. Jensen's formula bounds the number of zeros on the concentric disc of radius $\sigma_1+2$ by $O_{\sigma_1}(\log T)$. On the real segment, these zeros count the possible sign changes of the real part of $f$. Between consecutive zeros the argument of $f$ changes by at most $\pi$, so its change from the right edge to any point of the segment is $O_{\sigma_1}(\log T)$. The same argument for $L$, with larger fixed radii if necessary, gives the horizontal bound used in Section~\ref{sec:normalization}.

To obtain~\eqref{eq:levinson}, indent the left edge into the half-plane $\Re s<1/2$ at each of its zeros, and shrink the radii at fixed $T$ so that no other zeros enter the semicircles. The positive boundary traverses the left edge downwards. The bounded change on the right and the horizontal estimates show that the upward change for $G$ on the indented edge is $-2\pi N_G+O_{\sigma_1}(\log T)$. The upward change for $\epsilon_\pi^{-1/2}A_\pi$, divided by $\pi$, is $\mathcal N+O_\pi(\log T)$ by~\eqref{eq:RvM} and Stirling's formula over the discarded intervals of length at most one. The factor is nonvanishing at these heights, so it has no limiting contribution from the indentations. Lemma~\ref{lem:crossings} bounds the change for $\mathcal A$ on the shortened segment by $\pi(1+\mathcal O)$, which proves~\eqref{eq:levinson}.

Littlewood's lemma~\cite[\S9.9]{Titchmarsh} bounds $N_G$ by moving the left edge to $\sigma_0$. With zeros repeated according to multiplicity, it gives
\[
 \begin{aligned}
 2\pi\!\!\sum_{\substack{(G\psi)(\beta+i\gamma)=0\\
             T_1<\gamma<T_2,\ \sigma_0<\beta<\sigma_1}}
             (\beta-\sigma_0)
 &=\int_{T_1}^{T_2}\log\left|
      \frac{(G\psi)(\sigma_0+it)}{(G\psi)(\sigma_1+it)}\right|\,dt
   +O_{\sigma_1}(\log T).
 \end{aligned}
\]
Here both horizontal branches of the logarithm are continued from the right edge, where $G\psi$ lies in the disc of radius $1/2$ about $1$. The argument bound on each horizontal segment gives the displayed error. A zero $\rho_0$ on the left edge has only an integrable logarithmic singularity, an integer multiple of $\log|s-\rho_0|$, so the identity there follows by approaching from a nearby zero-free edge. Each zero counted by $N_G$ contributes at least $1/2-\sigma_0$ to the sum. With $L_0\coloneqq T_2-T_1$, division by $L_0$ bounds the right-edge contribution by $O_\pi(2^{-\sigma_1/2})+o_{\sigma_1}(1)$ and the horizontal contribution by $O_{\sigma_1}(\log T/T)$. Jensen's inequality on the shortened interval gives
\begin{equation}\label{eq:short-jensen}
 \int_{T_1}^{T_2}\log|(G\psi)(\sigma_0+it)|\,dt
 \le\frac{L_0}{2}\log\left(\frac1{L_0}\int_{T_1}^{T_2}
                       |(G\psi)(\sigma_0+it)|^2\,dt\right).
\end{equation}
Suppose that for a fixed $C>0$,
\[
 \frac1T\int_{T_1}^{T_2}|(G\psi)(\sigma_0+it)|^2\,dt\le C+o(1).
\]
As $L_0=T+O(1)$, the logarithm in~\eqref{eq:short-jensen} is at most $\log C+o(1)$. The foregoing bounds give
\[
 \begin{aligned}
 \frac{2N_G}{\mathcal N}
 &\le\frac{L_0}{2\pi(1/2-\sigma_0)\mathcal N}\log C
      +O_\pi(2^{-\sigma_1/2})+o_{\sigma_1}(1)\\
 &=\frac{\log C}{R}+O_\pi(2^{-\sigma_1/2})+o_{\sigma_1}(1),
 \end{aligned}
\]
where we used $\mathcal N\sim T\log 2T/\pi$. Combining this estimate with~\eqref{eq:levinson} for the same $\sigma_1$, take the lower limit in $T$ at fixed smooth mollifier functions from Section~\ref{sec:mollifier} and fixed $\sigma_1$. Then let $\sigma_1\to\infty$ to obtain
\begin{equation}\label{eq:levinson-final}
 \liminf_{T\to\infty}\frac{\mathcal O}{\mathcal N}\ge1-\frac{\log C}{R}.
\end{equation}

We may evaluate the mean square using $Q(-\partial_s/(2\log 2T))L(s,\pi)$ in place of $G$. The product-rule expansion above reduces the error to normalized derivatives of $L$, each multiplied by a coefficient $O(1/\log T)$. The mollified second moment of each normalized derivative is bounded by applying Cauchy's formula to the shifted moment of Section~\ref{sec:mollifier}, separately in the two shifts. We use circles centered at $-R/(2\log 2T)$ with radii $R/(8\log 2T)$. The sum of the shifts stays bounded away from zero in units of $1/\log T$, and the shifted moment is uniformly bounded on the circles. The normalization of the derivatives cancels the inverse powers of the radii in Cauchy's formula, giving bounded moments. Cauchy--Schwarz then makes both the squared error and its cross term negligible in the mean square.

For the weight, take the nonnegative smooth majorant $W_T$ of the indicator of $[T_1,T_2]$ constructed in Section~\ref{sec:mollifier}. It is supported in $[T/2,4T]$, has transition intervals of width $O(T/\log T)$ and integral $T+O(T/\log T)$, and its $j$-th derivative is $O_j((\log T/T)^j)$. The derivative estimates apply to the moments weighted by $W_T/T$, so the same Cauchy--Schwarz argument controls the error with this weight. An upper bound $C+o(1)$ for the weighted mean square of $Q(-\partial_s/(2\log 2T))L(s,\pi)$ times $\psi$ therefore gives the required bound for $G\psi$ on the shortened interval and suffices for~\eqref{eq:levinson-final}.

\section{A Hermitian form attached to the zeros}\label{sec:index}

We compress Weil's Hermitian form to a finite-dimensional space and bound its positive spectrum in terms of the zero counts. The compression is adapted from~\cite[Sections~2--3]{AF}. Inner products are linear in the first variable.

Fix $0<\alpha<1$ and put
\[
 \mathcal L\coloneqq\alpha\log T,\qquad \mathfrak d\coloneqq\frac{T\mathcal L}{2\pi}.
\]
Let $\mathcal H_T\subset L^2([0,1],dx)$ be spanned by the modes $e^{2\pi ikx}$ with $0<k<\mathfrak d$, so that $\dim\mathcal H_T=\mathfrak d+O(1)$. Fix real functions $w,\chi\in C_c^\infty(0,1)$ with values in $[0,1]$. The multiplier $W$ acts on the $k$-th mode by $w(k/\mathfrak d)$ for $0<k<\mathfrak d$ and is zero on the other modes. For $f\in\mathcal H_T$, define
\[
 u_f(\mathfrak z)\coloneqq\int_0^1\chi(x)(Wf)(x)e^{-i\mathcal L(\mathfrak z-T)x}\,dx .
\]
Writing each completed zero as $\rho=1/2+i\mathfrak z$, we define $G_0$ on $\mathcal H_T$ by
\[
 \langle G_0f,g\rangle\coloneqq
 \sum_{\Re \mathfrak z\in[T-\sqrt T,\,2T+\sqrt T]}u_f(\mathfrak z)\overline{u_g(\bar{\mathfrak z})},
\]
with zeros repeated according to multiplicity. The functional equation preserves the multiset under $\mathfrak z\mapsto\bar{\mathfrak z}$, so $G_0$ is Hermitian. For a Hermitian matrix let $n_+$ denote the number of strictly positive eigenvalues, counted with multiplicity.

\begin{lemma}\label{lem:index}
Let $n_0$ be the number of distinct nonsimple zeros on the line plus the number of distinct pairs $\{\rho,1-\bar\rho\}$ of zeros off the line, both in the enlarged interval $[T-\sqrt T,2T+\sqrt T]$. Then $n_0\le(\mathcal N-\mathcal O)/2+o(\mathcal N)$ and
\begin{equation}\label{eq:index}
 n_+(G_0)\le\mathcal S+\frac{\mathcal N-\mathcal O}{2}+o(\mathcal N).
\end{equation}
After discarding the largest $\min\{n_0,n_+(G_0)\}$ positive eigenvalues of $G_0$, the number and the sum of the remaining positive eigenvalues are each at most the number of simple zeros on the line in the enlarged interval, which is $\mathcal S+o(\mathcal N)$.
\end{lemma}

\begin{proof}
A zero on the line contributes a form of rank at most one, hence at most one positive direction. A pair off the line contributes, including its multiplicity, a positive scalar multiple of a form $uv^*+vu^*$. Its quadratic form vanishes on the hyperplane orthogonal to $u$, so the pair also contributes at most one positive direction. For a sum of forms, intersecting nonpositive subspaces of the summands gives a nonpositive subspace whose codimension is at most the sum of their codimensions. The min--max principle thus bounds the positive index of the sum by the sum of the positive indices.

A nonsimple zero of odd order $m$ on the line contributes $m-1\ge2$ to the difference between the total and odd-order counts, while an even-order zero or an off-line pair contributes at least two. A simple zero on the line contributes zero to the difference. The enlarged interval adds only $O_\pi(\sqrt T\log T)=o(\mathcal N)$ zeros by the unit-interval bound. This gives the estimate for $n_0$ and, by counting separately the simple zeros on the line, proves~\eqref{eq:index}.

Let $G_{\mathrm{sim}}$ be the sum of the contributions of the simple zeros on the line in the enlarged interval. Each contribution is positive semidefinite of rank at most one. The corresponding vector has squared norm at most $\int_0^1\chi^2\le1$ by Parseval: the modulation for a real $\mathfrak z$ is unitary, and the Fourier multiplier has norm at most one because $|w|\le1$. The rank and trace of $G_{\mathrm{sim}}$ are therefore at most the simple-zero count in the enlarged interval. Also $n_+(G_0-G_{\mathrm{sim}})\le n_0$ by the same nonpositive-subspace argument. If $n_0\ge n_+(G_0)$, the positive tail is empty. Otherwise, writing $\lambda_i$ for the $i$-th largest eigenvalue, Weyl's inequality~\cite[Theorem~III.2.1]{Bhatia} gives
\[
 \lambda_{n_0+i}(G_0)\le\lambda_i(G_{\mathrm{sim}})
\]
whenever the left side is defined. Thus the number of positive eigenvalues in the tail is bounded by the rank of $G_{\mathrm{sim}}$, and their sum is bounded by its trace.
\end{proof}

\section{The explicit formula and restricted translations}\label{sec:explicit}

We use Weil's explicit formula~\cite{Weil} to express $G_0$ as a compressed multiplication operator plus weighted translations indexed by prime powers. Write $-L'(s,\pi)/L(s,\pi)=\sum_n\Lambda_\pi(n)n^{-s}$. For $y=\log n/\mathcal L>0$ set
\[
 \beta_y\coloneqq-\frac{\overline{\Lambda_\pi(n)}\,e^{iT\log n}}{\mathcal L\sqrt n},
 \qquad \beta_{-y}\coloneqq\overline{\beta_y}.
\]
Only $0<|y|<1$ is used. For a cutoff $\mathfrak m(x,y)$, define
\[
 (K_{\mathfrak m}f)(x)\coloneqq
 \sum_y\beta_y\chi(x)\chi(x+y)\mathfrak m(x,y)f(x+y),
\]
where $f$ is extended by zero off $[0,1]$. In particular, $K_1$ has no cutoff other than the two factors of $\chi$. We also use a restriction that depends on the row $x$. Let $r(x)\coloneqq\min(x,1-x)$ and choose $\mathfrak m$ to be a real smooth approximation from inside to the indicator of $|y|\le r(x)$, with values in $[0,1]$. Put $\mathcal F\coloneqq WK_{\mathfrak m}W$. Evaluating the cutoff at the row means that $\mathcal F$ need not be self-adjoint.

\begin{proposition}\label{prop:explicit}
As $T\to\infty$,
\begin{equation}\label{eq:explicit}
 G_0=\frac2\alpha W\chi^2W+WK_1W+o_{\mathrm{op}}(1),
\end{equation}
where $\chi^2$ acts by multiplication and $o_{\mathrm{op}}(1)$ tends to zero in operator norm.
\end{proposition}

\begin{proof}
Write $\widehat\Phi(v)\coloneqq\int_{\mathbb R}\Phi(t)e^{-itv}\,dt$. For the test functions below, the explicit formula is
\[
 \begin{aligned}
 \sum_{\mathfrak z}\Phi(\mathfrak z)
 &=\frac1{2\pi}\int_{\mathbb R}\Phi(t)\,2\Re\frac{A_\pi'}{A_\pi}(1/2+it)\,dt\\
 &\quad-\frac1{2\pi}\sum_{n\ge2}
 \frac{\Lambda_\pi(n)\widehat\Phi(\log n)
       +\overline{\Lambda_\pi(n)}\widehat\Phi(-\log n)}{\sqrt n} .
 \end{aligned}
\]
The sum on the left runs over the transformed zeros $\mathfrak z=(\rho-1/2)/i$ of $\Lambda(s,\pi)$, counted with multiplicity. Integrate the logarithmic derivative of $\Lambda(s,\pi)$ against $\Phi((s-1/2)/i)$ on the lines $\Re s=2$ and $\Re s=-1$ and reflect the second integral by the functional equation, as in~\cite[Chapter~5]{IK}. There are no poles of $\Lambda$. Reflection yields $\Phi(-t)$ for the dual integral after moving to the critical line. The gamma integrals can be shifted there without crossing poles because $\Re\mu_j>-1/2$. In the prime terms one first integrates the absolutely convergent series on the right line and then shifts each Fourier integral separately. This gives the two signs of the Fourier argument in the displayed formula.

For the horizontal sides, fix $T$ and choose heights $\pm T_0$ in successive unit intervals at distance $\gg_\pi1/\log T_0$ from the ordinates of the zeros. The bound for zeros in unit intervals permits this choice at both signs. On each selected segment, subtract the Hadamard expansion for the logarithmic derivative at $2+it$ from that at $\sigma+it$. The nearby zeros give $O_\pi(\log^2 T_0)$, using the distance lower bound and the unit-interval count. For the other zeros the difference of reciprocal denominators is bounded by a constant times the inverse square of the distance. Summing by unit intervals gives at most a constant times $\sum_{m\ge1}\log(3+T_0+m)/m^2$. The value at $2+it$ is $O_\pi(\log T_0)$ by absolute convergence and Stirling's formula. The horizontal integrals therefore tend to zero as $T_0\to\infty$, because $\Phi$ decays rapidly in bounded horizontal strips.

Apply the formula to $\Phi(t)=u_f(t)\overline{u_g(\bar t)}$, which is entire and has the required decay by integration by parts in the defining integrals. For $\mathcal L y=\log n$, Fourier inversion gives
\[
 \begin{aligned}
 \widehat\Phi(-\mathcal L y)
 =\frac{2\pi}{\mathcal L}e^{iT\mathcal L y}
 \int_{\mathbb R}\chi(x+y)(Wf)(x+y)\chi(x)\overline{(Wg)(x)}\,dx .
 \end{aligned}
\]
This term is multiplied by the dual coefficient. The compact support of $\chi$ forces $|y|<1$, and the term with the opposite sign gives the adjoint translation. Thus the prime sum is exactly $\langle WK_1Wf,g\rangle$.

On $[T/2,3T]$ the archimedean density in the formula is $(2\log T+O_\pi(1))/(2\pi)$. Plancherel gives the main term $(2/\alpha)\langle W\chi^2Wf,g\rangle$ on extending the constant density to the whole line, with error $O_\pi(1/\mathcal L)$ for the density difference on $[T/2,3T]$ when $f,g$ are unit vectors. Outside this range the density grows at most logarithmically in the real variable. To control this tail and the omitted zeros, use the zero strip from Section~\ref{sec:normalization}, which gives $|\Im \mathfrak z|=|1/2-\Re\rho|<1/2$. For each mode, integration by parts $A$ times bounds its transform by
\[
 \ll_A e^{\mathcal L/2}(1+\mathcal L)^A
 \bigl(1+\mathcal L|\Re \mathfrak z-T-2\pi k/\mathcal L|\bigr)^{-A}
 \qquad (|\Im \mathfrak z|\le1/2).
\]
By Cauchy--Schwarz, the sum of the absolute Fourier coefficients of a unit vector is at most $\sqrt{\dim\mathcal H_T}$. Summing the uniform bound over the modes therefore introduces at most this factor for each of $f$ and $g$. Every mode centre $T+2\pi k/\mathcal L$ lies in $[T,2T]$. At real distance in $[j,j+1]$ from that interval, for $j\ge\sqrt T-1$, the product of the two transform bounds is thus $O_A(\mathfrak d T^\alpha(1+j)^{-2A})$, since $\dim\mathcal H_T=\mathfrak d+O(1)$. There are $O_\pi(\log(3+T+j))$ zeros per unit distance. The same logarithmic bound controls the archimedean density on each such real interval, and the extended constant density satisfies it as well. Summing with $A$ sufficiently large shows that the omitted zeros and the archimedean tails contribute $o(1)$ uniformly for unit vectors. Here $w$ and $\chi$ are fixed. This proves the operator-norm assertion in~\eqref{eq:explicit}.
\end{proof}

\section{The trace calculation}\label{sec:trace}

We compute limiting normalized traces for short products of the translations and multiplications that enter the simple-zero bound. In these products, a cutoff $\mathfrak m_0$ specifies the matrix $WK_{\mathfrak m_0}W$. Let $X_0$ be the matrix with cutoff $\mathfrak m(x,y)\mathfrak m(x+y,-y)$. For $\mathfrak h>0$ let $\mathcal E_{\mathfrak h}$ be the matrix with a smooth cutoff approximating the indicator of $|y|\le\mathfrak h$ from inside. Choose this cutoff invariant under $(x,y)\mapsto(x+y,-y)$, so that $\mathcal E_{\mathfrak h}$ is self-adjoint. We use the ordered list
\[
 (\mathcal D_0,\ldots,\mathcal D_7)\coloneqq\mathcal D
 \coloneqq(I,\mathcal F,\mathcal F^*,X_0,
          \mathcal E_{1/2},\mathcal E_{1/3},\mathcal E_{1/4},\mathcal E_{2/5}).
\]
For $1\le i\le7$, let $\mathcal M_i\coloneqq W\chi^2\mathfrak n_iW$, where $\chi^2\mathfrak n_i$ acts by multiplication between the two factors $W$. Here $\mathfrak n_i$ is a smooth function on $[0,1]$ with values in $[0,1]$, tending almost everywhere to the indicator of $[i/16,1-i/16]$ when the cutoffs are removed. For real numbers $c_0,\ldots,c_{40}$ with $c_2>0$, put
\begin{align*}
 \mathcal B&\coloneqq I+c_0\mathcal F+c_1X_0+\sum_{i=1}^7c_{19+i}\mathcal M_i,\\
 \mathcal V&\coloneqq\sum_{i=0}^7c_{3+i}\mathcal D_i+\sum_{i=1}^7c_{26+i}\mathcal M_i,\\
 \mathcal U&\coloneqq\sum_{i=0}^7c_{11+i}\mathcal D_i+\sum_{i=1}^7c_{33+i}\mathcal M_i.
\end{align*}
The matrices used in the simple-zero argument are
\begin{align*}
 G_1&\coloneqq c_2\mathcal B^*G_0\mathcal B,
 &\qquad \mathcal Y&\coloneqq G_1-\mathcal V^*\mathcal V,\\
 \mathcal J&\coloneqq\mathcal B\mathcal B^*+\mathcal U^*\mathcal U,
 &\qquad \mathcal J_1&\coloneqq c_2\mathcal J+c_{19}G_0.
\end{align*}
Throughout, $\ntr\coloneqq\mathfrak d^{-1}\tr$, even when $\mathfrak d$ is not an integer.

We compute normalized traces of products of at most two blocks from
\begin{equation}\label{eq:trace-blocks}
 I,\quad G_0,\quad WK_1W,\quad\mathcal B^*G_0\mathcal B,\quad
 \mathcal B\mathcal B^*,\quad\mathcal V^*\mathcal V,\quad\mathcal U^*\mathcal U.
\end{equation}
All these blocks are Hermitian. By linearity these products give the traces of $\mathcal Y$, $\mathcal Y^2$, $\mathcal J$, $\mathcal J^2$, $\mathcal JWK_1W$, $\mathcal J_1$ and $\mathcal J_1^2$. For the norm estimates we also use words of at most four letters from $\mathcal D$ and $\mathcal M_1,\ldots,\mathcal M_7$. This set of letters is closed under adjoints.

\subsection{Total variation}

Each word in the trace calculation has total translation length at most two when its steps form an exact path. To see this for $\mathcal B^*G_0\mathcal B$, replace $G_0$ by the main term of~\eqref{eq:explicit} and consider a term with path $x_1\to x_2\to x_3\to x_4$. The outer translations have lengths at most $r(x_2)$ and $r(x_3)$: the left factor is adjointed, so its restriction is at the end of that step, whereas the right factor is restricted at the start of its step. An identity or multiplication gives a zero step. If $x_2\le x_3$, the total variation is at most
\[
 r(x_2)+|x_2-x_3|+r(x_3)\le x_2+(x_3-x_2)+(1-x_3)=1.
\]
The same bound holds for $x_3\le x_2$ by interchanging the two points.

Every other block in~\eqref{eq:trace-blocks} has total variation at most one. An isolated unrestricted translation has length at most one, the ordinary two-letter blocks have steps of length at most $1/2$, and $\mathcal M_i$ and $W\chi^2W$ are zero steps. Thus a two-block product has at most six steps and total variation at most two. For the four-letter words the same variation bound follows from the length bound $1/2$ for each letter.

\subsection{Closure of paths}

Rapid decay of the Fourier kernels makes terms with large gaps negligible. For the terms retained after truncation, integer spacing forces the signed product of prime powers to equal one. Use for now the main term of~\eqref{eq:explicit} in the blocks of~\eqref{eq:trace-blocks}. Expand a word of length $j$ into translation and multiplication factors, treating $\chi^2$ as a zero step. Extend $w$ by zero and set $k_w(\mathsf g)\coloneqq\int_{\mathbb R} w(v)^2e^{2\pi iv\mathsf g}\,dv$. By Poisson summation, the kernel of $W^2$ at row minus column $u$ is
\[
 \sum_{k\in\mathbb Z}w(k/\mathfrak d)^2e^{2\pi iku}
 =\mathfrak d\sum_{l\in\mathbb Z} k_w(\mathfrak d(u-l)).
\]
Both endpoints of each gap lie in the fixed compact support of $\chi$. For $l\ne0$, $|u-l|$ is therefore bounded below by the distance of that support from the boundary of $[0,1]$. Summing the Schwartz bounds gives $O_A(\mathfrak d^{1-A})$ for the terms with $l\ne0$.

Fix $0<\eta<1-\alpha$ and put $\varepsilon_0\coloneqq T^{-1+\eta}/\mathcal L$. The local parameter bounds give $\sum_y|\beta_y|\ll_\pi T^{\alpha(1/2+\theta)}$, since for $n=p^e<T^\alpha$ we have $|\Lambda_\pi(n)|\le2p^{e\theta}\log p$ and $\log p/\mathcal L\le1$. The number of kernels in a word is bounded, so the sum of the absolute weights grows at most polynomially in $T$. We may first discard the terms with $l\ne0$ using their uniform bound above. In the remaining kernels, $|u|>\varepsilon_0$ implies $|\mathfrak d u|>T^\eta/(2\pi)$. The rapid decay of $k_w$ then gives an error $O_A(T^{-A})$ for every $A$ when we restrict the trace integrals to terms with all gaps $|u|\le\varepsilon_0$, even after summing over all steps.

When all gaps are at most $\varepsilon_0$, consider a middle step from $u$ to $v$ in the main term of $G_1$. By the Lipschitz bound for $r$, the two neighbouring step lengths are at most $r(u)+\varepsilon_0$ and $r(v)+\varepsilon_0$. This also holds for the archimedean multiplication, for which $u=v$. Thus each such block has total variation at most $1+2\varepsilon_0$. The other block bounds and the four-letter bounds are unchanged, since they bound individual steps independently of the gaps. Every word under consideration now has total variation at most $2+4\varepsilon_0$ and at most six cyclic gaps. The sum of its signed steps is the sum of its gaps, so it is at most $6\varepsilon_0$ in absolute value. Taking half the sum or difference of the variation and the signed sum bounds the total positive length and the total negative length each by $1+5\varepsilon_0$.

Let the positive and negative steps correspond to products of prime powers $n_{\mathrm{pos}}$ and $n_{\mathrm{neg}}$. Both products are at most $T^{\alpha+o(1)}$, and $|\log(n_{\mathrm{pos}}/n_{\mathrm{neg}})|=O(\mathcal L\varepsilon_0)=O(T^{-1+\eta})$. If the two integers were distinct, the mean value theorem for $\log$ would give $|\log(n_{\mathrm{pos}}/n_{\mathrm{neg}})|\ge1/\max(n_{\mathrm{pos}},n_{\mathrm{neg}})\ge T^{-\alpha-o(1)}$. The choice of $\eta$ rules this out for all sufficiently large $T$. Thus every retained term has $n_{\mathrm{pos}}=n_{\mathrm{neg}}$: its signed steps sum to zero exactly.

For a closed word, we now compute the integral along the exact path. Delete identity factors, letting a word consisting only of identities contribute $\ntr I$. Denote the row of the $i$-th letter by $x_i$ and its step by $y_i$, with $y_i=0$ for a multiplication. The kernel between rows $i$ and $i+1$ has argument $x_i+y_i-x_{i+1}$, where $x_{j+1}=x_1$. Factor out the coefficient $\beta_{y_i}$ for each nonzero step. The remaining factor for $WK_{\mathfrak m_i}W$ is
\[
 \chi(x_i)\chi(x_i+y_i)\mathfrak m_i(x_i,y_i),
\]
which we call the row factor. For the unrestricted translation in $G_0$ the cutoff is one. For an adjoint the cutoff is evaluated at the incoming point, that is, the end $x_i+y_i$ of the step read from row to column, with increment $-y_i$. Its coefficient is still $\beta_{y_i}$ because $\overline{\beta_{-y_i}}=\beta_{y_i}$. For a multiplication $\mathcal M_i$ the row factor is $\chi(x)^2\mathfrak n_i(x)$ at its row $x$; for the archimedean multiplication it is $\chi(x)^2$, with the constant $2/\alpha$ factored out.

The unnormalized integral is the integral of the product of the row factors and the $j$ kernels. For $i<j$ put $\mathsf g_i\coloneqq\mathfrak d(x_i+y_i-x_{i+1})$. The Jacobian factor for $x_2,\ldots,x_j$ is $\mathfrak d^{1-j}$, which cancels the $j$ factors $\mathfrak d$ in the kernels and the divisor $\mathfrak d$ of the normalization. The last rescaled kernel argument is $-\sum_{i<j}\mathsf g_i$ because the word closes, and is zero when $j=1$. We may restore the full integrals for closed words after the gap truncation, with negligible total error by the same rapid-decay bound. The factors of $\chi$ at both endpoints of each step allow all intermediate coordinates to be integrated over $\mathbb R$ after smooth extension by zero.

Replacing $x_i$ by the exact position $x_1+\sum_{l<i}y_l$ changes the row-factor product by at most $O(\mathfrak d^{-1}\sum_{i<j}|\mathsf g_i|)$ uniformly in the steps, by the mean value theorem. For $j\ge2$, bound the last kernel by $\|k_w\|_\infty$ and integrate the others using $\int_{\mathbb R}(1+|\mathsf g|)|k_w(\mathsf g)|\,d\mathsf g<\infty$. This bounds the error in the normalized integral by $O(\mathfrak d^{-1})$ before multiplication by its arithmetic coefficient. For $j=1$ the replacement is exact. The convolution of the $j$ kernels at zero is $\int_0^1w(u)^{2j}\,du$ by Fourier inversion. Thus, to this error, the normalized integral is that factor times the integral over $x_1\in[0,1]$ of the row factors along the exact path.

\subsection{The arithmetic weights}

The leading contribution comes from pairs of opposite unit-exponent steps at distinct primes. Logarithmic differentiation of the Rankin--Selberg $L$-function at its simple pole gives
\[
 \sum_p|\lambda_\pi(p)|^2(\log p)p^{-1-s}\sim\frac1s
 \qquad (s\downarrow0).
\]
The higher powers of unramified primes converge absolutely there, since $2(1-2\theta)>1$ for $\theta\le7/64$, and the finitely many ramified primes do not affect the asymptotic. Karamata's Tauberian theorem~\cite[Theorem~1.7.1]{BGT} yields $\sum_{\log p\le u}|\lambda_\pi(p)|^2\log p/p\sim u$. For a matched pair at an unramified prime, the product of its coefficients is $|\lambda_\pi(p)|^2(\log p/\mathcal L)^2/p$, in either orientation. Partial summation with the remaining factor $\log p/\mathcal L^2$ gives
\begin{equation}\label{eq:pairmeasure}
 \sum_{p<T^\alpha}\frac{|\lambda_\pi(p)|^2}{p}
 \Bigl(\frac{\log p}{\mathcal L}\Bigr)^2
 \bigl(\delta_{\log p/\mathcal L}+\delta_{-\log p/\mathcal L}\bigr)
 \Longrightarrow |s|\,ds\qquad(-1\le s\le1),
\end{equation}
where $\delta_x$ is the unit point mass. The distribution function on the positive side tends to $s^2/2$, so the measure of a prescribed positive length has density $s\,ds$. The negative side is its reflection, and the finitely many ramified factors make no difference to the limit.

In a closed path, equality of the products of prime powers forces each prime to occur at least twice. The sums of the forward and backward exponents at that prime agree, so the total exponent is even. For a prime appearing in $j'\le6$ nonzero steps, the absolute contribution summed over primes and over choices of exponents with total $e\ge4$ is bounded by a constant times
\[
 \mathcal L^{-j'}\sum_p(\log p)^{j'}
       \sum_{e\ge4}e^{j'}p^{-e(1/2-\theta)}=o(1).
\]
Here the local parameter bound controls each coefficient, and the factor $e^{j'}$ bounds the number of allocations of the total exponent. The sum is finite because $4(1/2-\theta)>1$. Total exponent two is possible only for one forward and one backward step, each of exponent one. Such a pair has bounded absolute sum by~\eqref{eq:pairmeasure}.

There are only finitely many partitions of the nonzero letters according to their primes. Dropping the distinctness requirement between parts gives an upper bound by the product of the absolute bounds for the parts. Thus the absolute sum over closed paths is bounded, and any partition containing a part of total exponent at least four contributes $o(1)$. In particular, words with an odd number of nonzero steps have vanishing limiting trace. For four and six nonzero steps there are three and fifteen pairings, respectively. In each pairing we may extend the product of the prime sums to allow coincident primes, because the added terms have a combined part of total exponent at least four and satisfy the same bound. The bound on absolute sums also makes the $O(\mathfrak d^{-1})$ path-integral error negligible after summation. For each pairing we may now apply weak convergence of the product measures to the continuous product of the fixed row factors integrated along the path. Each free signed step then has measure $|y|\,dy$.

The same calculation justifies replacing the model blocks by the exact ones. The trace of the square of each model block in~\eqref{eq:trace-blocks} is $O(\mathfrak d)$, so its Hilbert--Schmidt norm is $O(\sqrt{\mathfrak d})$. The four-letter bound yields $\ntr((\mathcal B\mathcal B^*)^2)=O(1)$. If $E_0$ is the operator-norm error in~\eqref{eq:explicit}, then $\|E_0\|_{\mathrm{HS}}=o(\sqrt{\mathfrak d})$ because $\dim\mathcal H_T=\mathfrak d+O(1)$. H\"older's inequality for Schatten norms gives
\[
 \|\mathcal B^*E_0\mathcal B\|_{\mathrm{HS}}
 \le\|E_0\|_{\mathrm{op}}\|\mathcal B\|_4^2=o(\sqrt{\mathfrak d}),
\]
where $\|\mathcal B\|_4^4=\tr((\mathcal B\mathcal B^*)^2)$. The exact blocks therefore also have Hilbert--Schmidt norms $O(\sqrt{\mathfrak d})$. Replacing either factor in the trace of a two-block product changes the normalized trace by at most $\mathfrak d^{-1}$ times the product of the Hilbert--Schmidt norms of the error and the other block, hence by $o(1)$. A single block is treated by taking the other factor to be $I$.

We take $T\to\infty$ first with the smooth functions fixed. We then let $w,\chi$ tend to one and the smooth cutoffs, all valued in $[0,1]$, tend to their indicators. Finally we let $\alpha\uparrow1$. For fixed step variables the row and column boundaries, as well as the discontinuities of the limiting $\mathfrak n_i$ along a path, have measure zero in the starting point. The boundaries $|y|=\mathfrak h$ have measure zero in the step variables. Bounded convergence therefore applies when the cutoffs are removed.

\begin{proposition}\label{prop:rule}
In these successive limits, the following rule computes $\ntr=\mathfrak d^{-1}\tr$ for products of at most two blocks from~\eqref{eq:trace-blocks} and for words of at most four letters from $\mathcal D,\mathcal M_1,\ldots,\mathcal M_7$. Expand the blocks into their letters. In the limiting calculation the archimedean term of $G_0$ contributes as $2I$, so $G_0$ is represented in the rule by $2I+WK_1W$. The identity has limiting normalized trace one.

For a pairing of the nonzero steps, assign $s_i\in[-1,1]$ to the first step of pair $i$ and $-s_i$ to the second. The paired increments cancel, so the path of partial sums starting at zero also ends at zero. Form a list of its vertices. For a step from $x$ to $x+s$, add $x-s$ to the list for $\mathcal F$ and $x+2s$ for $\mathcal F^*$. For $X_0$ add both, and for $\mathcal E_{\mathfrak h}$ impose $|s|\le\mathfrak h$ on the corresponding pair. A letter $\mathcal M_i$ at $x$ adds $x-i/16$ and $x+i/16$ without changing the point of the path.

Let $\Delta$ be the range of the resulting list, meaning its maximum minus its minimum. The contribution of the pairing is
\[
 \int(1-\Delta)_+\prod_i|s_i|\,ds_i,
\]
with the stated bounds on the step variables. The limiting trace of the word is the sum over pairings.
\end{proposition}

\begin{proof}
The closure and replacement estimates apply to all the stated products. The archimedean term $(2/\alpha)W\chi^2W$ acts in the rule as $2I$: the row factor tends to one on $[0,1]$, the Fourier factor $\int_0^1w(u)^{2j}\,du$ tends to one for each fixed word length $j$, and $2/\alpha\to2$.

For each pairing the product measure is the one in~\eqref{eq:pairmeasure}. The points in the list are measured relative to the starting point. To describe the constraints, translate the list by that point. The start and end of a step must both belong to $[0,1]$. The cutoff for $\mathcal F$ also requires $x-s\in[0,1]$, since the two conditions $x\pm s\in[0,1]$ are equivalent to $|s|\le r(x)$. For $\mathcal F^*$ this condition is imposed at the end $x+s$, so the additional point is $x+2s$. Both conditions hold for $X_0$. Requiring $x\pm i/16\in[0,1]$ is exactly the interval restriction for $\mathcal M_i$. The remaining cutoffs are the bounds on $|s|$. As the list includes zero, the eligible starting points form the intersection of the intervals obtained by requiring each translated point to lie in $[0,1]$. This intersection has length $(1-\Delta)_+$, proving the rule.
\end{proof}

The calculation also gives the required Hilbert--Schmidt bounds for $\mathcal V^*\mathcal V$ and $\mathcal J$. For $WK_1W$ the single nonzero step has no pairing, so its limiting normalized trace is zero. For $(WK_1W)^2$ the two steps pair, and a step of length $y$ leaves starting points of measure $1-y$. Its limiting normalized trace is therefore $2\int_0^1 y(1-y)\,dy=1/3$.

\section{From the traces to simple zeros}\label{sec:orbits}

We give a criterion for a simple-zero proportion in terms of three limiting traces from Section~\ref{sec:trace}. Let $\kappa_1,\kappa_2,\kappa_3$ be the limits, in the order specified there, of
\[
 \ntr(2\mathcal Y-\mathcal Y^2),\qquad
 \ntr\mathcal J_1,\qquad
 \ntr\mathcal J_1^2-(\ntr\mathcal J_1)^2,
\]
respectively. By~\eqref{eq:explicit}, Proposition~\ref{prop:rule} and the final trace evaluations of Section~\ref{sec:trace}, these last two limits are
\[
 \begin{aligned}
 \kappa_2&=c_2\lim\ntr\mathcal J+2c_{19},\\
 \kappa_3&=c_2^2\lim\bigl(\ntr\mathcal J^2-(\ntr\mathcal J)^2\bigr)
         +2c_2c_{19}\lim\ntr(\mathcal J\,WK_1W)+\frac{c_{19}^2}{3}.
 \end{aligned}
\]
Indeed, in the limiting traces the identity part of $G_0$ contributes to the mean but cancels from the variance and covariance, while the translation part has mean zero and second moment $1/3$.

\begin{proposition}\label{prop:tests}
Let $\kappa_0$ be a lower bound for $\liminf_{T\to\infty}\mathcal O/\mathcal N$. Let $0<s_0<1/4$, $2/3\le v_0<1$ and $c_{19}\le v_0$. If
\begin{equation}\label{eq:tests}
 \begin{gathered}
 0<\kappa_2<v_0+c_{19},\qquad
 (v_0+c_{19}-\kappa_2)^2>\Bigl(\frac1{2s_0}-1\Bigr)\kappa_3,\\
 \kappa_1-1+\kappa_0>2s_0v_0(2-v_0),
 \end{gathered}
\end{equation}
then $\liminf_{T\to\infty}\mathcal S/\mathcal N>s_0$.
\end{proposition}

\begin{proof}
Suppose that $\mathcal S/\mathcal N$ tends to $s_*\le s_0$ along a subsequence. All limits in $T$ below are taken along that subsequence. Let $G_+$ be the positive part of $G_0$ after deleting its largest $n_0$ positive eigenvalues, with $G_+=0$ if $n_0\ge n_+(G_0)$. Let $\mathcal S'$ be the number of simple zeros on the line in the enlarged interval $T-\sqrt T\le\Im s\le2T+\sqrt T$. By Lemma~\ref{lem:index}, the trace and rank $k_+$ of $G_+$ are each at most $\mathcal S'=\mathcal S+o(\mathcal N)$. For the orthogonal projection $\Pi$ onto the range of $G_+$, this range consists of eigendirections of $G_0$ on which $G_+$ and $G_0$ agree. Consequently,
\[
 \tr(\Pi G_0)=\tr G_+.
\]

Put $k_0\coloneqq\max(\mathcal S',\lceil2s_0\mathfrak d\rceil)$, so $k_+\le k_0$. The zero count~\eqref{eq:RvM} and Stirling's formula give $\mathfrak d/\mathcal N\to\alpha/2$. Thus for fixed $\alpha$,
\[
 \frac{k_0}{\mathfrak d}\longrightarrow\max(2s_*/\alpha,2s_0)\le 2s_0/\alpha,
\]
and the limit tends to $2s_0$ as $\alpha\uparrow1$. Let $d_{\mathcal H}\coloneqq\dim\mathcal H_T=\mathfrak d+O(1)$. From now on take $\alpha>4s_0$, which is possible since $s_0<1/4$. Then $k_+\le k_0<d_{\mathcal H}/2$ for all sufficiently large $T$.

We bound the trace of $\mathcal J_1$ on the range of $\Pi$ by its mean and variance. Center $\Pi$ and $\mathcal J_1$ by their traces divided by $d_{\mathcal H}$. Cauchy--Schwarz for the Hilbert--Schmidt inner product gives
\[
 \tr(\Pi\mathcal J_1)
 \le \frac{k_+}{d_{\mathcal H}}\tr\mathcal J_1
 +\sqrt{k_+\Bigl(1-\frac{k_+}{d_{\mathcal H}}\Bigr)}
  \sqrt{\tr\mathcal J_1^2-\frac{(\tr\mathcal J_1)^2}{d_{\mathcal H}}} .
\]
Write $\overline\lambda_T\coloneqq\tr\mathcal J_1/d_{\mathcal H}$ for the mean eigenvalue and $\sigma^2\coloneqq\tr((\mathcal J_1-\overline\lambda_T I)^2)/d_{\mathcal H}$ for the variance. The function $x(1-x/d_{\mathcal H})$ increases on $[0,d_{\mathcal H}/2]$, so the square-root term is at most $\sqrt{k_0(1-k_0/d_{\mathcal H})}\sqrt{d_{\mathcal H}\sigma^2}$. The mean term is at most $k_0\max(\overline\lambda_T,0)$. Dividing by $k_0$ and using $k_0\ge2s_0\mathfrak d$ yields
\[
 \frac{\tr(\Pi\mathcal J_1)}{k_0}
 \le b_T\coloneqq\max(\overline\lambda_T,0)+\sqrt{\bigl(d_{\mathcal H}/(2s_0\mathfrak d)-1\bigr)\sigma^2}.
\]
With $u\coloneqq\ntr\mathcal J_1$ and $q_0\coloneqq\mathfrak d/d_{\mathcal H}$, the actual mean and variance are
\[
 \overline\lambda_T=q_0u,\qquad
 \sigma^2=q_0\bigl(\ntr\mathcal J_1^2-u^2\bigr)+q_0(1-q_0)u^2.
\]
The fixed-data trace limits are finite and $q_0\to1$. The successive limits of $\overline\lambda_T$ and $\sigma^2$ are thus $\kappa_2$ and $\kappa_3$, respectively, with $\kappa_3\ge0$. Since $\kappa_2>0$, the successive limit of $b_T$ is
\[
 m(s_0)\coloneqq\kappa_2+\sqrt{(1/(2s_0)-1)\kappa_3}.
\]
In particular, in these same successive limits the upper limit of $k_0^{-1}\tr(\Pi\mathcal J_1)$ is at most $m(s_0)<v_0+c_{19}$, by the first two inequalities of~\eqref{eq:tests}.

To bound the trace defining $\kappa_1$, set $\Upsilon(x)\coloneqq1-(1-\max(x,0))_+^2$. This function is increasing and bounded by one, is concave on $[0,\infty)$, and majorizes $2x-x^2$. Since $\mathcal Y\le G_1$, comparison of ordered eigenvalues gives $\tr(2\mathcal Y-\mathcal Y^2)\le\tr\Upsilon(G_1)$.

The matrix $G_0-G_+$ has at most $n_0$ positive directions, and the same holds for $c_2\mathcal B^*(G_0-G_+)\mathcal B$: the inverse image under $\mathcal B$ of a nonpositive subspace has codimension no greater than the original subspace. Intersect this inverse image with the span of the eigenvectors of $c_2\mathcal B^*G_+\mathcal B$ of indices at least $i$. The intersection has codimension at most $n_0+i-1$. On its unit vectors the quadratic form of $G_1$ is at most $\lambda_i(c_2\mathcal B^*G_+\mathcal B)$. The min--max principle~\cite[Corollary~III.1.2]{Bhatia} therefore gives
\[
 \lambda_{n_0+i}(G_1)\le\lambda_i(c_2\mathcal B^*G_+\mathcal B)
\]
whenever the left side is defined. The first $n_0$ eigenvalues contribute at most $n_0$ to $\tr\Upsilon(G_1)$, and the rest are bounded using this comparison. Hence
\[
 \tr(2\mathcal Y-\mathcal Y^2)
 \le n_0+\tr\Upsilon(c_2\mathcal B^*G_+\mathcal B).
\]

Diagonalize $c_2\Pi\mathcal B\mathcal B^*\Pi$ on the range of $\Pi$, and denote its eigenvalues by $\varsigma_1,\ldots,\varsigma_{k_+}$. Write $\mathfrak g_i$ for the diagonal entries of $G_+$ in this basis. Since $G_+=\Pi G_+\Pi$, the nonzero eigenvalues of $c_2\mathcal B^*G_+\mathcal B$ are those of
\[
 (c_2\Pi\mathcal B\mathcal B^*\Pi)^{1/2}G_+
 (c_2\Pi\mathcal B\mathcal B^*\Pi)^{1/2}.
\]
Indeed, $A^*A$ and $AA^*$ have the same nonzero eigenvalues, first for $A=\sqrt{c_2}G_+^{1/2}\mathcal B$ and then for $A=(c_2\Pi\mathcal B\mathcal B^*\Pi)^{1/2}G_+^{1/2}$. The displayed matrix has diagonal entries $\varsigma_i\mathfrak g_i$ on the range of $\Pi$. Each diagonal entry of a positive semidefinite matrix is a convex combination of its eigenvalues, with coefficients the squared moduli of entries of a unitary matrix. These coefficients sum to one in each row and column. Since $\Upsilon$ is concave on $[0,\infty)$ and $\Upsilon(0)=0$, summing Jensen's inequalities gives
\[
 \tr\Upsilon(c_2\mathcal B^*G_+\mathcal B)
 \le\sum_{i=1}^{k_+}\Upsilon(\varsigma_i\mathfrak g_i),
 \qquad \sum_{i=1}^{k_+}\mathfrak g_i=\tr G_+\le k_0.
\]

We use a scalar upper bound that is linear in the two quantities to be summed. For $y\ge0$, the maximum of $\Upsilon(y\mathsf x)-2v_0(1-v_0)\mathsf x$ over $\mathsf x\ge0$ is
\[
 \Upsilon^*(y)\coloneqq\bigl(1-v_0(1-v_0)/y\bigr)_+^2,
 \qquad \Upsilon^*(0)\coloneqq0.
\]
For $y\le v_0(1-v_0)$ the maximum occurs at $\mathsf x=0$. For $y>v_0(1-v_0)$, differentiation on $0\le y\mathsf x\le1$ gives the maximum at $\mathsf x=(1-v_0(1-v_0)/y)/y$, and the function decreases for $y\mathsf x\ge1$. The tangent to $\Upsilon^*$ at $v_0$ is $v_0(3v_0-2)+2(1-v_0)y$. The function is convex on $[0,3v_0(1-v_0)/2]$ and concave thereafter. The point of tangency is in the concave range, where the tangent is an upper bound. On the convex range the tangent dominates at the two endpoints, at zero because $v_0(3v_0-2)\ge0$. Convexity then gives domination throughout. For each $i$ it follows that
\[
 \Upsilon(\varsigma_i\mathfrak g_i)
 \le 2v_0(1-v_0)\mathfrak g_i+v_0(3v_0-2)+2(1-v_0)\varsigma_i.
\]
By $\mathcal B\mathcal B^*\le\mathcal J$ and $\tr(\Pi G_0)=\tr G_+$,
\[
 \sum_{i=1}^{k_+}\varsigma_i
 =c_2\tr(\Pi\mathcal B\mathcal B^*)
 \le\tr(\Pi\mathcal J_1)-c_{19}\tr G_+.
\]
Summing the scalar bounds gives coefficients $v_0(3v_0-2)$ on $k_+$ and $2(1-v_0)(v_0-c_{19})$ on $\tr G_+$. Both are nonnegative. Bounding $k_+$ and $\tr G_+$ by $k_0$ yields
\[
 \tr\Upsilon(c_2\mathcal B^*G_+\mathcal B)
 \le k_0v_0(3v_0-2)+2(1-v_0)\bigl((v_0-c_{19})k_0+\tr(\Pi\mathcal J_1)\bigr).
\]
After the bound $\tr(\Pi\mathcal J_1)/k_0\le b_T$, the coefficient of $k_0$ is $v_0(3v_0-2)+2(1-v_0)(v_0-c_{19}+b_T)\ge0$.

Finally, Lemma~\ref{lem:index} and $\mathfrak d/\mathcal N\to\alpha/2$ give $n_0/\mathfrak d\le(1-\mathcal O/\mathcal N)/\alpha+o(1)$. Divide the trace bound by $\mathfrak d$ and take upper limits in $T$ along the subsequence with all cutoffs and $\alpha$ fixed. Use $\limsup k_0/\mathfrak d\le2s_0/\alpha$ and $\liminf \mathcal O/\mathcal N\ge\kappa_0$. Removing the cutoffs and then letting $\alpha\uparrow1$ gives
\begin{equation}\label{eq:transfer-strong}
 \kappa_1-1+\kappa_0
 \le2s_0\bigl[v_0(2-v_0)-2(1-v_0)(v_0+c_{19}-m(s_0))\bigr].
\end{equation}
Since $m(s_0)<v_0+c_{19}$, this contradicts the third inequality of~\eqref{eq:tests}, including the case $s_*=s_0$.
\end{proof}
\section{The mollified second moment}\label{sec:mollifier}

We define the mollifier and evaluate the main term of its shifted second
moment. The evaluation separates the diagonal contributions according to
which primes occur on both sides. We bound the off-diagonal terms in
Sections~\ref{sec:offdiag} and~\ref{sec:exceptional}. Recall that
$M=(2T)^{2\xi}$ and $\ell=\log M$, and set
$z_m\coloneqq1-\log m/\ell$ and $v_p\coloneqq\log p/\ell$.
We exclude primes dividing $\mathfrak q_\pi$ from the sums over $p\mid m$
and from the denominators. Write $\omega(\mathfrak q)$ for the number of
prime factors of $\mathfrak q$.

\subsection{The mollifier}
The mollifier has integer frequencies and rational frequencies with
squarefree denominators. Let $P,H_2,\dots,H_5,H_\diamond$ be real
polynomials that vanish at $0$, with $P(1)=1$. Write
$r(z)\coloneqq\min(z,1-z)$. For $0<v<r(z)$ and real
coefficients $\vartheta_{ij},\vartheta'_{ij}$, put
\begin{gather*}
 \widetilde H(z,v)\coloneqq(z-v)(1-z-v)
    \sum_{i+j\le5}\vartheta_{ij}(2z-1)^i(2v)^j,\\
 \widetilde H_2(z,v)\coloneqq(z-v)(1-z-v)
    \sum_{i+j\le3}\vartheta'_{ij}(2z-1)^i(2v)^j.
\end{gather*}
Extend both functions by zero outside the triangle, and set
$\widetilde H_1\coloneqq\widetilde H-v\widetilde H_2/2$.
We refer to $P$, $H_j$, $H_\diamond$, $\widetilde H$, and $\widetilde H_2$
as the mollifier functions. Define
\begin{align*}
 \psi(\sigma_0+it)\coloneqq{}&
 \sum_{m\le M}\frac{\mu_\pi(m)}{\sqrt m}m^{-it}
 \biggl[P(z_m)+\sum_{j=2}^5 H_j(z_m)\sum_{p\mid m}v_p^j
       +H_\diamond(z_m)\sum_{\substack{p,p'\mid m\\p\ne p'}}v_p^2v_{p'}^2\biggr]\\
 &+\sum_{\substack{\mathfrak q<m,\ m\mathfrak q<M,\ (m,\mathfrak q)=1\\
           \mathfrak q\text{ squarefree},\ 1\le\omega(\mathfrak q)\le2}}
 \frac{\overline{\lambda_\pi(\mathfrak q)}\mu_\pi(m)}{\sqrt{\mathfrak qm}}
 (m/\mathfrak q)^{-it}\Bigl(\prod_{p\mid\mathfrak q}v_p\Bigr)
 \widetilde H_{\omega(\mathfrak q)}(z_m,\log\mathfrak q/\ell).
\end{align*}
For $\psi(s)$, replace the factor $(\cdot)^{-it}$ at each frequency by
$(\cdot)^{\sigma_0-s}$. The first sum is the integer part and the second
is the fractional part. The pairs $(p,p')$ in the integer part are
ordered, whereas each denominator $\mathfrak q$ occurs just once for each
$m$. We call the prime sums in the integer part \emph{marks}. The sum
attached to $H_j$ is a single mark of exponent $j$, and the sum attached
to $H_\diamond$ is a pair mark.

We work initially with smooth mollifier functions. For small
$\mathfrak w>0$, approximate $P$, $H_j$, and $H_\diamond$ on $[0,1]$ in
$H^1$ by real smooth functions supported in $(0,1+\mathfrak w)$ that
agree with the polynomials at $1$. The functions and their first
derivatives are uniformly bounded on $[0,1]$. Indeed, the polynomials vanish at
zero, so cutting them off near zero introduces a bounded first
derivative on a strip of vanishing length. At the other endpoint one
uses a smooth extension past $1$. The squared $H^1$ norm on $[0,1]$ is
the sum of the squared $L^2$ norms of the function and its weak
derivative.

For the fractional part, multiply $\widetilde H_1(z,v_p)$ and
$\widetilde H_2(z,v_p+v_{p'})$ by smooth cutoffs. These vanish within
distance $\mathfrak w$ of the two sloping edges of the triangle or of any
coordinate hyperplane $v_p=0$, and equal one at distance
$2\mathfrak w$ from all these boundaries. Their derivatives are
$O(1/\mathfrak w)$, and the cutoff for the two-prime term is symmetric in
$v_p,v_{p'}$. On a strip of width $2\mathfrak w$ along a sloping edge,
the corresponding linear factor in $\widetilde H$ and $\widetilde H_2$
is $O(\mathfrak w)$. It thus offsets the derivative of the cutoff;
the cutoffs at the coordinate hyperplanes do not depend on $z$. It follows
that the functions and their $z$-derivatives, with the weight
$\prod_{p\mid\mathfrak q}v_p$ included, are bounded by a constant times that
weight. This bound is integrable and square integrable against
$\prod_{p\mid\mathfrak q}dv_p/v_p$. It also gives an integrable majorant
when common prime coordinates on the two sides are identified.

The support of the cutoffs gives $m/\mathfrak q\ge M^\delta$ for some
fixed $\delta>0$. The sum of the absolute values of the coefficients
is bounded by a power of $T$, by
$|\mu_\pi(m)|\le\tau(m)m^\theta$ and $|\lambda_\pi(p)|\le2p^\theta$,
where $\tau$ is the divisor function. The marks do not increase this
bound: $\sum_{p\mid m}v_p\le1$, so a single mark is at most one, and the
pair mark is bounded by $(\sum_{p\mid m}v_p^2)^2\le1$. Placing the right
edge in Section~\ref{sec:crossings} sufficiently far to the right
therefore makes the fractional part $o(1)$ there. The integer part
converges uniformly there and has constant term $1$ from $m=1$.

\subsection{The shifted moment}
We use independent shifts to recover the differentiated mean square.
Set $h_T\coloneqq 2T/\log(2T)$. Let $W_T$ be the convolution of the
indicator of $[T_1-h_T,T_2+h_T]$ with a nonnegative smooth bump of integral
one supported in $[-h_T,h_T]$. The bump is a dilation of a fixed function.
Thus $W_T=1$ on $[T_1,T_2]$ and each transition lies in an interval of length
$2h_T$. For complex $a,b$ satisfying
$|a+R\xi|,|b+R\xi|\le R\xi/4$, define
\begin{multline*}
 \mathfrak M(a,b)\coloneqq\frac1T\int_{\mathbb R}W_T(t)\,
 L(1/2+it+a/\ell,\pi)\\
 {}\times L(1/2-it+b/\ell,\widetilde\pi)
 |\psi(\sigma_0+it)|^2\,dt.
\end{multline*}
We evaluate $\mathfrak M(a,b)$ uniformly on these disks with the smooth mollifier
functions fixed. Their support conditions remain in force until we
return to the polynomial functions.

The moment is holomorphic in $a$ and $b$, and the mollifier is independent
of both shifts. The compact support of $W_T$ permits differentiation
under the integral. The Dirichlet coefficients of $\widetilde\pi$ are
the conjugates of those of $\pi$, and $\xi/\ell=1/(2\log 2T)$. Thus for
integers $r_1,r_2\ge0$ the chain rule gives
\begin{multline*}
 \bigl.(-\xi)^{r_1+r_2}\partial_a^{r_1}\partial_b^{r_2}\mathfrak M(a,b)
      \bigr|_{a=b=-R\xi}\\
 =\frac1T\int W_T(t)
 \Bigl(\frac{-\partial_s}{2\log 2T}\Bigr)^{r_1}L(\sigma_0+it,\pi)\,
 \overline{\Bigl(\frac{-\partial_s}{2\log 2T}\Bigr)^{r_2}L(\sigma_0+it,\pi)}
 |\psi(\sigma_0+it)|^2\,dt.
\end{multline*}

\subsection{The approximate functional equation}
We expand the product of the two shifted $L$-functions using an even
weight chosen to cancel a pole in the ensuing diagonal calculation.
Since $|a+b|\ge3R\xi/2$, the weight
$e^{s^2}(1-4s^2\ell^2/(a+b)^2)$ is well defined. It equals one at
$s=0$ and vanishes at $s=\pm(a+b)/(2\ell)$. Put
$s_1\coloneqq1/2+it+a/\ell$, $s_2\coloneqq1/2-it+b/\ell$, and
\[
 \mathcal R(s,t)\coloneqq
 \frac{A_\pi(s_1+s)A_{\widetilde\pi}(s_2+s)}
 {A_\pi(s_1)A_{\widetilde\pi}(s_2)}.
\]
Integrate
$\Lambda(s_1+s,\pi)\Lambda(s_2+s,\widetilde\pi)/
 (A_\pi(s_1)A_{\widetilde\pi}(s_2))$
against the even weight times $ds/(2\pi is)$ on $\Re s=2$. Both
completed $L$-functions are entire, so moving the line to $\Re s=-2$
crosses only the pole at $s=0$. Applying the functional equations on
that line and replacing $s$ by $-s$ expresses the residue
$L(s_1,\pi)L(s_2,\widetilde\pi)$ as the sum of two Dirichlet series.
The first has terms
\begin{multline*}
 \frac{\lambda_\pi(n_1)\overline{\lambda_\pi(n_2)}}{\sqrt{n_1n_2}}
 (n_1/n_2)^{-it}n_1^{-a/\ell}n_2^{-b/\ell}\\
 {}\times\int_{(2)}e^{s^2}\Bigl(1-\frac{4s^2\ell^2}{(a+b)^2}\Bigr)
 (n_1n_2)^{-s}\mathcal R(s,t)\frac{ds}{2\pi is}.
\end{multline*}
Reflection interchanges the two representations and reverses the signs
of $it$. After reordering the two factors, the second series therefore
has the same coefficient structure with $(a,b)$ replaced by $(-b,-a)$.
The root numbers cancel. Since $1-s_2=s_1-(a+b)/\ell$ and
$1-s_1=s_2-(a+b)/\ell$, the multiplier of the second series is
\begin{multline*}
 \frac{A_\pi(s_1-(a+b)/\ell)A_{\widetilde\pi}(s_2-(a+b)/\ell)}
      {A_\pi(s_1)A_{\widetilde\pi}(s_2)}\\
 =\Bigl(\frac{\mathfrak q_\pi t^2}{(2\pi)^2}\Bigr)^{-(a+b)/\ell}
    \bigl(1+O_\pi(1/T)\bigr).
\end{multline*}
Here the leading imaginary parts of the logarithms in Stirling's
formula have opposite signs and cancel.

On fixed lines $\Re s=\sigma$ near or to the right of zero, Stirling's
formula bounds the $j$-th $t$-derivative of $\mathcal R(s,t)$ by
$T^{2\sigma-j}(1+|s|)^{C_j}$ up to a constant, for $|\Im s|\le T^{1/3}$.
The same formula and polynomial growth make the tails negligible against
the Gaussian. The gamma factors in the numerator have no poles in
$\Re s\ge-1/32$ for large $T$, since $\Re\mu_j\ge-\theta$,
$1/2-1/32-\theta>0$, and $a/\ell,b/\ell\to0$. These estimates are
uniform for the shifts on the circles of Section~\ref{sec:crossings}.
Moving the integration line sufficiently far to the right makes the
terms with $n_1n_2>T^{2+2\eta}$ negligible for each fixed $\eta>0$.

Write the two mollifier frequencies as $m/\mathfrak q_1$ and
$n/\mathfrak q_2$, taking the denominator to be $1$ on a side where
the frequency belongs to the integer part. We call the prime factors
of $\mathfrak q_1\mathfrak q_2$ denominator primes. On multiplying by
the mollifier, the phase in each series becomes
$(m\mathfrak q_2n_1/(n\mathfrak q_1n_2))^{-it}$. The terms with
$m\mathfrak q_2n_1\ne n\mathfrak q_1n_2$ contribute $o(1)$ to $\mathfrak M(a,b)$
by Sections~\ref{sec:offdiag} and~\ref{sec:exceptional}. We evaluate the
remaining terms, for which $m\mathfrak q_2n_1=n\mathfrak q_1n_2$.

\subsection{The unmarked diagonal}
We first compute the diagonal with neither marks nor denominator
primes. Write $D_b\coloneqq\partial_z+b$. For a compactly supported
smooth function $P$ we use the inversion formula
\[
 P(z)=\int_{(\sigma)}\widehat P(x)e^{xz}\frac{dx}{2\pi i},\qquad
 \widehat P(x)\coloneqq\int P(z)e^{-xz}\,dz.
\]
At $z=z_m$ this inserts $m^{-x/\ell}$ together with the outside factor
$e^x$. Integration by parts gives rapid decay on vertical lines; the
constants are bounded by a fixed polynomial in $|\sigma|$ times the
maximum of $e^{-\sigma z}$ on the support. Before inversion we extend
the smoothed sums over $m,n$ to all positive integers, retaining the
coprimality conditions with their respective denominators. The support
in $z>0$, together with $v<r(z)$ for the fractional part, imposes the
original cutoffs. In the fractional part we restrict the denominator
variables to the projection of the compact support onto the $v$-axis,
so the prime sums are finite.

Let $x,y$ be the inversion variables of the two mollifier functions.
The singular part of the unmarked Dirichlet series is
\[
 \frac{L(1+(a+b)/\ell+2s,\pi\times\widetilde\pi)\,
       L(1+(x+y)/\ell,\pi\times\widetilde\pi)}
      {L(1+(x+b)/\ell+s,\pi\times\widetilde\pi)\,
       L(1+(y+a)/\ell+s,\pi\times\widetilde\pi)}.
\]
To see this, take $T$ so large that
$\max(|a|,|b|)/\ell\le1/24-1/32$. On $\Re s\ge-1/32$ both
ordinary shifts then have real part at least $-1/24$. At an unramified
prime, let $i_1,j_1\in\{0,1,2\}$ be the inverse exponents and
$i_0,j_0\ge0$ the ordinary exponents. The diagonal condition is
$i_1+i_0=j_1+j_0$. The four choices with common value one have
coefficient $|\lambda_\pi(p)|^2$, with signs $+,+,-,-$ in the order
of the displayed factors. With common value $k\ge2$, there are at most
nine choices of inverse exponents. Since the inverse shifts have
nonnegative real part, the bound for the local parameters gives
$O((k+1)^2p^{-k(1-2\theta-1/12)})$ for the sum of absolute values at
that common value. Thus the remaining Euler product converges
absolutely near zero shifts, even after any fixed logarithmic
differentiation, because $4\theta+1/6<1$. At the finitely many bad
primes, the same geometric estimate gives regularity using the local
Rankin--Selberg parameter bound $p^{2\theta}$. When all shifts vanish,
each local sum is the sum of the squared moduli of the coefficients
of $L_p/L_p$ weighted by $p^{-k}$. It is therefore one, including at the
bad primes, and the residual product is one as well.

Start with $\Re x=\Re y=\ell/16$ and move $s$ to $\Re s=-1/32$.
The two reciprocal factors have arguments of real part greater than
one throughout. Only the first numerator factor requires continuation,
and the zero of $1-4s^2\ell^2/(a+b)^2$ cancels its possible pole.
Stirling's formula, polynomial growth in vertical strips, and rapid
decay give a normalized error $O(T^{-1/16+o(1)}M^{(1+\varepsilon)/8})$
on the displaced line.

At the residue $s=0$, move $x,y$ to fixed lines
$\Re x=\Re y=\sigma_2>2+|a|+|b|$. On these lines the Euler products
to the right of one and their reciprocals are bounded by powers of
$\ell$, as follows from summing $|\lambda_\pi(p)|^2p^{-1-1/\ell}$ and
the absolutely convergent higher terms. Rapid decay therefore permits
truncation at $|\Im x|,|\Im y|\le\ell^{1/10}$. On the truncated lines
we use
\[
 L(s,\pi\times\widetilde\pi)
 =\frac{\Res_{u=1}L(u,\pi\times\widetilde\pi)}{s-1}+O(1).
\]
The relative error in the four polar factors is $O(\ell^{-9/10})$,
and absolute convergence makes the residual product tend uniformly to
one. The resulting rational functions grow at most polynomially on
the fixed vertical lines, so dominated convergence against the
transforms gives the leading term
\[
 \frac{(x+b)(y+a)}{(x+y)(a+b)}.
\]

\subsection{Marked primes}
A prime marked on both sides contributes an additional term beyond
the product of the two single-mark averages. To track the two
conditions $p\mid m$ and $p\mid n$, insert $1+u_1v_p^j$ and
$1+u_2v_p^k$, respectively, at the indices divisible by $p$, and
work modulo $u_1^2,u_2^2$. After removing the unmarked local factor,
the coefficient of $u_1$ at $p$ is
\[
 v_p^j|\lambda_\pi(p)|^2
 \bigl(p^{-1-(x+y)/\ell}-p^{-1-(x+b)/\ell-s}\bigr)
 +O\bigl(v_p^jp^{-2+4\theta+1/6}\bigr).
\]
Interchanging the sides gives the coefficient of $u_2$. When extracting
$u_1u_2$ at the same prime, only the term with both inverse exponents
one contributes to first order. On the residue line the higher-power
errors sum to $O(\ell^{-j})$, $O(\ell^{-k})$, and $O(\ell^{-j-k})$,
respectively. On the truncated residue contours the unmarked normalized
local factors at bounded primes tend to one, while at large primes their
deviations are uniformly summable. Dividing by them in the coefficient
extraction thus preserves these error estimates. For distinct marked
primes, extending the product of the two prime sums to include equality
changes it by $O(\ell^{-j-k})$, since
$\sum_p(\log p)^{j+k}p^{-2+4\theta}<\infty$.

Logarithmic differentiation of $L(s,\pi\times\widetilde\pi)$ at
$1+\varkappa/\ell$, followed by removal of the higher prime powers,
gives
\[
 \sum_p|\lambda_\pi(p)|^2v_p^jp^{-1-\varkappa/\ell}
 =\frac{(j-1)!}{\varkappa^j}+O(\ell^{-j}).
\]
Consequently, relative to the leading unmarked term, the coefficients
of $u_1$, $u_2$, and $u_1u_2$ at the residue are, up to integrable
$o(1)$ errors,
\begin{gather*}
 f_j=(j-1)!\bigl((x+y)^{-j}-(x+b)^{-j}\bigr),\qquad
 g_k=(k-1)!\bigl((x+y)^{-k}-(y+a)^{-k}\bigr),\\
 f_jg_k+(j+k-1)!(x+y)^{-j-k}.
\end{gather*}
The additional term on the second line comes from a prime common to
the two marks.

On the displaced line $\Re s=-1/32$ the prime sums are absolutely
bounded, since $1/16+\Re b/\ell-1/32$ and $1/8$ are bounded below by a
fixed positive constant, and the same holds with $a$ in place of $b$.
At large Mellin heights we use absolute majorants with the marked
primes omitted from the residual product, so no division by a small
local factor is needed. The dual calculation replaces $(a,b)$ by
$(-b,-a)$ throughout; we choose $\sigma_2$ large enough for both.

\subsection{Denominator primes}
The leading local factor at a denominator prime depends on whether
that prime occurs on one side or on both. Suppose first that
$p\mid\mathfrak q_1$ and $p\nmid\mathfrak q_2$. The left denominator
is squarefree and coprime to $m$, so the diagonal condition gives
$\ord_p n_1=1+\ord_p n+\ord_p n_2$. Write $r=\ord_p n$ and
$j=\ord_p n_2$. With the mollifier function kept outside, the exact
unmarked local factor is
\begin{multline*}
 \overline{\lambda_\pi(p)}\sum_{r=0}^2\sum_{j\ge0}
 \overline{\mu_\pi(p^r)}\lambda_\pi(p^{1+r+j})
 \overline{\lambda_\pi(p^j)}\\
 {}\times p^{-1-r-j-(s+a/\ell)(1+r+j)-(s+b/\ell)j-ry/\ell}.
\end{multline*}
The minimal exponents occur at $r=j=0$, when $\ord_p n_1=1$.
The numerator coefficient $\overline{\lambda_\pi(p)}$ pairs with the
ordinary coefficient $\lambda_\pi(p)$, also in the reflected series.
The leading factor is thus $|\lambda_\pi(p)|^2p^{-1-a/\ell-s}$.
A prime dividing $\mathfrak q_2$ alone gives the same factor with $b$
in place of $a$. A mark at a denominator prime on the opposite side,
whether single or part of a pair, requires a positive inverse exponent
($r>0$ in the displayed factor) and retains the corresponding mark
weight.

If $p$ divides both denominators, their copies of $p$ cancel in the
diagonal equation. Both inverse exponents are zero and the two ordinary
exponents are equal. The local factor is then
\[
 \frac{|\lambda_\pi(p)|^2}{p}
 \sum_{j\ge0}|\lambda_\pi(p^j)|^2p^{-j(1+2s+(a+b)/\ell)},
\]
whose leading term is $|\lambda_\pi(p)|^2/p$. In either case exponents
beyond the minimal ones carry a further factor
$p^{-1+2\theta+1/12}$, giving summable errors
$O(p^{-2+4\theta+1/6})$ up to logarithms. The ordinary local factor
that is replaced is $1+O(p^{-1+2\theta+1/12})$ uniformly at these
large primes, so dividing by it preserves the leading term with the
same summable error. The error sums tend to zero because the cutoffs
force all denominator primes to exceed a fixed power of $M$.

For fixed denominator primes we invert only in $z$, keeping their
$v_p$ fixed. Let $v=\sum_{p\mid\mathfrak q}v_p$ on the side under
consideration. The support condition $z\ge v$ bounds the transform
on $\Re x=\ell/16$, after multiplication by $e^x$ and integration
by parts, by $M^{(1-v)/16}$ times a polynomial in $\ell$ and any
inverse power of $1+|\Im x|$. On $\Re s=-1/32$, the leading factor
at an unshared prime is at most $O(p^{1/32})$ times its unshifted size,
since $p\le M$ gives $p^{|a|/\ell}\le e^{|a|}$, and likewise for $b$.
We use this bound only at denominator primes. The resulting factor
$\mathfrak q^{1/32}$ on a given side is absorbed by the saving
$\mathfrak q^{-1/16}=M^{-v/16}$ from the support of the transform.

At the residue, the differentiated pole calculation and partial
summation give the vague convergence of
$\sum_p|\lambda_\pi(p)|^2p^{-1}\delta_{v_p}$ to $dv/v$ away from zero.
On compact subintervals of $v_p>0$ the masses are bounded, as one
also sees by dividing the prime measure~\eqref{eq:pairmeasure} by
$v_p^2$. Products of the measures converge to products of $dv/v$ for
the smooth kernels under consideration. When two primes are averaged
independently, the equal-prime terms have mass $o(1)$: each individual
mass is $O(p^{-1+2\theta})$, and $p\ge M^\delta$ after decreasing
$\delta$ if necessary. In contrast, for a prime specified to occur in
both denominators the two weights $v_p$ convert $dv/v$ into $v\,dv$.
These bounds justify termwise inversion for all choices of denominator
primes.

\subsection{The main term}
We assemble the diagonal into a kernel in the two shift variables.
For a function $A$ that depends on the shifts, write
$A^{\leftrightarrow}$ for $A$ with $a$ and $b$ interchanged, leaving all
other arguments fixed. Set
\begin{align*}
 \Omega_\varnothing\coloneqq{}&D_bP
 -\sum_{j=2}^5(j-1)\int_0^ze^{-bu}u^{j-2}H_j(z-u)\,du
 +\frac12\int_0^ze^{-bu}u^2H_\diamond(z-u)\,du\\
 &+\int_0^{r(z)}e^{-av}D_b\widetilde H(z,v)\,dv,\\
 \Omega_j\coloneqq{}&D_bH_j-2\cdot\mathbf 1_{j=2}
                 \int_0^ze^{-bu}H_\diamond(z-u)\,du\quad(2\le j\le5),\\
 \Omega_\diamond\coloneqq{}&D_bH_\diamond,\\
 U\coloneqq{}&\Omega_\varnothing+\sum_{j=2}^5\frac{(1-z)^j}{j}\Omega_j
                  +\frac{(1-z)^4}{24}\Omega_\diamond,\\
 \widetilde\Omega(z,v)\coloneqq{}&D_b\widetilde H_1(z,v)
                +\int_0^{r(z)-v}e^{-au}D_b\widetilde H_2(z,v+u)\,du,
\end{align*}
where functions without displayed arguments are evaluated at $z$.
For $2\le j,k\le5$ define
\begin{gather*}
 \mathfrak c_{jk}\coloneqq
   \frac{(j-1)!(k-1)!+(j+k-1)!}{(j+k)!}-\frac1{jk},\\
 \mathfrak c_{j\diamond}\coloneqq
   \frac{(j-1)!+2(j+1)!}{(j+4)!}-\frac1{24j},\qquad
 \mathfrak c_{\diamond\diamond}\coloneqq\frac{97}{8!}-\frac1{24^2}.
\end{gather*}
The kernel for the polynomial mollifier functions is
\begin{align}
 F(a,b)\coloneqq\int_0^1\Bigl[&UU^{\leftrightarrow}
  +\sum_{j,k=2}^5\mathfrak c_{jk}(1-z)^{j+k}\Omega_j\Omega_k^{\leftrightarrow}\notag\\
 &+\sum_{j=2}^5\mathfrak c_{j\diamond}(1-z)^{j+4}
       (\Omega_j\Omega_\diamond^{\leftrightarrow}+\Omega_\diamond\Omega_j^{\leftrightarrow})\notag\\
 &+\mathfrak c_{\diamond\diamond}(1-z)^8\Omega_\diamond\Omega_\diamond^{\leftrightarrow}
  +\int_0^{r(z)}v\,\widetilde\Omega\,\widetilde\Omega^{\leftrightarrow}\,dv\notag\\
 &+\int_0^{r(z)}\frac{v^3}{12}
            D_b\widetilde H_2(z,v)D_a\widetilde H_2(z,v)\,dv\Bigr]dz .
 \label{eq:diagonal-kernel}
\end{align}
The last two integrals inside the brackets correspond to denominators
with one and two common primes, respectively.

Let $F_{\mathfrak w}$ be the corresponding kernel for the smooth
mollifier functions. For the integer part we use the smooth
approximations to $P$, $H_j$, and $H_\diamond$. For the fractional part,
let $\widetilde H_{1,\mathfrak w}(z,v)$ and
$\widetilde H_{2,\mathfrak w}(z,v,u)$ denote the cutoff versions of
$\widetilde H_1(z,v)$ and $\widetilde H_2(z,v+u)$, extended by zero. In
$\Omega_\varnothing$ replace $\widetilde H(z,v)$ by
\[
 \widetilde H_{1,\mathfrak w}(z,v)
   +\frac12\int_0^v\widetilde H_{2,\mathfrak w}(z,u,v-u)\,du.
\]
In $\widetilde\Omega$ replace $\widetilde H_1(z,v)$ and
$\widetilde H_2(z,v+u)$ by $\widetilde H_{1,\mathfrak w}(z,v)$ and
$\widetilde H_{2,\mathfrak w}(z,v,u)$, respectively. At each fixed $z$
replace the entire last $v$-integral in~\eqref{eq:diagonal-kernel} by
\begin{equation}\label{eq:shared-prime-pair}
 \frac12\iint_{u,v>0}uv\,
     D_b\widetilde H_{2,\mathfrak w}(z,v,u)
     D_a\widetilde H_{2,\mathfrak w}(z,v,u)\,du\,dv .
\end{equation}

\begin{proposition}\label{prop:main-term}
For fixed smooth mollifier functions and shifts as above,
\begin{equation}\label{eq:main-term}
 \mathfrak M(a,b)=\frac{F_{\mathfrak w}(a,b)
        -e^{-(a+b)/\xi}F_{\mathfrak w}(-b,-a)}{a+b}+o(1).
\end{equation}
\end{proposition}

\begin{proof}
The Mellin inversion converts the rational factors into derivatives
and convolutions. For $l\ge1$ use
\[
 (x+y)^{-l}=\int_0^\infty e^{-(x+y)t}\frac{t^{l-1}}{(l-1)!}\,dt.
\]
Then $z=1-t$ ranges over $[0,1]$ in the integral, since $t\ge0$ and
the mollifier functions vanish for $z\le0$. Thus $(x+y)^{-l}$ inserts
the density $(1-z)^{l-1}/(l-1)!$. A numerator $x+b$ gives $D_b$ on
the left mollifier function, whereas $(x+b)^{-l}$ gives convolution
with $e^{-bu}u^{l-1}/(l-1)!$ over $0\le u\le z$.

The contributions from the marks are indexed by partial matchings.
At the first residue the unmarked factor is
$(x+b)(y+a)/((x+y)(a+b))$, with $x,y$ the variables of $z_m,z_n$.
Expanding each mark gives either a single $v_p^j$ from $H_j$ or a
product $v_p^2v_{p'}^2$ from $H_\diamond$. The primes on either side
are distinct, so any coincidence pairs exactly one factor on the
left with one on the right. An unmatched factor $v_p^j$ on the left
contributes $(j-1)!((x+y)^{-j}-(x+b)^{-j})$; on the right it gives
the same expression with $y+a$ in place of $x+b$. For a matched pair
$v_p^j,v_p^k$ the first-order term has both inverse indices equal to
one and is $|\lambda_\pi(p)|^2v_p^{j+k}p^{-1-(x+y)/\ell}$.
Logarithmic differentiation at the Rankin--Selberg pole gives
$(j+k-1)!(x+y)^{-j-k}$ for this pair. After specifying the matching,
we may extend the distinct-prime sums to independent sums. The extra
terms put two formerly independent factors at the same prime,
including any such coincidence on one side. For
combined weight $v_p^i$ their total is bounded by
$\ell^{-i}\sum_p(\log p)^ip^{-2+4\theta+1/6}=o(1)$.
On the displaced contour the prime exponents have real parts greater
than one by a fixed positive amount. Since there are at most four
factors, the same transform bounds apply there.

The negative terms of unmatched factors give the convolutions in
$\Omega_\varnothing$ and $\Omega_2$. For a single mark of exponent
$j$, the negative term changes $x+b$ to $-(j-1)!(x+b)^{1-j}$, so the
convolution kernel is $-(j-1)u^{j-2}e^{-bu}$. For a pair mark there
are two choices of a single negative term. Each gives $-(x+b)^{-1}$
times the positive term of the remaining factor, producing the
convolution in $\Omega_2$. Taking both negative terms gives
$(x+b)^{-3}$, whose inverse kernel is $e^{-bu}u^2/2$.

The remaining factors contribute powers $(x+y)^{-i}$. Together with
the original $(x+y)^{-1}$ they insert $(1-z)^i/i!$. After removing
the corresponding power of $1-z$, the mean of a single mark is $1/j$
and that of a pair mark is $1/24$. For two single marks of exponents
$j,k$, the empty matching contributes $(j-1)!(k-1)!$ and the matched
pair contributes $(j+k-1)!$. For a single mark of exponent $j$ against
a pair mark, the empty matching contributes $(j-1)!$, and each of
the two one-pair matchings contributes $(j+1)!$. For two pair marks
the empty matching contributes $1$, the four one-pair matchings
contribute $4\cdot3!$, and the two matchings of both pairs contribute
$2(3!)^2$, for a total of $97$. Subtracting the products of the means,
which already occur in $UU^{\leftrightarrow}$, gives $\mathfrak c_{jk}$,
$\mathfrak c_{j\diamond}$, and $\mathfrak c_{\diamond\diamond}$.

The denominator contributions are indexed by the number of common
primes. If $\mathfrak q_1,\mathfrak q_2$ have $i,j$ prime factors with
$l$ in common, there are $\binom il\binom jl l!$ ways of identifying
those coordinates in the ordered lists. Each denominator is counted
once, so the coefficient of the resulting integral is
$\binom il\binom jl l!/(i!j!)=1/(l!(i-l)!(j-l)!)$. An unshared prime
inserts $e^{-av}$ on the left or $e^{-bv}$ on the right. Its weight
$v_p$ cancels the $1/v_p$ in the prime measure.

With no common prime, the contribution of a two-prime denominator
on the left is
\[
 \frac12\int_0^{r(z)}e^{-av}vD_b\widetilde H_2(z,v)\,dv
\]
for the polynomial functions: after fixing the sum $v$ of the two
coordinates, the first coordinate runs from $0$ to $v$. Together
with the single-prime term involving $D_b\widetilde H_1$, this gives
the denominator integral in $\Omega_\varnothing$ because
$\widetilde H_1+v\widetilde H_2/2=\widetilde H$. The moving upper
endpoint contributes nothing because $\widetilde H_2$ vanishes on
the sloping edges. With the cutoffs in place the first-coordinate
integration instead gives the integral of
$\widetilde H_{2,\mathfrak w}(z,u,v-u)$ in the definition of
$F_{\mathfrak w}$.

With one common prime the two weights leave $v\,dv$. Either side
may also contain one unshared prime; summing those possibilities
gives $\widetilde\Omega$ and $\widetilde\Omega^{\leftrightarrow}$, with the specified
replacements in the smooth case. With two common primes both
coordinates are shared, so there is no exponential factor. Their
measure is $uv\,du\,dv$, and the matching coefficient is $1/2$.
This gives~\eqref{eq:shared-prime-pair}. Without cutoffs the integrand
is supported on $u+v\le r(z)$, and the differentiated polynomial
factors depend only on $z$ and the sum $v_{\Sigma}=u+v$. Integrating over
the first coordinate gives the density
$\frac12\int_0^{v_{\Sigma}}u(v_{\Sigma}-u)\,du=v_{\Sigma}^3/12$.
Hence removing the cutoffs gives the entire last integral in~\eqref{eq:diagonal-kernel}.
There are no further cases, since each denominator has at most two
prime factors.

The dual diagonal uses $(-b,-a)$ in place of $(a,b)$. Uniformly on the
shift bidisc, its multiplier is $e^{-(a+b)/\xi}+o(1)$ since on the
support of $W_T$ one has
$\log(\mathfrak q_\pi t^2/(2\pi)^2)=2\log 2T+O_\pi(1)$ and
$\ell=2\xi\log 2T$. The denominator for the dual residue is
$-(a+b)$, giving the minus sign in the numerator of the moment
formula. The bound $|a+b|\ge 3R\xi/2$ on the bidisc ensures that the
residue denominator causes no loss of uniformity. The mass of $W_T$
is $T+o(T)$, so the normalization by $T$ introduces no further factor.
\end{proof}

Let $C_{\mathfrak w}$ be the limiting mean square in
Section~\ref{sec:crossings} for the smoothed mollifier. Cauchy's
formula gives it by applying $Q(-\xi\partial_a)Q(-\xi\partial_b)$
to the main term in~\eqref{eq:main-term} at $a=b=-R\xi$; all
degrees are fixed before $T\to\infty$. As $\mathfrak w\to0$, the
$H^1$ approximation controls the integer terms, and the integrable
bounds for the cutoff functions and their $z$-derivatives control
the denominator integrals by dominated convergence. The convergence
$F_{\mathfrak w}\to F$ is uniform on the circles of
Section~\ref{sec:crossings}. Thus $C_{\mathfrak w}$ tends to the
value $C$ obtained by the same differentiation with $F$ in place
of $F_{\mathfrak w}$.

\section{The off-diagonal terms}\label{sec:offdiag}

We bound the off-diagonal terms of Section~\ref{sec:mollifier} by
expanding the shifted sums spectrally. The continuous and tempered
cuspidal spectra admit estimates at each level. For the exceptional
spectrum we use an inequality averaged over the levels, and complete
the proof in Section~\ref{sec:exceptional}. We fix the shifts $a,b$
and omit them from the notation.

Write the mollifier frequencies as $m/\mathfrak q_1$ and
$n/\mathfrak q_2$, where each denominator is $1$ or a product of one
or two distinct good primes. Put
\[
 d\coloneqq\gcd(m\mathfrak q_2,n\mathfrak q_1),\qquad
 \mathfrak a\coloneqq m\mathfrak q_2/d,\qquad
 \mathfrak b\coloneqq n\mathfrak q_1/d.
\]
The integers $\mathfrak a,\mathfrak b$ are positive and coprime. The
product of the coefficient denominators is
$\sqrt{mn\mathfrak q_1\mathfrak q_2}=d\sqrt{\mathfrak a\mathfrak b}$,
and $d^2\mathfrak a\mathfrak b=(m\mathfrak q_1)(n\mathfrak q_2)\le M^2$.
For each triple $(d,\mathfrak a,\mathfrak b)$ let
$C_d(\mathfrak a,\mathfrak b)$ be the sum, over all choices giving
that triple, of the absolute values of the products of the two
coefficient numerators, including the mollifier functions and marks.
Let $E_{\mathfrak a,\mathfrak b}$ be the integral before division by $T$
of either piece of the approximate functional equation of
Section~\ref{sec:mollifier}, weighted by $W_T(t)$ and
$(\mathfrak a/\mathfrak b)^{-it}$, with the terms
$\mathfrak a n_1=\mathfrak b n_2$ removed. The triangle inequality
bounds the corresponding unnormalized off-diagonal contribution by
the sum in the following theorem.

\begin{theorem}\label{thm:offdiag}
For every $\varepsilon>0$,
\begin{equation}\label{eq:offdiag}
 \sum_{d,\mathfrak a,\mathfrak b}
 \frac{C_d(\mathfrak a,\mathfrak b)}{d\sqrt{\mathfrak a\mathfrak b}}
 |E_{\mathfrak a,\mathfrak b}|
 \ll_{\pi,\varepsilon}T^{1/2+\varepsilon}(M^2+T^\theta M^{2-4\theta}).
\end{equation}
\end{theorem}

The exponents $1/2+4\xi$ and $1/2+\theta+4\xi(1-2\theta)$ are
both less than one because $\xi<1/8$. Choosing $\varepsilon$ smaller
than both savings gives $o(T)$ for the unnormalized off-diagonal terms,
uniformly in the shifts on the bidisc. Throughout we write
$\mathrm{e}(x)\coloneqq\exp(2\pi ix)$.

\subsection{The coefficients}
We first bound the coefficient weights in a dyadic range of levels.
Fix $d$, restrict to the pairs for which $C_d(\mathfrak a,\mathfrak b)>0$,
and write $B<q\le2B$ for $q=\mathfrak q_\pi\mathfrak a\mathfrak b$.
Then
\begin{equation}\label{eq:weights}
 \begin{gathered}
 \levwt_{\mathfrak a,\mathfrak b}\coloneqq
      \frac{C_d(\mathfrak a,\mathfrak b)^2}{d^{4\theta}},\\
 \sum_{\mathfrak a,\mathfrak b}\levwt_{\mathfrak a,\mathfrak b}^2
         \ll_\varepsilon BT^\varepsilon,\qquad
 \sum_{\mathfrak a,\mathfrak b}\levwt_{\mathfrak a,\mathfrak b}
         \ll_\varepsilon BT^\varepsilon.
 \end{gathered}
\end{equation}
There are $O_\varepsilon(B^{1+\varepsilon})$ coprime pairs in the
range, so Cauchy--Schwarz will give the second estimate from the
first.

For a fixed triple the denominators divide $d\mathfrak b$ and
$d\mathfrak a$, respectively. They determine $m,n$, so the number
of choices is at most $\tau(d\mathfrak a)\tau(d\mathfrak b)
\ll_\varepsilon T^\varepsilon$. A prime $l$ occurs with total
exponent $2\ord_l d+\ord_l(\mathfrak a\mathfrak b)$ in the four
factors. If $l\nmid d\mathfrak q_\pi$ and
$l\,\|\,\mathfrak a\mathfrak b$, the unique nontrivial local
coefficient has modulus $|\lambda_\pi(l)|$. At every other prime
the local factor is at most
$2^4l^{\theta(2\ord_l d+\ord_l(\mathfrak a\mathfrak b))}$.
The product of the factors $2^4$ is $O_\varepsilon(T^\varepsilon)$,
and the marks and the weights of the denominator primes are bounded.
Consequently,
\[
 C_d(\mathfrak a,\mathfrak b)\ll_\varepsilon
 T^\varepsilon d^{2\theta}g_d(\mathfrak a\mathfrak b),
\]
where $g_d$ is the multiplicative function specified by
$g_d(l)=|\lambda_\pi(l)|$ for $l\nmid d\mathfrak q_\pi$ and
$g_d(l^j)=l^{j\theta}$ in all other cases with $j\ge1$.

The fourth powers of $g_d$ satisfy
\[
 \sum_{n\ge1}\frac{g_d(n)^4}{n^{1+\varepsilon}}
 \ll_{\pi,\varepsilon}d^\varepsilon.
\]
Indeed, at good primes away from $d$,
$|\lambda_\pi(l)|^4=|1+\lambda_{\Ad\pi}(l)|^2
\le2+2|\lambda_{\Ad\pi}(l)|^2$. For the resulting prime series,
apply Rankin--Selberg theory to each cuspidal constituent of $\Ad\pi$
and Cauchy--Schwarz to their finite sum. The higher prime powers
are summable because $2(1-4\theta)>1$. The primes dividing
$d\mathfrak q_\pi$ enlarge the Euler product by at most
$\prod_{l\mid d\mathfrak q_\pi}(1+O(l^{-1+4\theta}))
\ll_{\pi,\varepsilon}d^\varepsilon$, since each sufficiently large
factor is at most $l^\varepsilon$. We sum over
$\mathfrak a\mathfrak b\ll B$ with at most divisor multiplicity.
Taking the small exponents in these estimates successively gives
\eqref{eq:weights}.

\subsection{Reduction to a common shift}
We localize the shifted sums so that the Fourier phase in the shift
is independent of the level. Let
$q=\mathfrak q_\pi\mathfrak a\mathfrak b\asymp B$ and
$\mathfrak a n_1\asymp\mathfrak b n_2\asymp Y$. Write
$h\coloneqq\mathfrak a n_1-\mathfrak b n_2\ne0$, and separate the two
signs of $h$. We use dyadic ranges $D<|h|\le2D$ starting at $D=1/2$.
Up to negligible tails, for any fixed $\eta>0$ these ranges satisfy
\begin{equation}\label{eq:ranges}
 Y\ll T^{1+\eta}\sqrt B,\qquad D\ll YT^{-1+\eta},\qquad
 D\ll T^{2\eta}\sqrt B.
\end{equation}

To prove the localization, insert a smooth function of
$n_1n_2/T^{2+2\eta}$ that equals one up to $1$ and vanishes from $2$
on. After $J$ integrations by parts in $t$ the oscillatory integral
has a factor $(T|\log(\mathfrak a n_1/(\mathfrak b n_2))|)^{-J}$,
with logarithmic losses of fixed order $J$ and a factor $T^{O(\eta)}$
from the Mellin line. The truncated absolute sum is bounded by a
power of $T$, so a sufficiently large $J$ gives an arbitrarily small
contribution from
$|\log(\mathfrak a n_1/(\mathfrak b n_2))|>T^{-1+\eta}$.
For the remaining terms $\mathfrak a n_1$ and $\mathfrak b n_2$ are
comparable, their product is at most
$2\mathfrak a\mathfrak b T^{2+2\eta}$, and their difference is
$O(\mathfrak b n_2T^{-1+\eta})$. These bounds give~\eqref{eq:ranges}.

Choose a smooth dyadic partition in $\mathfrak b n_2$ with
$1/2\le\mathfrak b n_2/Y\le2$. Insert in $\mathfrak a n_1/Y$ a
bump equal to one on $[1/4,4]$ and supported in $[1/8,8]$. The terms
changed by this bump have
$|\log(\mathfrak a n_1/(\mathfrak b n_2))|$ bounded below. The dyadic
intervals for $|h|$ are sharp, half-open, and the same for every
pair. With sufficiently large implied constants in~\eqref{eq:ranges},
we discard only whole dyadic ranges of $(Y,D)$ that violate those
bounds. In retained ranges we keep the original oscillatory integral
without imposing a sharp cutoff on the logarithmic phase.

After extracting $T$, each summand consists of
$\lambda_\pi(n_1)\overline{\lambda_\pi(n_2)}/\sqrt{n_1n_2}$ times a
smooth weight in $x_1=\mathfrak a n_1/Y$, $x_2=\mathfrak b n_2/Y$,
and $u=|h|/D$. In these variables the phase is
$(1\pm Du/(Yx_2))^{-it}$ and is independent of $x_1$. On fixed
compact positive intervals for $x_1,x_2,u$, derivatives of order $j$
of the weight are $O_j(T^{O_j(\eta)})$. In fact $TD/Y\ll T^\eta$
controls differentiation of the oscillatory factor, and the Mellin
integral on $\Re s=\eta$ and Stirling's formula give the derivative
bounds for the approximate functional equation, including its dual
factor.

Take a smooth cutoff in $u$ equal to one for $1\le u\le2$.
Expand the weight in a Fourier series in $x_1,x_2$, using larger
fixed cutoffs in these variables. The expansion separates the two
smooth functions of $x_1,x_2$ in each product, with the dependence
on $u$ confined to the scalar coefficient. For fixed $A,J$, $A$
integrations by parts bound the coefficient of $(k_1,k_2)$ and its
first $J$ derivatives in $u$ by
$O(T^\varepsilon(1+|k_1|+|k_2|)^{-A})$, with $\eta$ sufficiently
small. The Sobolev norms of the factors grow at most polynomially in
the frequencies. Taking $A$ larger than the sum of the fixed Sobolev
losses plus four makes the resulting bounds summable. The triangle
inequality in each weighted Hilbert norm below therefore reduces us
to a single mode.

\subsection{Spectral decomposition}
For fixed $h$, we express the shifted sum as a Fourier coefficient
of a product of two automorphic vectors. We apply
\cite[Theorem~2]{BH} with both representations equal to $\pi$, in the
notation of~\cite[Theorem~5.3]{AT} and with items 3--5 of the
erratum~\cite{BHerr}. In particular, both reflection parities occur.
The vectors are the inverse Kirillov transforms of the compactly
supported smooth weights extended by zero to the negative
half-line~\cite[(36)--(37), (87)]{BH}. Translation by the finite
scalings gives the classical pullbacks by $\diag(\mathfrak a,1)$ and
$\diag(\mathfrak b,1)$. The Fourier coefficient at $h$ of the product
of these lifted vectors is the sum over $n_1,n_2$ with
$\mathfrak a n_1-\mathfrak b n_2=h$. The second vector is conjugated,
so the product has trivial central character. We use probability
measure for its spectral decomposition. The residual spectrum has
zero Fourier coefficient at every nonzero shift.

For $h>0$, after extracting $T$, the individual spectral terms are
\[
 \frac{\lambda_j^{(\iota)}(h)}{\sqrt h}W_{j,\iota}(h/Y;u).
\]
On the cuspidal spectrum $j$ runs over new representations of
conductor dividing $q$, and $\iota$ indexes the orthonormal oldform
translates of~\cite[(39)--(40)]{BH}. The corresponding coefficient
$\lambda_j^{(\iota)}(h)$ is a linear combination of
$\sqrt l\,\mathbf 1_{l\mid h}\lambda_j(h/l)$ over the scaling divisors
$l\mid\iota$. The continuous spectrum in~\cite[(47)--(50)]{BH}
consists of induced pairs $(\nu_{\mathrm{Eis}},\nu_{\mathrm{Eis}}^{-1})$ of unitary
id\`ele-class characters with $\cond(\nu_{\mathrm{Eis}})^2\mid q$ and
$\iota\mid q/\cond(\nu_{\mathrm{Eis}})^2$, where all conductors are finite.
Its coefficients satisfy
$|\lambda_j^{(\iota)}(h)|\ll_\varepsilon(\iota,h)h^\varepsilon$
by~\cite[(5.2)]{AT}. Interchanging the two factors and conjugating
reduces negative shifts to positive shifts.

Let $\lambda_{\Delta,j}$ be the Casimir eigenvalue and put
$\mathfrak s_j=\sqrt{1/4-\lambda_{\Delta,j}}$ for exceptional Maa\ss{} forms
and $\mathfrak s_j=0$ otherwise, including discrete series and Eisenstein
series. For a nonnegative integer $m$, let $S^m$ denote the norm
whose square is the sum of squared $L^2$ norms of all words of length
at most $m$ in a fixed basis of right Lie derivatives. At fixed
weight functions the derivatives of the lifted vectors have bounded
sup norms, with polynomial dependence on the two Fourier frequencies.
This follows from~\cite[(87) and Lemma~5]{BH} with the erratum, or
from the Sobolev inequality at fixed level applied to each
differentiated cusp form.

\begin{lemma}\label{lem:refine}
For fixed integers $A,k,l\ge0$ and $0<y\le1$,
\begin{equation}\label{eq:refine}
 \sum_{j,\iota}(1+|\lambda_{\Delta,j}|)^{2A}y^{2\mathfrak s_j}
 \bigl|(y\partial_y)^k\partial_u^l W_{j,\iota}(y;u)\bigr|^2
 \ll T^\varepsilon y^{1-\varepsilon},
\end{equation}
where the sum includes the integral over the continuous spectrum.
\end{lemma}

\begin{proof}
We retain the improvement at each representation by multiplying the
normalized Whittaker function of~\cite[(27)--(28)]{BH} by
$y^{\mathfrak s_j}$ before estimating it. For a vector $\phi$ of weight
$k'$, \cite[(89)]{BH} and~\cite[(27)--(28)]{BH} give
\begin{multline*}
 y^{\mathfrak s_j}|W_\phi(y)|\ll_\varepsilon
 (q(1+|\lambda_{\Delta,j}|))^\varepsilon\\
 {}\times(1+|k'|+\sqrt{|\lambda_{\Delta,j}|})^2
 y^{1/2-\varepsilon}\|\phi\|_2,
\end{multline*}
uniformly because $\mathfrak s_j\le7/64$. Apply this bound in the weight
expansion used in the proof of~\cite[Lemma~4]{BH}. Differentiation
along the diagonal subgroup realizes $y\partial_y$, so we apply
that derivative to the vector before using the Whittaker estimate.
At fixed $y$ the factor $y^{\mathfrak s_j}$ is constant on the representation.
Cauchy--Schwarz in $k'$ with the square-summable factor
$(1+|k'|)^{-1}$ leaves its reciprocal to be absorbed by angular
differentiation. Each power of the Casimir is a differential operator
of twice that order. Thus a fixed $S^m$ norm of the projected vector
controls the contribution of each representation, since projection
commutes with the Lie derivatives. The derivatives in $u$ can be
taken on the vectors as well because projection and the Whittaker
map are linear and continuous in these norms.

Squaring and summing with~\cite[(85)]{BH} and the argument
of~\cite[(104)--(105)]{BH}, using the extra Casimir powers for $A$,
gives~\eqref{eq:refine}, with auxiliary epsilons decreased as needed.
By Plancherel the estimate also holds for any subcollection of
representations with the sum of the corresponding projected squared
Sobolev norms on the right.
\end{proof}

In the applications $y\asymp D/Y\gg T^{-2}$. We can therefore
absorb $y^{-\varepsilon}$ in a power $T^\varepsilon$ by taking the
auxiliary epsilon smaller.

\subsection{The continuous spectrum}
We use Cauchy--Schwarz to sum the continuous spectral weights at a
fixed level. The argument of~\cite[Remark~12]{BH} gives the estimate
of~\cite[(5.8)]{AT} with exponent $1/2-\varepsilon$ and a factor
$\ll B^{1/4+\varepsilon}$. Indeed, by~\cite[Lemma~2]{BH} the continuous
spectral mass in the parameter range $[-X,X]$, $X\ge1$, is
$O_\varepsilon(Xq^{1/2+\varepsilon})$, including divisor multiplicity;
the square part of $\mathfrak a\mathfrak b$ is at most
$\mathfrak a\mathfrak b$. Summing dyadically in the parameter bounds
its integral against $(1+|\lambda_{\Delta,j}|)^{-2}$ by
$O_\varepsilon(q^{1/2+\varepsilon})$. Apply Cauchy--Schwarz
with~\eqref{eq:refine} for $A=1$, $\mathfrak s_j=0$, $y=h/Y$, and $u=h/D$.
The resulting $L^1$ bound for the weights is
$O_\varepsilon(T^\varepsilon B^{1/4}(h/Y)^{1/2-\varepsilon})$.

To account for the Fourier coefficients and restore the factor $T$,
multiply this bound by $Th^{-1/2+\varepsilon}(q,h)$. Write $h\sim D$
for $D<h\le2D$. The elementary divisor bound
\[
 \sum_{h\sim D}(q,h)
 \le\sum_{l\mid q,\,l\le2D}l\lfloor2D/l\rfloor
 \ll Dq^\varepsilon
\]
then sums the coefficients over the shift. By~\eqref{eq:ranges} we
have $D/\sqrt Y\ll T^{-1/2+O(\eta)}B^{1/4}$. The continuous spectrum
therefore contributes, for one pair,
\[
 \ll T^{1+\varepsilon}B^{1/4}D/\sqrt Y
 \ll T^{1/2+O(\varepsilon)}\sqrt B,
\]
where $\eta$ is taken sufficiently small.

\subsection{Averaging over the levels}
We use Fourier inversion in the shift variable to produce the
same scalar phase at every level. For the cuspidal indices define
\[
 \mathsf{U}_{j,\iota}(u)\coloneqq(Du)^{-1/2}W_{j,\iota}(Du/Y;u),
\]
with the smooth cutoff in $u$ included in $\mathsf{U}_{j,\iota}$. Its
Fourier transform is
\[
 \widehat{\mathsf{U}}_{j,\iota}(v)
 \coloneqq\int_{\mathbb R}\mathsf{U}_{j,\iota}(u)\mathrm{e}(-uv)\,du.
\]
On the support of this cutoff, derivatives of $(Du)^{-1/2}$ of any fixed order up to $J$
are $O_J(D^{-1/2})$. Derivatives of $W_{j,\iota}(Du/Y;u)$ are
combinations, with bounded coefficients, of the derivatives in
Lemma~\ref{lem:refine}. For the full cuspidal sum the lemma gives a
factor $(D/Y)^{1/2}$ up to $T^\varepsilon$ after weighting the entries
by $(D/Y)^{\mathfrak s_j}$. With the weight $Z^{-\mathfrak s_j}$ in place of
$(D/Y)^{\mathfrak s_j}$, the additional factor is $(Y/(DZ))^{\mathfrak s_j}$.
Bounding it uniformly for $0\le\mathfrak s_j\le\theta$ and integrating by
parts in $u$ gives, for every $Z\ge1$,
\begin{equation}\label{eq:transform}
 \bigl\|Z^{-\mathfrak s_j}\widehat{\mathsf{U}}_{j,\iota}(v)\bigr\|_{\ell^2(j,\iota)}
 \ll_A\frac{T^\varepsilon}{\sqrt Y(1+|v|)^A}
      \max\bigl(1,(Y/(DZ))^\theta\bigr).
\end{equation}
For the tempered cuspidal spectrum, restrict Lemma~\ref{lem:refine}
to cuspidal indices with $\mathfrak s_j=0$ before bounding the additional
factor. It is exactly one, so the same differentiation and
integration by parts give
\begin{equation}\label{eq:tempered-transform}
 \bigl\|\widehat{\mathsf{U}}_{j,\iota}(v)\bigr\|_{\ell^2(j,\iota:\,\mathfrak s_j=0)}
 \ll_A\frac{T^\varepsilon}{\sqrt Y(1+|v|)^A}.
\end{equation}
Either estimate permits arbitrary fixed powers of
$1+|\lambda_{\Delta,j}|$ on the left. At $u=h/D$ the coefficients
in Fourier inversion are $\mathrm{e}(vh/D)$, independent of the
pair, and the sum of their squared moduli over $h\sim D$ is $O(D)$.

The tempered contribution can be bounded separately at each level.
Sum~\cite[Proposition~5.2]{AT} over dyadic ranges of the spectral
parameter, inserting inverse powers of $1+|\lambda_{\Delta,j}|$ in
the spectral norm to absorb the spectral cutoff. In the form
\cite[(5.5)]{AT}, this bounds the norm of
$\sum_{h\sim D}\mathrm{e}(vh/D)\lambda_j^{(\iota)}(h)$ by
$T^\varepsilon\sqrt{(B+D)D}$ for each level. The set $\mathcal C(q)$
defined before~\cite[(5.5)]{AT} includes the holomorphic spectrum with
its weight parameter, so no extra factor for the number of weights
is needed. Cauchy--Schwarz with~\eqref{eq:tempered-transform} and
integration in $v$ with $A>1$ now give, for each pair, a bound
\[
 \ll T^{1+O(\eta)+\varepsilon}\sqrt{BD/Y}
 \ll T^{1/2+O(\eta)+\varepsilon}\sqrt B,
\]
since $B+D\ll T^{2\eta}B$ and $D/Y\ll T^{-1+\eta}$.

It remains to sum the nonexceptional estimates against the mollifier
coefficients. By~\eqref{eq:weights} and Cauchy--Schwarz, the weights
$C_d(\mathfrak a,\mathfrak b)/(d\sqrt{\mathfrak a\mathfrak b})$
sum to at most $T^\varepsilon d^{-1+2\theta}\sqrt B$ over
$B<q\le2B$: each is
$\ll_\pi d^{-1+2\theta}B^{-1/2}\sqrt{\levwt_{\mathfrak a,\mathfrak b}}$.
Combining the continuous and tempered estimates, with $\eta$ and the
auxiliary epsilons chosen sufficiently small, gives
$O(T^{1/2+\varepsilon}d^{-1+2\theta}B)$ for the nonexceptional
contribution to~\eqref{eq:offdiag} in this range.

\subsection{Classical coefficients on the exceptional spectrum}
We convert the exceptional coefficients from probability normalization
to the classical normalization of the level-averaged large sieve.
Let $B<q\le2B$, with $B=1/2$ allowed. The hyperbolic area of
$\Gamma_0(q)\backslash\mathbb H$ is
$V_q=(\pi/3)q\prod_{p\mid q}(1+1/p)$, and the angular measure has
mass one. In each exceptional copy $(j,\iota)$, let $e_{j,\iota}$ be
the spherical unit vector for probability measure, obtained from
the same unit newvector by the isometric embedding~\cite[(38)]{BH}.
For $h>0$ let $r_{j,\iota}(h)$ be the coefficient of
$\sqrt y K_{\mathfrak s_j}(2\pi hy)\mathrm{e}(hx)$ in the expansion of
$e_{j,\iota}/\sqrt{V_q}$ at infinity, as in~\cite[(3.15)]{Pascadi},
where $K_{\mathfrak s}$ is the modified Bessel function. These are coefficients
of a classical orthonormal system, by the probability normalization
justified in Section~\ref{sec:exceptional}. Any fixed total mass in
the ad\`elic convention is removed by normalizing the Haar measure
once.

For $y>0$ define $\nu_j$ by
$W_{e_{j,\iota}}(y)=\nu_j\sqrt yK_{\mathfrak s_j}(2\pi y)$.
By~\cite[(41)]{BH}, this is the Whittaker function of the inverse
image newvector. Thus $\nu_j$ is independent of $\iota$, and it is
nonzero by injectivity and parity. Compare~\cite[(40)]{BH} with the
classical expansion and use $h^{-1/2}\sqrt{hy}=\sqrt y$. This gives
\[
 \nu_j\lambda_j^{(\iota)}(h)=\sqrt{V_q}\,r_{j,\iota}(h)
 \eqqcolon b_{j,\iota}(h).
\]
For any vector $\phi$ in this copy, \cite[(37)--(41)]{BH} and the
isometric embedding give
\begin{multline*}
 \|W_\phi/\nu_j\|_{L^2(\mathbb R^\times,dy/|y|)}
 =\|\phi\|_2\,\|W_{e_{j,\iota}}/\nu_j\|_{L^2(\mathbb R^\times,dy/|y|)}\\
 \asymp\|\phi\|_2.
\end{multline*}
Indeed, the square of the norm multiplying $\|\phi\|_2$ is
$2\int_0^\infty|K_{\mathfrak s_j}(2\pi y)|^2\,dy$, since the absolute values
for the two signs agree by~\cite[(30)]{BH}. The integral
representation gives $K_0(x)\le K_{\mathfrak s}(x)\le K_\theta(x)$ for
$0\le\mathfrak s\le\theta<1/2$. The lower bound is positive, and the upper
bound is integrable after squaring, by exponential decay at infinity
and $K_\theta(x)\ll x^{-\theta}$ at zero. The norm is thus bounded
above and below by positive constants independent of the copy.
The proof of Lemma~\ref{lem:refine} now applies copy by copy to
$\widetilde W_{j,\iota}\coloneqq W_{j,\iota}/\nu_j$, with the same
projected Sobolev norm. Pairing this weight with $b_{j,\iota}(h)$
leaves the spectral summand unchanged. Write
$\widehat{\widetilde{\mathsf{U}}}_{j,\iota}$ for the transform formed with
$\widetilde W_{j,\iota}$.

For the exceptional forms take $Z\coloneqq\max(1,B^2/D)$. The
level-averaged large sieve of Deshouillers and Iwaniec~\cite[Theorem~7]{DI},
in the form with an arbitrary common real phase in
\cite[Theorem~J and (3.34)--(3.35)]{Pascadi}, gives
\begin{equation}\label{eq:DI}
 \sum_{q\sim B}\sum_{(j,\iota)\ \mathrm{exc}}Z^{2\mathfrak s_j}
 \Bigl|\sum_{h\sim D}\mathrm{e}(vh/D)b_{j,\iota}(h)\Bigr|^2
 \ll_\varepsilon T^\varepsilon B(B+D)D.
\end{equation}
The choice of $Z$ is admissible because
$Z\ll\max(D,B^2/D)$ for $D\ge1/2$. To see the normalization in
\eqref{eq:DI}, apply the inequality to $r_{j,\iota}$ with phase
$v/D$, for which the bound is $(BD)^\varepsilon(B+D)D$. Completing
to an orthonormal basis can only increase the classical sum, and
changing orthonormal bases inside an eigenspace preserves the
squared norm. Multiplication at level $q$ by
$V_q\ll_\varepsilon B^{1+\varepsilon}$ gives~\eqref{eq:DI}.

The phase in~\eqref{eq:DI} is common to all levels; the transforms
of the weights, which depend on the pair, do not enter the sieve
sum. For fixed $d$, each $q$ arises from at most $\tau(q)$ pairs.
Consequently the left side of~\eqref{eq:DI} may also be summed over
the present pairs at the price of a factor $T^\varepsilon$.
\section{Projections onto the exceptional spectrum}\label{sec:exceptional}

We estimate the exceptional projections of the rescaled products on average over $(\mathfrak{a},\mathfrak{b})$ and use this estimate to prove Theorem~\ref{thm:offdiag}. As in Zacharias's regrouping of translated factors in a period~\cite[Section~4.2, equations~(4.9)--(4.10)]{Zacharias}, we express a matrix coefficient of a rescaled product as a Hecke pairing at a fixed level. Each argument of that pairing is the product of one of the original vectors with its own translate. We use probability measures for all automorphic norms, as in the ad\`elic product decomposition, and give compact groups mass one.

\subsection{Reduction to fixed level}
We first separate the part of the level supported on the bad primes. The parts of $\mathfrak{a}$ and $\mathfrak{b}$ supported on primes dividing $\mathfrak{q}_\pi$ take only boundedly many values: every denominator prime is good, and the exponents from the inverse coefficients at bad primes are at most two. Fix those parts, writing $\mathfrak{a}=\mathfrak{a}_0\mathfrak{a}'$ and $\mathfrak{b}=\mathfrak{b}_0\mathfrak{b}'$, and put
\[
 N_0\coloneqq\mathfrak{q}_\pi\mathfrak{a}_0\mathfrak{b}_0,\qquad n\coloneqq\mathfrak{a}'\mathfrak{b}'.
\]
Then $q=N_0n$ and $(n,N_0)=(\mathfrak{a}',\mathfrak{b}')=1$. Let $\levwt_{\mathfrak{a},\mathfrak{b}}$ be arbitrary nonnegative weights on the distinct pairs with $B<q\le2B$, and set $\|\levwt\|_2\coloneqq(\sum_{\mathfrak{a},\mathfrak{b}}\levwt_{\mathfrak{a},\mathfrak{b}}^2)^{1/2}$. At fixed $N_0$ there are $O(B)$ possible $n$ because $B\ge1/2$, and each $n$ arises from at most $\tau(n)$ pairs. The divisor bound and Cauchy--Schwarz give
\[
 \sum_{\mathfrak{a},\mathfrak{b}} \levwt_{\mathfrak{a},\mathfrak{b}}\ll_\varepsilon B^{1/2+\varepsilon}\|\levwt\|_2.
\]

Write $A_l\coloneqq l^{-1/2}\diag(l,1)$. We take the vectors on $\mathrm{SL}_2(\mathbb{R})$ so as to allow odd nebentypus. Absorbing the scalings $A_{\mathfrak{a}_0}$ and $A_{\mathfrak{b}_0}$ into the two vectors gives vectors $f_1,f_2$ of level $N_0$ with the same unitary character. At level $q$ put
\[
 \Psi_{\mathfrak{a},\mathfrak{b}}(x)\coloneqq f_1(A_{\mathfrak{a}'}x)\overline{f_2(A_{\mathfrak{b}'}x)}.
\]
Conjugating an element of $\Gamma_0(q)$ by either scaling gives an element of $\Gamma_0(N_0)$ with the same lower right entry. The characters thus cancel in the product, which descends to $\mathrm{PSL}_2(\mathbb{R})$.

The real scalings agree with the ad\`elic translates in~\cite[(14)]{BH}. For the ideal $(l)$, choose the id\`ele with component $l$ at every finite place. Left multiplication by the rational matrix $\diag(l,1)$ cancels the inverse translate at the finite places and leaves $A_l$ at the real place, after removing a positive scalar that acts trivially. For the product, restriction to the real component at the finite identity is an isometry for the probability measures and intertwines right translation by the real group. Indeed, the finite level group has determinant $\widehat{\mathbb{Z}}^\times$, so the triviality of the class group and strong approximation for $\mathrm{SL}_2$ give a single component. The induced measure, normalized to mass one, is the invariant probability measure on the real quotient.

Both reflection parities occur in the spectral formula by item 5 of~\cite{BHerr}. Each exceptional copy restricts to a spherical complementary series representation of the connected group and hence maps into the corresponding full real isotypic subspace. Orthogonality and Bessel's inequality allow us to bound the ad\`elic projections by the projections on this real quotient, also after differentiation. Let $j$ index the orthogonal irreducible exceptional cuspidal copies there, with multiplicity, and let $\pr_j$ project onto the entire copy. Their parameters satisfy $0<\mathfrak s_j\le\theta$.

\begin{theorem}\label{thm:exc}
For $B\ge1/2$, every integer $m\ge0$, and every $\varepsilon>0$,
\begin{equation}\label{eq:exc}
 \sum_{\mathfrak{a},\mathfrak{b}}\levwt_{\mathfrak{a},\mathfrak{b}}\sum_{j\ \mathrm{exc}}B^{\mathfrak s_j}\|\pr_j\Psi_{\mathfrak{a},\mathfrak{b}}\|_{S^m}^2\ll B^{1/2+\varepsilon}\|\levwt\|_2.
\end{equation}
The implied constant depends polynomially on finitely many Sobolev and sup norms of $f_1$ and $f_2$.
\end{theorem}

It suffices to prove~\eqref{eq:exc} for $m=0$ with arbitrary differentiated vectors. The projections commute with right Lie derivatives, and right Lie derivatives commute with left scaling. Thus the Leibniz rule expresses any Lie word of length $r$ applied to $\Psi_{\mathfrak{a},\mathfrak{b}}$ as the sum of at most $2^r$ products of the same form. Cauchy--Schwarz bounds the squared norm of their sum by $2^r$ times the sum of their squared norms.

For $1/2\le B<1$, the only positive integer in $(B,2B]$ is $q=1$. Since $q=N_0\mathfrak{a}'\mathfrak{b}'$, this forces $N_0=\mathfrak{a}'=\mathfrak{b}'=1$, so there is at most one pair. If that pair occurs, its product is $\Psi=f_1\overline{f_2}$. The bound $B^{\mathfrak s_j}\le1$ and orthogonality give
\[
 \sum_{j\ \mathrm{exc}}B^{\mathfrak s_j}\|\pr_j\Psi\|_2^2
 \le\|\Psi\|_2^2\le\|f_1\|_\infty^2\|f_2\|_2^2 .
\]
The same estimate applies to each product of differentiated vectors. The sole weight, if present, equals $\|\levwt\|_2$, and $B^{1/2+\varepsilon}\ge2^{-1/2-\varepsilon}$. This proves~\eqref{eq:exc} throughout $1/2\le B<1$. The remaining argument for Theorem~\ref{thm:exc} treats $B\ge1$.

\subsection{An identity at fixed level}
We compare the product correlation at level $q$ with a Hecke pairing at level $N_0$. For a real group element $g$, write $\ract(g)f(x)\coloneqq f(xg)$ and put
\[
 \Theta_{1,g}\coloneqq (\ract(g)f_1)\overline{f_1},\qquad
 \Theta_{2,g}\coloneqq (\ract(g)f_2)\overline{f_2}.
\]
Both products have trivial character.

\begin{lemma}\label{lem:interchange}
Let $\mathcal T_n^{\rm prim}$ be the primitive Hecke operator of degree $n$ at level $N_0$, normalized as an average. Then
\[
 \langle \ract(g)\Psi_{\mathfrak{a},\mathfrak{b}},\Psi_{\mathfrak{a},\mathfrak{b}}\rangle
 =\langle\Theta_{1,g},\mathcal T_n^{\rm prim}\Theta_{2,g}\rangle_{N_0}.
\]
\end{lemma}

\begin{proof}
Let $D_0\coloneqq\diag(\mathfrak{b}',\mathfrak{a}')$ act projectively. Conjugation by $D_0$ replaces the two off-diagonal entries of $\gamma$ by $\mathfrak{b}'\gamma_{12}/\mathfrak{a}'$ and $\mathfrak{a}'\gamma_{21}/\mathfrak{b}'$. The coprimality relations give
\begin{align*}
 \Gamma_{D_0}\coloneqq\Gamma_0(N_0)\cap D_0^{-1}\Gamma_0(N_0)D_0
 &=\{\gamma\in\Gamma_0(N_0):\mathfrak{a}'\mid\gamma_{12},\ N_0\mathfrak{b}'\mid\gamma_{21}\}\\
 &=A_{\mathfrak{a}'}\Gamma_0(q)A_{\mathfrak{a}'}^{-1}.
\end{align*}
Changing variables by $x\mapsto A_{\mathfrak{a}'}x$ changes the original quotient to that by $\Gamma_{D_0}$ and the integrand to $\Theta_{1,g}(x)\overline{\Theta_{2,g}(D_0x)}$. Averaging over the sheets of the covering of the level-$N_0$ quotient therefore gives the claimed pairing with the operator
\[
 (\mathcal T_n^{\rm prim}\Theta)(x)
 =[\Gamma_0(N_0):\Gamma_{D_0}]^{-1}
   \sum_{\gamma\in\Gamma_{D_0}\backslash\Gamma_0(N_0)}\Theta(D_0\gamma x).
\]

For $m>1$, the index of $\Gamma_0(m)$ in $\mathrm{SL}_2(\mathbb Z)$ is the cardinality of $\mathbb P^1(\mathbb Z/m\mathbb Z)$, the set of primitive pairs modulo multiplication by units. The stabilizer of the class of $(1,0)$ is exactly $\Gamma_0(m)$. To prove transitivity, take a nonzero integral lift of the second coordinate of a primitive pair. At each prime dividing this lift but not $m$, choose a multiple of $m$ to add to the first coordinate so that it is nonzero modulo that prime. The Chinese remainder theorem gives one adjustment valid at all these primes, and primitivity already excludes any common prime divisor dividing $m$. The resulting coprime integral pair extends by B\'ezout's identity to the first column of a matrix in $\mathrm{SL}_2(\mathbb Z)$.

At a prime power $p^e$ there are $p^{2e}-p^{2e-2}$ primitive pairs, and the $p^e-p^{e-1}$ units act freely because each primitive pair has a unit coordinate. The Chinese remainder theorem now gives
\[
 [\mathrm{SL}_2(\mathbb Z):\Gamma_0(m)]=m\prod_{p\mid m}(1+1/p).
\]
The formula also holds for $m=1$, when the index is one. Conjugation preserves covolume, so $[\Gamma_0(N_0):\Gamma_{D_0}]$ is the quotient of these indices at $q$ and $N_0$. Since $q=N_0n$ and $(n,N_0)=1$, the degree is $n\prod_{p\mid n}(1+1/p)$.

Each $D_0\gamma$ has content one, since right multiplication by $\gamma$ preserves the content and $(\mathfrak{a}',\mathfrak{b}')=1$. The representatives for distinct cosets are inequivalent even under left multiplication by $\mathrm{SL}_2(\mathbb{Z})$. Indeed, if $D_0\gamma_1\gamma_2^{-1}D_0^{-1}$ is integral, it is upper triangular modulo $N_0$ because $D_0$ is invertible and diagonal there. It thus lies in $\Gamma_0(N_0)$, so $\gamma_1\gamma_2^{-1}\in\Gamma_{D_0}$ and the two cosets coincide. Triangular Hermite forms count all determinant-$n$ classes. Inversion on their content, with the M\"obius function $\mu$, counts the primitive ones and gives
\[
 \sum_{l^2\mid n}\mu(l)\sum_{r\mid n/l^2}r=n\prod_{p\mid n}(1+1/p),
\]
since the two sides are multiplicative and agree at prime powers. Thus every primitive class occurs. The left multiplier taking $D_0\gamma$ to its Hermite form lies in $\Gamma_0(N_0)$, since both matrices are upper triangular and invertible modulo $N_0$. The displayed operator is therefore the full primitive correspondence divided by its degree.
\end{proof}

\subsection{The complementary series on the circle}
We record the circle model and its norm estimates before using them in the correlation bound. On the component of positive determinant, an exceptional copy is a spherical complementary series. Both reflection parities restrict to the same representation of $\mathrm{PSL}_2(\mathbb{R})$, which contains all even rotation weights. Let $d\mu_\circ$ be probability arclength on the unit circle $\mathbb S^1$. For parameter $0<\mathfrak s\le\theta$, the circle action is
\[
 f(\mathfrak u)\longmapsto J_{g^{-1}}(\mathfrak u)^{1/2+\mathfrak s}f(g^{-1}\mathfrak u),
\]
where $J_g$ is the absolute angular derivative of $g$. The inner product has kernel proportional to $|\mathfrak u-\mathfrak u'|^{-(1-2\mathfrak s)}$, normalized so that the constant function has norm one. The identity $|g\mathfrak u-g\mathfrak u'|^2=J_g(\mathfrak u)J_g(\mathfrak u')|\mathfrak u-\mathfrak u'|^2$ shows its invariance by a change of variables in both arguments. The weight $2k$ is represented by $\mathfrak u^k$ or $\mathfrak u^{-k}$, according to orientation.

The squared norms of the rotation monomials are the Fourier coefficients of the kernel normalized at zero. To compute them, set $f_{\mathfrak s}(\varphi)\coloneqq|1-e^{i\varphi}|^{-(1-2\mathfrak s)}$ and write $\widehat f_{\mathfrak s}(n)$ for its $n$th Fourier coefficient with respect to probability measure. The derivative of $(1-e^{i\varphi})f_{\mathfrak s}(\varphi)$ equals $i((1/2-\mathfrak s)-(1/2+\mathfrak s)e^{i\varphi})f_{\mathfrak s}(\varphi)$. Integration against $e^{-in\varphi}$ gives
\[
 (n-1/2+\mathfrak s)\widehat f_{\mathfrak s}(n)=(n-1/2-\mathfrak s)\widehat f_{\mathfrak s}(n-1)\qquad(n\ge1).
\]
There are no boundary terms because $1-2\mathfrak s<1$. Evenness gives $\widehat f_{\mathfrak s}(-n)=\widehat f_{\mathfrak s}(n)$, so the normalized coefficients are $(1/2-\mathfrak s)_{|n|}/(1/2+\mathfrak s)_{|n|}$, where $(u)_0=1$ and $(u)_i=u(u+1)\cdots(u+i-1)$. They are positive and at most one. Their reciprocals grow at most polynomially in $1+|n|$, uniformly for $0<\mathfrak s\le\theta$: the logarithm of the reciprocal product is $O(\sum_{i=0}^{|n|-1}(1+i)^{-1})$, since $1/2-\theta>0$. In particular, the norm of $\mathfrak u^{\pm k}$ is at most one, and normalizing the monomials introduces at most polynomial factors.

\subsection{The averaged correlation}
We treat the constant and nonconstant parts of the fixed-level pairing separately. Let $\varpi$ be a nonconstant constituent at level $N_0$, with normalized Hecke eigenvalues $\lambda_\varpi$ away from $N_0$. Write $\mathfrak C(\varpi)$ for its analytic conductor, the finite conductor times the product of $3+|\cdot|$ over the two gamma shifts. At this level with trivial character, only the constants contribute to the residual spectrum. The determinant-$n$ correspondence counting all sublattices is $\sqrt n$ times the normalized Hecke operator. A matrix of content $l$ acts projectively as its primitive quotient of determinant $n/l^2$. M\"obius inversion and division by the primitive degree give the eigenvalue
\[
 \lambda_{\mathcal T_n}(\varpi)=\frac{\sum_{l^2\mid n}\mu(l)l^{-1}\lambda_\varpi(n/l^2)}{\sqrt n\prod_{p\mid n}(1+1/p)} .
\]
Cauchy--Schwarz on the divisor sum and the divisor bound now give
\begin{align*}
 \sum_{\substack{n\asymp B\\(n,N_0)=1}}|\lambda_{\mathcal T_n}(\varpi)|^2
 &\ll_\varepsilon B^{-1+\varepsilon}\sum_{l\ll\sqrt B}l^{-2}
   \sum_{\substack{m\ll B/l^2\\(m,N_0)=1}}|\lambda_\varpi(m)|^2\\
 &\ll_\varepsilon B^{2\varepsilon}\mathfrak C(\varpi)^\varepsilon.
\end{align*}
Here the last estimate uses $\sum_{m\le x,(m,N_0)=1}|\lambda_\varpi(m)|^2\ll_\varepsilon x^{1+\varepsilon}\mathfrak C(\varpi)^\varepsilon$ and the convergence of the resulting sum over $l$. The divisor bound proves the coefficient estimate for the continuous spectrum. For cuspidal $\varpi$, the Cauchy identity at good primes gives a termwise majorization of the squares of the standard coefficients by the coefficients of $L(s,\varpi\times\widetilde\varpi)$. Positivity then bounds the partial sum by $x^{1+\varepsilon}$ times the Rankin--Selberg series at $1+\varepsilon$. Applying~\cite[Theorem~2]{Li}, with a sufficiently small auxiliary exponent in the conductor estimate, gives the claim: the conductor of the product is polynomial in $\mathfrak C(\varpi)$, the possible pole has bounded order, and removing the bad factors changes the bound by a bounded factor at fixed level.

The archimedean shifts of this product satisfy the hypothesis of Li's theorem in both cases. Write $\Gamma_{\mathbb R}(u)\coloneqq\pi^{-u/2}\Gamma(u/2)$. In the principal or complementary series the inducing characters have the form $\operatorname{sgn}(x)^{\epsilon_i}|x|^{\nu_i}$, with $|\Re\nu_i|\le\theta$ by the archimedean local bound of Blomer and Brumley~\cite[Theorem~1, $n=2$, and (1.1)]{BB}. Tensoring with the dual gives factors $\Gamma_{\mathbb R}(s+\delta_{ij})$ with $\delta_{ij}=\nu_i-\nu_j+\epsilon_{ij}$, where $\epsilon_{ij}\in\{0,1\}$ is the sum of the two parities modulo two. Thus $\Re\delta_{ij}\ge-2\theta$. In the discrete series of weight $k\ge2$, the tensor with the dual has a trivial character, a sign character, and a two-dimensional parameter induced from $(z/|z|)^{2(k-1)}$ on $\mathbb C^\times$. On restriction to $\mathbb C^\times$, the diagonal tensors are trivial and are interchanged by the other component of the real Weil group. The off-diagonal tensors have opposite exponents $\pm2(k-1)$. A unitary twist cancels in the tensor, so the real gamma shifts are $0,1,k-1,k$, all nonnegative. The shift $\beta$ in Li's convention $\Gamma(s/2+\beta)$ is half the shift in $\Gamma_{\mathbb R}$. Thus $\Re\beta\ge-\theta>-1/2$ in both cases.

Each $n$ occurs for at most $\tau(n)$ pairs. A second application of Cauchy--Schwarz and a sufficiently small choice of the preceding auxiliary exponent yield, for every $\varepsilon'>0$,
\[
 \sum_{\mathfrak{a},\mathfrak{b}}\levwt_{\mathfrak{a},\mathfrak{b}}|\lambda_{\mathcal T_n}(\varpi)|
 \le\|\levwt\|_2\Bigl(\sum_{\substack{n\asymp B\\(n,N_0)=1}}\tau(n)|\lambda_{\mathcal T_n}(\varpi)|^2\Bigr)^{1/2}
 \ll_{\varepsilon'}\|\levwt\|_2B^{\varepsilon'}\mathfrak C(\varpi)^{\varepsilon'} .
\]
We apply Plancherel, including the Eisenstein integral, to integrate this bound against $\|(\Theta_{1,g})_\varpi\|\,\|(\Theta_{2,g})_\varpi\|$, then use Cauchy--Schwarz in $\varpi$. For $\Theta$ equal to either product, Plancherel and H\"older's inequality give
\[
 \int\mathfrak C(\varpi)^{\varepsilon'}\|\Theta_\varpi\|^2\,d\varpi
 \le\|\Theta\|_2^{2(1-\varepsilon')}\Bigl(\int\mathfrak C(\varpi)\|\Theta_\varpi\|^2\,d\varpi\Bigr)^{\varepsilon'} .
\]
At fixed level, $\mathfrak C(\varpi)\ll_{N_0}1+|\lambda_{\Delta,\varpi}|$. The last integral is therefore bounded by a fixed multiple of the sum of the squared norms of $\Theta$ and its Casimir derivative. The norm of $\Theta$ is bounded by unitarity of the translate and the sup norm of the other factor. Define $\dist(g)\ge0$ by $g\in\mathrm{SO}(2)\diag(e^{\dist(g)/2},e^{-\dist(g)/2})\mathrm{SO}(2)$. The adjoint action contributes at most $O(e^{\dist(g)})$ for each of the at most two Lie derivatives that fall on the translated vector. Thus the squared norm of the Casimir derivative is $O(B^4)$ when $\dist(g)\le\log(4B)$. With $\varepsilon'<\varepsilon/6$ this proves
\begin{equation}\label{eq:equid}
 \begin{split}
 &\sum_{\mathfrak{a},\mathfrak{b}}\levwt_{\mathfrak{a},\mathfrak{b}}\bigl|\langle\Theta_{1,g},\mathcal T_n^{\rm prim}\Theta_{2,g}\rangle
 -\langle\Theta_{1,g},1\rangle\langle1,\Theta_{2,g}\rangle\bigr|\ll B^\varepsilon\|\levwt\|_2\\[-2pt]
 &\hspace{35mm}(\dist(g)\le\log(4B)).
 \end{split}
\end{equation}

The constant projections are matrix coefficients of the fixed cusp vectors. We first estimate them for $K$-finite vectors. In the tempered case, including the discrete series and their limits, the bound of Cowling, Haagerup and Howe~\cite[Theorem~2, inequality~(8), pp.~99--100]{CHH} applies in both weight parities. It bounds the absolute value of the coefficient by the spherical function at spectral parameter zero times the product of the vector norms and the square root of the product of the dimensions of their $K$-spans. To evaluate this spherical function, use the unitary principal series at parameter zero. Its circle action has multiplier $J_{g^{-1}}^{1/2}$ and is unitary for the $L^2(d\mu_\circ)$ norm by change of variables. The constant function is its unit spherical vector, so the spherical function is
\[
 \Phi_{\mathrm{HC}}(g)=\int_{\mathbb S^1}J_{g^{-1}}(\mathfrak u)^{1/2}\,d\mu_\circ(\mathfrak u)
 =\int_{\mathbb S^1}J_g(\mathfrak u)^{1/2}\,d\mu_\circ(\mathfrak u).
\]
The second equality follows by substituting $\mathfrak u=g\mathfrak u'$ and using $J_{g^{-1}}(g\mathfrak u')=J_g(\mathfrak u')^{-1}$.

In the complementary series the two inducing sign characters coincide by unitarity, so the restriction is spherical. Orthogonality of the rotation monomials expresses the coefficient between two normalized monomials as the corresponding ordinary Fourier coefficient of the translated monomial times a ratio of monomial norms. The same change of variables puts the Jacobian in this Fourier integral to the power $1/2-\mathfrak s$. Both monomial factors have absolute value one on the circle. Thus the absolute value of the coefficient is bounded by the norm ratio times $\int_{\mathbb S^1}J_g^{1/2-\mathfrak s}\,d\mu_\circ$. At $\mathfrak s=0$ this integral is exactly $\Phi_{\mathrm{HC}}(g)$, so a single estimate suffices for both cases.

Put $d_g=\dist(g)$ and $r_g=\tanh(d_g/2)$. Up to rotations the circle action of the Cartan factor has Jacobian $(1-r_g^2)/(1-2r_g\cos\varphi+r_g^2)$. Its numerator is $\asymp e^{-d_g}$, and its denominator is $\gg e^{-2d_g}+\varphi^2$ for $0\le\varphi\le\pi$. Indeed, for $d_g\ge1$ use $(1-r_g)^2+2r_g(1-\cos\varphi)$ and $r_g\gg1$; for $d_g\le1$ the denominator is bounded away from zero. By symmetry the required bound reduces to
\[
 \int_0^\pi \left(\frac{e^{-d_g}}{e^{-2d_g}+\varphi^2}\right)^{1/2-\mathfrak s}\,d\varphi
 \ll (1+d_g)e^{-(1/2-\mathfrak s)d_g}
 \qquad (0\le\mathfrak s\le\theta).
\]
On $0\le\varphi\le e^{-d_g}$ the integral is $O(e^{-(1/2+\mathfrak s)d_g})$. On $e^{-d_g}\le\varphi\le\pi$ we bound it by $e^{-(1/2-\mathfrak s)d_g}$ times the integral of $\varphi^{-1+2\mathfrak s}$. The latter is at most $d_g+\pi$ by splitting at one. In particular, the tempered spherical function is $O((1+d_g)e^{-d_g/2})$.

For individual rotation components the $K$-span factors in the tempered bound are bounded, and the monomial norm ratios in the complementary case grow at most polynomially in the weights. Angular Sobolev norms therefore allow us to sum the component estimates for the smooth cusp vectors. Absorbing $1+d_g$ into $e^{d_g/32}$ gives the decay $O(e^{-(15/32-\theta)d_g})$ for each constant projection. Since $\theta=7/64$, their product is $O(e^{-23d_g/32})$, with $23/32>1/2$. Combining this with~\eqref{eq:equid}, Lemma~\ref{lem:interchange}, and the bound on the sum of the weights gives
\begin{equation}\label{eq:corr}
 \begin{split}
 &\sum_{\mathfrak{a},\mathfrak{b}}\levwt_{\mathfrak{a},\mathfrak{b}}|\langle \ract(g)\Psi_{\mathfrak{a},\mathfrak{b}},\Psi_{\mathfrak{a},\mathfrak{b}}\rangle|
 \ll_\varepsilon B^\varepsilon\|\levwt\|_2\bigl(1+\sqrt Be^{-23\dist(g)/32}\bigr)\\[-2pt]
 &\hspace{35mm}(\dist(g)\le\log(4B)).
 \end{split}
\end{equation}
All implied constants that follow may depend on the seminorms of $f_1,f_2$ in~\eqref{eq:exc}.

\subsection{Translates of the rotation components}
For $B\ge1$ we use the averaged correlation to bound the constant rotation component of each translated weight. Let $k_\varphi$ denote rotation through $\varphi$, and define
\[
 \mathbf p_k\coloneqq\int_0^{2\pi}e^{-2ik\varphi}\ract(k_\varphi)\,\frac{d\varphi}{2\pi}\quad(k\in\mathbb Z),
 \qquad a_t\coloneqq\diag(e^{t/2},e^{-t/2}),\qquad t_B\coloneqq\log(2\sqrt B).
\]
For $\Psi=\Psi_{\mathfrak{a},\mathfrak{b}}$, orthogonality of the projection $\mathbf p_0$ and unitarity of right translation give
\[
 \|\mathbf p_0\ract(a_{t_B})\mathbf p_k\Psi\|^2
 =\int_0^{2\pi}\langle \ract(a_{-t_B}k_\varphi a_{t_B})\mathbf p_k\Psi,\mathbf p_k\Psi\rangle\,\frac{d\varphi}{2\pi}.
\]
Expanding the two copies of $\mathbf p_k$ introduces rotations on the two sides of $a_{-t_B}k_\varphi a_{t_B}$ and thus leaves its Cartan parameter unchanged. The squared Frobenius norm of this matrix is $2+4\sinh^2(t_B)\sin^2\varphi=2\cosh\dist$, so $\sinh(\dist/2)=\sinh t_B|\sin\varphi|$. In particular, $\dist\le2t_B=\log(4B)$. Since $t_B\ge\log2$ and $23/16>1$, symmetry and the bound $\sin\varphi\gg\varphi$ on $[0,\pi/2]$ give
\[
 \int_0^{2\pi}e^{-23\dist/32}\,d\varphi
 \ll\int_0^{\pi/2}(1+e^{t_B}\varphi)^{-23/16}\,d\varphi\ll e^{-t_B}.
\]
We apply~\eqref{eq:corr} under the three rotation integrals. The contribution of the exponential term is bounded by the same order as the first term because $\sqrt Be^{-t_B}=1/2$. This gives $O_\varepsilon(B^\varepsilon\|\levwt\|_2)$ for the weighted sum of the squared norms.

Angular differentiation makes this estimate summable in $k$. For the angular generator $D_K$, we have $\mathbf p_kD_K^r=(2ik)^r\mathbf p_k$. The preceding argument applies to every product in the Leibniz expansion of $D_K^r\Psi$, and the finite-sum Cauchy--Schwarz bound after Theorem~\ref{thm:exc} controls their sum. Taking $2r\ge A$, dividing by $(2|k|)^{2r}$ for $k\ne0$, and retaining the undifferentiated bound for $k=0$, we obtain, for every fixed $A>0$,
\begin{equation}\label{eq:rot}
 \sum_{\mathfrak{a},\mathfrak{b}}\levwt_{\mathfrak{a},\mathfrak{b}}\|\mathbf p_0\ract(a_{t_B})\mathbf p_k\Psi_{\mathfrak{a},\mathfrak{b}}\|^2
 \ll_{A,\varepsilon}(1+|k|)^{-A}B^\varepsilon\|\levwt\|_2 .
\end{equation}

\subsection{The exceptional projection estimate}
We recover the exceptional rotation components from their constant projections after translation by $a_{t_B}$.

\begin{proof}[Proof of Theorem~\ref{thm:exc}]
It remains to prove~\eqref{eq:exc} for $B\ge1$ and $m=0$. In the circle model, the projection onto constants is integration against probability arclength. After translation of $\mathfrak u^{\pm k}$ by $a_{t_B}$ and a change of variables, the modulus of the constant projection is therefore the modulus of the $k$th Fourier coefficient of $J_{a_{t_B}}^{1/2-\mathfrak s_j}$. With $r_0\coloneqq\tanh(t_B/2)$, the Jacobian is $(1-r_0^2)/|1-r_0\mathfrak u|^2$ up to rotation. The two binomial series have nonnegative coefficients, so the term with indices $0$ and $|k|$ alone gives a lower bound. For $|k|\le e^{t_B}$ this bound satisfies
\[
 (1-r_0^2)^{1/2-\mathfrak s_j}r_0^{|k|}\frac{(1/2-\mathfrak s_j)_{|k|}}{|k|!}
 \gg\frac{e^{-(1/2-\mathfrak s_j)t_B}}{1+|k|}.
\]
Indeed, $1-r_0^2\asymp e^{-t_B}$, and $r_0^{e^{t_B}}\ge e^{-4}$ follows from $\log((x+1)/(x-1))\le2/(x-1)$ for $x=e^{t_B}\ge2$. For $i\ge1$, the ratio $(1/2-\mathfrak s_j)_i/i!$ is at least $(1/2-\mathfrak s_j)/i$, since after the first factor the numerator factors are at least $1,\ldots,i-1$. The bound is uniform as $\mathfrak s_j\downarrow0$, using $1/2-\mathfrak s_j\ge25/64$. Dividing the monomial by its norm, which is at most one, can only increase the coefficient. The squared lower bound has order at least
\[
 e^{-t_B}e^{2\mathfrak s_jt_B}(1+|k|)^{-2}\ge e^{-t_B}B^{\mathfrak s_j}(1+|k|)^{-2}.
\]
The projections $\pr_j$ commute with the group, so the images of distinct copies remain orthogonal. Thus, for $|k|\le e^{t_B}$,
\[
 \sum_{j\ \mathrm{exc}}B^{\mathfrak s_j}\|\mathbf p_k\pr_j\Psi\|^2
 \ll e^{t_B}(1+|k|)^2\|\mathbf p_0\ract(a_{t_B})\mathbf p_k\Psi\|^2 .
\]
Multiplication by $\levwt_{\mathfrak{a},\mathfrak{b}}$, summation over the pairs, and~\eqref{eq:rot} with $A>3$ bound the sum over these $k$ by $O(B^{1/2+\varepsilon}\|\levwt\|_2)$, because $e^{t_B}=2\sqrt B$.

For $|k|>e^{t_B}$, we have $B^{\mathfrak s_j}\le |k|^{2\theta}\le k^2$. Parseval therefore bounds the sum over these $k$ and all exceptional copies by $\|D_K\Psi\|^2/4$. The product rule bounds this norm uniformly by fixed sup norms of the vectors and their derivatives. The bound for the sum of the weights gives $O(B^{1/2+\varepsilon}\|\levwt\|_2)$ again. This proves~\eqref{eq:exc} for $m=0$, which, by the reduction to differentiated vectors, proves it for all $m$.
\end{proof}

\subsection{Completion of the off-diagonal estimate}
We apply the projection estimate with the coefficient weights and combine it with the large sieve over the levels.

\begin{proof}[Proof of Theorem~\ref{thm:offdiag}]
Take $\levwt_{\mathfrak{a},\mathfrak{b}}=C_d(\mathfrak{a},\mathfrak{b})^2/d^{4\theta}$ as in~\eqref{eq:weights}. Then $\|\levwt\|_2\ll B^{1/2}T^\varepsilon$, and~\eqref{eq:exc} gives $O(BT^\varepsilon)$ for any fixed pair of vectors after decreasing the auxiliary exponents. For a mode $(k_1,k_2)$ of the Fourier expansion in $x_1,x_2$ from Section~\ref{sec:offdiag}, write $\Psi_{\mathfrak{a},\mathfrak{b}}^{k_1,k_2}$ for the corresponding product. Its scalar coefficient, cutoff included, has derivatives up to order two bounded by $O_A(T^\varepsilon(1+|k_1|+|k_2|)^{-A})$ for every fixed $A$, provided $\eta$ is sufficiently small. For fixed $\mathfrak{a}_0,\mathfrak{b}_0$ the two vectors in this mode are independent of $\mathfrak{a},\mathfrak{b}$, and their seminorms grow at most as a fixed power of $1+|k_1|+|k_2|$.

Set $y\coloneqq Du/Y$. In a single mode the Whittaker weight depends on $u$ only through $y$; the other $u$-dependence is in the scalar coefficient. Derivatives of the single-mode specialization of $W_{j,\iota}(Du/Y;u)$ are therefore combinations of logarithmic derivatives $y\partial_y$ with bounded factors on the compact support in $u$. The factor $(Du)^{-1/2}$ combines with $y^{1/2}$ to give $Y^{-1/2}$. For $|v|\le1$ we use the undifferentiated bound preceding the summation in~\eqref{eq:refine}. For $|v|>1$ we integrate by parts twice and use the corresponding derivative bounds for the weight and scalar coefficient. The contribution of the mode thus satisfies
\[
 Z^{-\mathfrak s_j}\bigl|\widehat{\widetilde{\mathsf{U}}}{}^{k_1,k_2}_{j,\iota}(v)\bigr|
 \ll_A\frac{T^\varepsilon(1+|k_1|+|k_2|)^{-A}}{\sqrt Y(1+|v|)^2}
 \Bigl(\frac Y{DZ}\Bigr)^{\mathfrak s_j}\|\pr_{j,\iota}\Psi_{\mathfrak{a},\mathfrak{b}}^{k_1,k_2}\|_{S^m},
\]
where $\pr_{j,\iota}$ projects onto the copy $(j,\iota)$. After squaring, factor the power of $Y/(DZ)$ as
\[
 \Bigl(\frac{Y}{DZ}\Bigr)^{2\mathfrak s_j}=B^{\mathfrak s_j}\Bigl(\frac{Y}{DZ\sqrt B}\Bigr)^{2\mathfrak s_j}.
\]
We bound the first factor together with the squared Sobolev norms by~\eqref{eq:exc} and bound the second by its supremum over $0\le\mathfrak s_j\le\theta$. Taking square roots, we sum over the modes by Minkowski's inequality in weighted $\ell^2$. It suffices to take $A$ larger than the exponent of polynomial growth of the resulting seminorm factor plus three. Summing over the boundedly many pairs $(\mathfrak{a}_0,\mathfrak{b}_0)$ and squaring gives
\[
 \sum_{\mathfrak{a},\mathfrak{b}}\levwt_{\mathfrak{a},\mathfrak{b}}\sum_{(j,\iota)\ \mathrm{exc}}Z^{-2\mathfrak s_j}|\widehat{\widetilde{\mathsf{U}}}_{j,\iota}(v)|^2
 \ll\frac{BT^\varepsilon}{Y(1+|v|)^4}\max\bigl(1,(Y/(DZ\sqrt B))^{2\theta}\bigr).
\]

We apply Cauchy--Schwarz jointly in the pairs and the spectral copies, pairing this estimate with~\eqref{eq:DI}. After extracting $\sqrt{\levwt_{\mathfrak{a},\mathfrak{b}}}$, the remaining multiplier is $Td^{-1+2\theta}/\sqrt{\mathfrak{a}\mathfrak{b}}\ll_\pi Td^{-1+2\theta}/\sqrt B$. The decay $(1+|v|)^{-2}$ gives absolute convergence of the integral over $v$. The resulting bound is
\[
 \frac{T^{1+\varepsilon}d^{-1+2\theta}}{\sqrt B}\sqrt{\frac BY}\sqrt{B(B+D)D}\max\bigl(1,(Y/(DZ\sqrt B))^\theta\bigr).
\]
Since $DZ\ge B^2$ and $Y\ll T^{1+\eta}\sqrt B$, the ratio in the maximum is $\ll T^{1+\eta}/B^2$. The bounds $B+D\ll T^{2\eta}B$ and $D/Y\ll T^{-1+\eta}$ give, after taking $\eta$ sufficiently small,
\[
 \ll T^{1/2+\varepsilon}d^{-1+2\theta+\varepsilon}B\bigl(1+(T/B^2)^\theta\bigr).
\]
The nonexceptional terms satisfy the same bound by Section~\ref{sec:offdiag}.

For each $d$, sum over dyadic $B\ll_\pi(M/d)^2$. The powers of $B$ are $1$ and $1-2\theta$, both positive, so the sums are bounded by the corresponding powers of $(M/d)^2$. The powers of $d$ before adding $\varepsilon$ are then $-3+2\theta$ and $-3+6\theta$, both less than $-1$. These sums give the factors $M^2$ and $T^\theta M^{2-4\theta}$ in~\eqref{eq:offdiag}. The other dyadic sums contribute at most powers of $\log T$, which we absorb by decreasing the auxiliary exponents.
\end{proof}

\section{Numerical inequalities and the proof of the main theorem}\label{sec:final}

We now specify the mollifier and test polynomials and prove the inequalities required for the zero counts. The mean-square bound gives the proportion of odd-order zeros, and the trace inequalities convert that bound into a proportion of simple zeros.

\subsection{The parameters and polynomials}
We give all parameters and coefficients as exact decimals. Let $\mathcal P_n$ denote the Legendre polynomial of degree $n$ and set
\[
 Q(x)\coloneqq1+\sum_{j=1}^{48}\varrho_j\bigl(\mathcal P_{2j-1}(1-2x)-1\bigr).
\]
By Rodrigues' formula, the coefficient of $x^i$ in $\mathcal P_n(1-2x)$ is $(-1)^i\binom ni\binom{n+i}i$. The odd parity of $\mathcal P_{2j-1}$ gives $Q(x)+Q(1-x)=2c_*$, where $c_*\coloneqq1-\sum_j\varrho_j\ne0$.

The first display gives the scalar parameters and the trace coefficients $c_0,\ldots,c_{40}$, and the second lists $\varrho_1,\ldots,\varrho_{48}$. The third display starts with the coefficients of $P,H_2,H_3,H_4,H_5,H_\diamond$, each in order of $z,z^2,\ldots,z^7$. Increase the listed coefficient of $z$ in $P$ by $10^{-9}$ to make $P(1)=1$. The remaining entries are first the $\vartheta_{ij}$ and then the $\vartheta'_{ij}$ of Section~\ref{sec:mollifier}, in each case ordered by increasing $i+j$ and then by increasing $i$.
{\footnotesize
\begin{gather*}
R=7.768985,\quad\xi=0.1249999999,\quad B_*=1169.3134475,\\
\kappa=0.0907213672,\quad s_0=0.02240743011,\quad v_0=0.6931542525832,\\
(c_0,\dots,c_{40})=(-0.385841666, 0.217396104, 0.464879099, 0.029147548, -0.547915426, -0.504116771, 0.659854271,\\ 0.631225979, -0.016651155, -0.044621248, 0.012095536, 0.502195282, 0.421344395, 0.423846849,\\ -0.425982534, -0.007290119, 0.007454906, -0.024874188, 0.005338939, -0.002699803, 0.010397465,\\ 0.011723928, 0.014180346, 0.018671935, 0.017951138, -0.001896738, -0.011936905, 0.034091433,\\ 0.038564914, 0.049228442, 0.063253458, 0.056760768, -0.003478419, -0.047026488, -0.018894236,\\ -0.024471778, -0.033372017, -0.049975349, -0.057560189, -0.008322109, 0.014451495),
\end{gather*}
\begin{gather*}
(0.7311986919357304, -0.3774480713173445, 0.2421771556621024,\\ -0.15837779866936322, 0.10302231330864665, -0.06650211414251116,\\ 0.042683036712034175, -0.02730973550942366, 0.017454244511895894,\\ -0.011158595858193234, 0.007142405452379912, -0.004579756108330898,\\ 0.0029425527355167276, -0.0018947245592756238, 0.0012226949095710661,\\ -0.0007907002293106503, 0.000512368421461061, -0.0003326429010678847,\\ 0.00021634003815972712, -0.00014092593602517701, 9.193397255972888\cdot10^{-5},\\ -6.005461709712824\cdot10^{-5}, 3.927497413012732\cdot10^{-5}, -2.5714247781776672\cdot10^{-5},\\ 1.6851744417531563\cdot10^{-5}, -1.1051604588858032\cdot10^{-5}, 7.258142528507586\cdot10^{-6},\\ -4.764183839818241\cdot10^{-6}, 3.1337796657788788\cdot10^{-6}, -2.0628124569406867\cdot10^{-6},\\ 1.3528279693612449\cdot10^{-6}, -8.966149352202532\cdot10^{-7}, 5.870933570728485\cdot10^{-7},\\ -3.8668280795813454\cdot10^{-7}, 2.5848696455056986\cdot10^{-7}, -1.666632942460382\cdot10^{-7},\\ 1.1182162746677232\cdot10^{-7}, -7.464925514810595\cdot10^{-8}, 4.7812224633942\cdot10^{-8},\\ -3.2111890499782064\cdot10^{-8}, 2.2822297717109624\cdot10^{-8}, -1.3408227374733578\cdot10^{-8},\\ 1.037015819650444\cdot10^{-8}, -7.807345783639834\cdot10^{-9}, 4.974434727142483\cdot10^{-9},\\ -4.83655645570141\cdot10^{-9}, 3.7190025795083913\cdot10^{-9}, -2.2711552563587065\cdot10^{-9}),
\end{gather*}
\begin{gather*}
(1.702855358, -1.320699772, -0.24458526, 3.511350785, -4.827517781, 2.785000653,\\ -0.606403984, -2.571002832, -0.45920938, 18.887237919, -64.730288629, 105.471002373,\\ -81.957558726, 23.961225107, 0.594894893, 7.240541528, -54.763655275, 168.203539183,\\ -244.70087744, 145.145616912, -20.544149279, 1.66469464, -9.418347094, 47.801124898,\\ -94.324356027, -17.664901653, 248.171590897, -175.086428688, -0.842585026, 3.40799667,\\ -9.393228973, -23.253718093, 188.385107403, -327.575304898, 154.809085573, 0.735217843,\\ 0.975943973, -18.916670026, 94.637683128, -233.293420545, 278.732999992, -129.064187026,\\ 0.493788433, 0.418546849, 0.009985583, -0.86415269, -0.033054084, 0.046801756,\\ 1.413522588, 0.060096528, 0.225508829, -0.042103883, -1.132359555, -0.223992517,\\ -0.869856852, -0.020872273, 0.010192015, 0.112794614, 0.18448445, 1.444608491,\\ 0.048777155, -0.219931507, 0.033190921, 0.504748355, -1.705398351, -0.084194537,\\ 3.289390448, -0.204028878, -0.191011369, -2.395519222, 0.19022166, 0.632754388,\\ 0.047373489).
\end{gather*}}

We add the perturbations in~\eqref{eq:amplitudes} to the six integer mollifier polynomials in the order $P,H_2,H_3,H_4,H_5,H_\diamond$. In the row indexed by degree $d$, the amplitude $\delta_{d,0}$ multiplies $z(1-z)\mathcal P_{d-2}(2z-1)$ in $P$. Each other amplitude multiplies $z\mathcal P_{d-1}(2z-1)$ in the corresponding polynomial. The denominator functions are unchanged.
{\scriptsize
\begin{equation}\label{eq:amplitudes}
\begin{array}{c|rrrrrr}
 d & \delta_{d,0}&\delta_{d,1}&\delta_{d,2}&\delta_{d,3}&\delta_{d,4}&\delta_{d,5}\\\hline
 8&-0.000196100&0.000260383&-0.015818949&0.016697975&-0.000300540&-0.009978612\\
 9& 0.000824272&0.006401189&-0.002566052&-0.027167123&0.027394852&-0.015018617\\
10&-0.001237407&0.011144536&-0.060811670&0.086213726&-0.034927291&-0.016468110
\end{array}
\end{equation}
}
Rodrigues' formula also gives the coefficients in the reflected argument:
\begin{equation}\label{eq:legendre-coefficients}
 \mathcal P_n(2z-1)=\sum_{m=0}^n(-1)^{n-m}\binom{n}{m}\binom{n+m}{m}z^m.
\end{equation}
All six polynomials vanish at $0$, and the perturbations to $P$ also vanish at $1$. Summing the corrected coefficients gives $P(1)=1$. Normalization of the Legendre polynomials at $1$ gives $Q(0)=1$. The constant in the complementary symmetry above is $c_*=0.4999076415132424797388642\ne0$. Direct summation gives $\sum_j|\varrho_j|<2$ and $\sum_{d,i}|\delta_{d,i}|<1$.

\subsection{The mean square}
We express the differentiated moment as integrals of a single kernel and its derivatives. Put $f(x)\coloneqq e^{Rx}Q(x)$ and, for $0\le t,u\le1$, define
\begin{equation}\label{eq:kernel}
 K_f(t,u)\coloneqq\xi^{-1}\int_0^{1-\xi(t+u)} f(x+\xi t)f(x+\xi u)\,dx.
\end{equation}
The cutoff-free kernel $F$ in~\eqref{eq:diagonal-kernel} has four integral contributions. In each one, expand the integrand and replace every $a^h b^k e^{-at-bu}$ by $(-1)^{h+k}\partial_t^h\partial_u^k K_f(t,u)$, where $h,k\in\{0,1\}$. This gives the cutoff-free expression for $C$. To see the substitution, first combine the direct and reflected exponentials:
\begin{equation}\label{eq:kernel-reflection}
 \frac{e^{-at-bu}-e^{-(a+b)/\xi+bt+au}}{a+b}
 =\xi^{-1}\int_0^{1-\xi(t+u)}e^{-a(t+x/\xi)-b(u+x/\xi)}\,dx.
\end{equation}
Applying $Q(-\xi\partial_a)Q(-\xi\partial_b)$ at $a=b=-R\xi$ yields~\eqref{eq:kernel}. Applying $(-\partial_t)^h(-\partial_u)^k$ gives the shift powers on the direct side and the same powers evaluated at $(-b,-a)$ on the reflected side.

The first integral in~\eqref{eq:diagonal-kernel} pairs the sum $U$ of the mean terms with its shift interchange $U^{\leftrightarrow}$. In the notation $D_b=\partial_z+b$, the terms of $U$ are $D_bP$, the convolutions of $H_j$ with $-(j-1)v^{j-2}e^{-bv}$ for $2\le j\le5$, and the convolution of $H_\diamond$ with $v^2e^{-bv}/2$. Each convolution evaluates the polynomial at $z-v$ and integrates over $0\le v\le z$. The remaining terms are the integral $\int_0^{r(z)}e^{-av}D_b\widetilde H(z,v)\,dv$ and the means $(1-z)^j\Omega_j/j$ and $(1-z)^4\Omega_\diamond/24$, where $r(z)=\min(z,1-z)$.

The second integral pairs the covariance terms of the five marks. Here $\Omega_j=D_bH_j$ for $2\le j\le5$, with an additional convolution of $H_\diamond$ with $-2e^{-bv}$ when $j=2$, and $\Omega_\diamond=D_bH_\diamond$. The scalar coefficients of $(1-z)^{j+k}\Omega_j\Omega_k^{\leftrightarrow}$, of $(1-z)^{j+4}\Omega_j\Omega_\diamond^{\leftrightarrow}$ and its reverse, and of $(1-z)^8\Omega_\diamond\Omega_\diamond^{\leftrightarrow}$ are, respectively,
\begin{equation}\label{eq:covariance-coefficients}
 \frac{(j-1)!(k-1)!+(j+k-1)!}{(j+k)!}-\frac1{jk},\qquad
 \frac{(j-1)!+2(j+1)!}{(j+4)!}-\frac1{24j},\qquad
 \frac{97}{8!}-\frac1{24^2}.
\end{equation}

The last two integrals involve a common denominator coordinate $\upsilon$. The third integrates $\upsilon\widetilde\Omega(z,\upsilon)\widetilde\Omega^{\leftrightarrow}(z,\upsilon)$, where $\widetilde H_1(z,\upsilon)=\widetilde H(z,\upsilon)-\upsilon\widetilde H_2(z,\upsilon)/2$ and
\begin{equation}\label{eq:shared-sector}
 \widetilde\Omega(z,\upsilon)=D_b\widetilde H_1(z,\upsilon)+\int_0^{r(z)-\upsilon}e^{-av}D_b\widetilde H_2(z,\upsilon+v)\,dv.
\end{equation}
The fourth integrates $(\upsilon^3/12)D_b\widetilde H_2(z,\upsilon)D_a\widetilde H_2(z,\upsilon)$. In both cases the ranges are $0\le \upsilon\le r(z)$ and $0\le z\le1$.

The shifts in these integrals give kernel arguments in the unit square. A left shift $(t,u)$ and a right shift $(t_{\mathrm R},u_{\mathrm R})$ before the interchange combine to give $(t+u_{\mathrm R},u+t_{\mathrm R})$. A local factor gives the zero shift. A convolution gives $(0,v)$ with $v\le z$, and a denominator integral gives $(v,0)$ with $v\le r(z)$ or, at the common coordinate $\upsilon$, with $v\le r(z)-\upsilon$. Thus each argument is at most $z+r(z)\le1$. A factor $b$ on the left differentiates the second argument, and a factor $a$ on the right differentiates the first. Each differentiation carries a minus sign.

We next bound the error from replacing the kernel by a polynomial. The bound includes the two first derivatives and the mixed derivative used in the four integrals.

\begin{lemma}\label{lem:kernel-error}
Let $f_0(x)=Q(x)\sum_{i=0}^{98}(Rx)^i/i!$ and form $K_{\rm poly}$ by truncating each coefficient of $K_{f_0}$ toward zero to a multiple of $10^{-42}$. For $(t,u)\in[0,1]^2$ and $h,k\in\{0,1\}$,
\begin{equation}\label{eq:kernel-error}
 |\partial_t^h\partial_u^k(K_f-K_{\rm poly})(t,u)|<10^{-29}.
\end{equation}
\end{lemma}

\begin{proof}
We first bound the Legendre polynomials on their defining interval. For $p=\mathcal P_n$ with $n\ge1$, the differential equation $((1-y^2)p')'=-n(n+1)p$ gives
\[
 \frac{d}{dy}\left(p(y)^2+\frac{1-y^2}{n(n+1)}p'(y)^2\right)
 =\frac{2y}{n(n+1)}p'(y)^2.
\]
The derivative is nonpositive for $y\le0$ and nonnegative for $y\ge0$. The expression in parentheses is therefore bounded by its endpoint maximum $1$, so $|p(y)|\le1$. Integrating the differential equation from the nearer endpoint bounds $|(1-y^2)p'(y)|$ by $n(n+1)(1-|y|)$, and hence $|p'(y)|\le n(n+1)/(1+|y|)$, including the endpoints by continuity. The degrees in $Q$ are at most $95$ and $\sum_j|\varrho_j|<2$. The bounds just proved give $\|Q\|_\infty\le5$ and $\|Q'\|_\infty<40000$ on $[0,1]$.

The parameters satisfy $0<R<8$ and $1/9<\xi<1/8$. The successive terms of the exponential Taylor tail have ratio at most $8/100$ on $[0,1]$, and those of its derivative have ratio at most $8/99$. Thus the absolute remainder and its first derivative are bounded respectively by
\[
 \mathcal R_0=\frac{8^{99}}{99!(1-8/100)},\qquad \mathcal R_1=\frac{8^{99}}{98!(1-8/99)}.
\]
The rational inequalities $5\mathcal R_0<10^{-60}$ and $40000\mathcal R_0+5\mathcal R_1<10^{-60}$ give this same bound for $f-f_0$ and $f'-f_0'$. Each of $f,f_0,f',f_0'$ is bounded in absolute value by $(40000+5\cdot8)3^8<10^9$.

Write $A_0\coloneqq1-\xi(t+u)$. For a function $g$ the differentiated kernels are
\begin{align*}
 \partial_tK_g&=-g(1-\xi u)g(1-\xi t)+\int_0^{A_0}g'(x+\xi t)g(x+\xi u)\,dx,\\
 \partial_t\partial_uK_g&=\xi\int_0^{A_0}g'(x+\xi t)g'(x+\xi u)\,dx .
\end{align*}
In the mixed derivative, the derivative of the first endpoint term cancels the contribution of the moving endpoint of the integral. The first $u$ derivative follows by symmetry. All evaluation points lie in $[0,1]$. In any product of two factors, replacing $f,f'$ by $f_0,f_0'$ changes the product by at most $2\cdot10^9\cdot10^{-60}$. Since $1/\xi<9$ and the integration intervals have length at most one, the replacement changes the kernel itself and each indicated derivative by at most $18\cdot10^9\cdot10^{-60}<10^{-48}$.

The polynomial $K_{f_0}$ has total degree at most $2(95+98)+1=387$, since it is obtained by integrating a polynomial to an affine endpoint. It has at most $388^2$ monomials, each bounded together with its indicated derivatives by $388^2$ on the square. Thus truncating the coefficients changes each kernel value or derivative by at most $388^4\cdot10^{-42}<3\cdot10^{-32}$. Combining this bound with the error of replacing $f$ by $f_0$ proves~\eqref{eq:kernel-error}.
\end{proof}

The polynomial kernel reduces the calculation to monomial integrals and a quadrature rule exact at the required degree.

\begin{proposition}\label{prop:cap}
For the specified polynomials, $C<B_*$.
\end{proposition}

\begin{proof}
Let $C_{\rm poly}$ be the resulting value when $K_f$ is replaced by $K_{\rm poly}$. To control the error, we first bound the weights in the four integrals. For the unperturbed integer polynomials and their derivatives, the sums of the absolute coefficients are less than $757$ and $4181$, respectively. The Legendre estimates in Lemma~\ref{lem:kernel-error} give sup norm bounds $1$ and $1+2\cdot9\cdot10=181$ for each perturbation basis polynomial and its derivative. Since the total absolute amplitude is less than one, the corresponding bounds for the perturbed polynomials are $758$ and $4362$. The two denominator arrays have absolute coefficient sums less than $8$ and $10$.

On the denominator triangle, $0\le z\le1$ and $0\le\upsilon\le r(z)\le1/2$. Hence $|2z-1|\le1$ and $2\upsilon\le1$. Each factor in $(z-\upsilon)(1-z-\upsilon)$ lies in $[0,1]$, and the partial $z$ derivative of the product is $1-2z$. The product and its derivative are therefore also bounded by one in absolute value. It follows that $\widetilde H,\widetilde H_2,\widetilde H_1$ have sup norm bounds $8,10,13$, with derivative bounds $88,70,106$, respectively. In the shared-coordinate term the evaluation points stay in the triangle because $\upsilon+v\le r(z)$.

Split $D_b$ and $D_a$ into their derivative and multiplication parts. Before expanding the polynomial weights, each resulting weight on either side is bounded by $30000$: the local integer weights are at most $4362$, the convolution weights are at most $4\cdot758$, the denominator weights satisfy the bounds just obtained, and the mark multipliers only reduce the bounds. The remaining covariance and shared-coordinate factors have modulus at most $4$. The first integral has at most $20$ pieces per side, the second has at most $3$ for each of the $5$ marks, and the last two have at most $4$ and $2$ per side, respectively. Hence there are at most $20^2+15^2+4^2+2^2<1000$ integrals, each on a domain of volume at most one. By~\eqref{eq:kernel-error},
\begin{equation}\label{eq:contraction-error}
 |C-C_{\rm poly}|\le1000\cdot4\cdot30000^2\cdot10^{-29}<10^{-12}.
\end{equation}

We calculate the rational coefficients of $K_{f_0}$ first on the axis $u=0$. Write the integral as the integral up to $1$ minus the strip removed by the moving endpoint. In that strip use $y=1-x$ and the beta integral $\int_0^h y^i(h-y)^j\,dy=h^{i+j+1}i!j!/(i+j+1)!$. Differentiating in $t$ and $u$ and combining the two integral terms as an $x$ derivative gives
\begin{equation}\label{eq:kernel-recurrence}
 (\partial_t+\partial_u)K_{f_0}=-f_0(\xi t)f_0(\xi u)-f_0(1-\xi t)f_0(1-\xi u).
\end{equation}
Indeed, the integrated $x$ derivative gives the upper endpoint product minus the lower one, and differentiating the moving endpoint gives twice the negative upper endpoint product. The coefficient identity in each degree then determines the remaining coefficients in that total-degree row successively from its axis coefficient. We truncate only after obtaining the coefficients.

To integrate against the weights, expand sums of shifts by the binomial formula and integrate monomials in the shift variables up to $z$, $r(z)$, or $r(z)-\upsilon$. In the shared-coordinate integrals use
\[
 \int_0^r \upsilon^i(r-\upsilon)^j\,d\upsilon=r^{i+j+1}\frac{i!j!}{(i+j+1)!}.
\]
On $[0,1/2]$ we have $r(z)=z$, so the resulting monomials can be integrated directly. On $[1/2,1]$, terms with a single limit use monomial integrals and the integrals $\mathcal I_{1/2}(k,n)=\int_0^{1/2}(1-x)^kx^n\,dx$. The initial value is $\mathcal I_{1/2}(0,n)=2^{-n-1}/(n+1)$, and integration by parts gives, for $k\ge1$,
\[
 \mathcal I_{1/2}(k,n)=\frac{2^{-k-n-1}+k \mathcal I_{1/2}(k-1,n+1)}{n+1}.
\]
The mixed terms on $[1/2,1]$ have degree at most $387+13+7+2=409$ after the inner integrations. Here $13$ and $7$ bound the total degrees of the convolution and denominator weights respectively, and the two affine-limit integrations increase degree by at most two. Use the $216$-point Gauss--Legendre rule with $z=3/4+x/4$. The rule is exact through degree $431$: division by $\mathcal P_{216}$ gives a quotient and a remainder each of degree at most $215$. The quotient term integrates to zero by orthogonality and vanishes at each node, while interpolation at the distinct nodes proves exactness for the remainder.

The enclosure in Appendix~\ref{app:moment} uses enclosing Gauss--Legendre nodes and weights and $384$-bit ball arithmetic. It gives
\begin{equation}\label{eq:moment-ball}
 \begin{split}
 C_{\rm poly}\in[&1169.313446992876741209245064272215069648876847406837030\\
 &{}\pm 4.35\cdot10^{-52}].
 \end{split}
\end{equation}
There is no quadrature remainder by the degree bound. Throughout this interval $B_*-10^{-12}-C_{\rm poly}>5.07\cdot10^{-7}$, and~\eqref{eq:contraction-error} now gives $C<B_*$.
\end{proof}

\subsection{The limiting traces}
We evaluate the limiting traces in Proposition~\ref{prop:rule} using the range of the points associated with each ordered word. Let $\mathfrak t_\infty$ be the trace functional given by the pairing rule. The formal letters $K_\infty$, $\mathcal F_\infty$, $\mathcal F_\infty^*$, $X_\infty$, $\mathcal E_{\mathfrak h,\infty}$ and $\mathcal M_{i,\infty}$ correspond respectively to $WK_1W$, $\mathcal F$, $\mathcal F^*$, $X_0$, $\mathcal E_{\mathfrak h}$ and $\mathcal M_i$ with their limiting restrictions. In a step from $x$ to $x+t$, the letter $\mathcal F_\infty$ adds the point $x-t$, the letter $\mathcal F_\infty^*$ adds $x+2t$, and $X_\infty$ adds both. The multiplier $\mathcal M_{i,\infty}$ inserts $x\pm i/16$ without taking a step. Each associated point must lie in $[0,1]$, and a step $\mathcal E_{\mathfrak h,\infty}$ further requires $|t|\le\mathfrak h$.

Write $\mathcal B_\infty,\mathcal Y_\infty,\mathcal J_\infty$ for the expressions obtained from $\mathcal B,\mathcal Y,\mathcal J$ by these substitutions and by replacing $G_0$ with $2I+K_\infty$. The archimedean term is $2I$ after taking the limits in height and in the smooth data and then letting $\alpha\uparrow1$. Set
\[
 \begin{aligned}
 y&\coloneqq\mathfrak t_\infty(\mathcal Y_\infty), &
 y_2&\coloneqq\mathfrak t_\infty(\mathcal Y_\infty^2),\\
 j&\coloneqq\mathfrak t_\infty(\mathcal J_\infty), &
 j_2&\coloneqq\mathfrak t_\infty(\mathcal J_\infty^2), &
 j_K&\coloneqq\mathfrak t_\infty(\mathcal J_\infty K_\infty).
 \end{aligned}
\]
In particular, $\mathfrak t_\infty(K_\infty)=0$, and $\mathfrak t_\infty(K_\infty^2)=\int_{-1}^1|t|(1-|t|)\,dt=1/3$. Centering cancels the scalar $2c$ in the variance. With $a_2\coloneqq c_2=0.464879099$ and $c\coloneqq c_{19}=-0.002699803$, the three trace limits are therefore
\begin{equation}\label{eq:trace-statistics}
 \kappa_1=2y-y_2,\qquad \kappa_2=a_2j+2c,\qquad
 \kappa_3=a_2^2(j_2-j^2)+2a_2cj_K+c^2/3.
\end{equation}

The five trace values lie in the intervals below. The endpoints are in units of $10^{-19}$, and each upper endpoint is one unit above its lower endpoint.
\begin{equation}\label{eq:trace-intervals}
\begin{array}{c|r}
 &\text{lower endpoint}\\\hline
 y&9403422458230671417\\
 y_2&9308105109861048269\\
 j&12792612855667408947\\
 j_2&16386233948243105753\\
 j_K&-82728365232020529
\end{array}
\end{equation}
The interval calculation uses the invariance of the range integrals under cyclic rotation and reversal with adjoints. We expand products by concatenating the words and group them under these two operations. Cyclic rotation translates all the points by a common amount. Reversal with adjoints also preserves the point list up to translation. For example, an $\mathcal F_\infty$ step from $x$ to $x+t$ has extra point $x-t$, and the reversed $\mathcal F_\infty^*$ step has extra point $(x+t)+2(-t)=x-t$. Both operations preserve the pairing measure. By Proposition~\ref{prop:rule}, the first step of pair $i$ has signed length $s_i$. For each pairing and fixed choice of the signs of the $s_i$, write $x_i=|s_i|$. Restrict each $x_i$ by the upper bounds from both paired letters, using $1$ if neither has a smaller bound. If $\Delta$ is the range of the associated affine forms in the $x_i$, the integral to evaluate has integrand $(1-\Delta)_+\prod_i x_i$.

In at most two variables, discard duplicate forms and partition by the highest and lowest forms. The inequalities specifying these extrema, together with their difference being at most one, cut out an interval or polygon. Ties between distinct forms occur on sets of measure zero. A fan of triangles decomposes each polygon. Three variables arise only from a product of two $\mathcal B_\infty^*K_\infty\mathcal B_\infty$ blocks. A term with six translation steps has neither multiplication letters nor caps shorter than one, so its forms are linear. Impose the inequalities from all point differences, discarding those dominated coordinatewise on the nonnegative orthant. On an active facet where a point difference equals one, solve for a coordinate with positive coefficient. The remaining inequalities cut out a polygon in the unit square of the other two coordinates. Triangulate each facet and cone its triangles to the origin. The facets meet only along boundaries of measure zero, and each nonzero ray in the domain reaches a bounding facet because the variables are all bounded by one.

The integrands on the resulting simplices are polynomial. Under affine substitution, a barycentric monomial with exponents $n_i$ integrates to $|\det|\prod_i n_i!/(d+\sum_i n_i)!$ in dimension $d$, by iterating the beta integral. Thus the integrals reduce to rational arithmetic. The full calculation in Appendix~\ref{app:traces} yields~\eqref{eq:trace-intervals}.

\subsection{The scalar inequalities and conclusion}
We now bound the three trace limits in the directions needed for the simple-zero inequality. Use subscripts $L,U$ for the interval endpoints in~\eqref{eq:trace-intervals}. Equation~\eqref{eq:trace-statistics} gives the outward bounds
\begin{align*}
 A_1&=2y_L-y_{2,U}\le\kappa_1,\qquad
 L_2=a_2j_L+2c\le\kappa_2\le a_2j_U+2c=B_2,\\
 L_3&=a_2^2(j_{2,L}-j_U^2)+2a_2cj_{K,U}+c^2/3\le\kappa_3,\\
 U_3&=a_2^2(j_{2,U}-j_L^2)+2a_2cj_{K,L}+c^2/3\ge\kappa_3.
\end{align*}
The signs $j_L>0$, $a_2>0$, and $c<0$ give the indicated directions, including those for the square and the mixed term in $\kappa_3$. The endpoints give $L_2,L_3>0$, $0<s_0<1/4$, $2/3\le v_0<1$, $c\le v_0$, and $D_*\coloneqq v_0+c-B_2>0$. The comparisons used below are
\begin{align}
 D_*^2-(1/(2s_0)-1)U_3&>6.24\cdot10^{-15},\label{eq:margin-square}\\
 A_1-1+\kappa-2s_0v_0(2-v_0)&>3.13\cdot10^{-12},\label{eq:margin-trace}\\
 \sum_{i=0}^{99}\frac{(R(1-\kappa))^i}{i!}-B_*&>5.76\cdot10^{-7}.\label{eq:margin-exp}
\end{align}
All three comparisons are rational and are given explicitly in Appendix~\ref{app:scalars}. The terms omitted from the exponential series in~\eqref{eq:margin-exp} are positive.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
At the length $M=(2T)^{2\xi}$, the two terms in the unnormalized bound of Theorem~\ref{thm:offdiag} have exponents $1/2+4\xi$ and $1/2+\theta+4\xi(1-2\theta)$, before adding $\varepsilon$. Their savings from exponent one are $1/2-4\xi=4\cdot10^{-10}$ and $(1-2\theta)(1/2-4\xi)=3.125\cdot10^{-10}$. The theorem applies to both pieces of the approximate functional equation because replacing the fixed polynomial weights preserves the coefficient types and the bounds on the reduced frequencies. Taking $\varepsilon=10^{-10}$ makes both off-diagonal errors uniformly $o(1)$ after division by $T$. The proof of Proposition~\ref{prop:main-term} evaluates the direct and reflected diagonals uniformly on the same bidisc, where $|a+b|\ge3R\xi/2$. Equation~\eqref{eq:kernel-reflection} gives $C$ as the resulting cutoff-free differentiated value.

Proposition~\ref{prop:cap} and the convergence in Section~\ref{sec:mollifier} allow us to fix an admissible smoothing with $C_{\mathfrak w}<B_*$. At this fixed cutoff width, deleting a neighborhood of $1-z-v=0$ ensures $1-z-v\ge\delta>0$ on the fractional support, and hence $m/\mathfrak q\ge M^\delta$. The cutoffs at each $v_p=0$ likewise put every denominator prime above a fixed power of $M$, so all are good primes for sufficiently large $T$. The shifted moment and its derivative bounds give the mean-square cap $B_*+o(1)$ for $G\psi$ on the shorter height interval. The same smoothing works for each sufficiently far fixed right abscissa, since the majorant's derivative bounds and mass are uniform in the unit collars. By~\eqref{eq:margin-exp}, $\exp(R(1-\kappa))>B_*$. Formula~\eqref{eq:levinson-final} therefore gives
\begin{equation}\label{eq:odd-dyadic}
 \liminf_{T\to\infty}\mathcal O/\mathcal N\ge1-\log B_*/R>\kappa.
\end{equation}

For the simple-zero count, $L_2>0$ and $D_*>0$ give $0<\kappa_2<v_0+c$. Since $0<s_0<1/4$ and $0<L_3\le\kappa_3\le U_3$, inequality~\eqref{eq:margin-square} gives
\[
 \sqrt{(1/(2s_0)-1)\kappa_3}<D_*\le v_0+c-\kappa_2.
\]
Consequently $m(s_0)=\kappa_2+\sqrt{(1/(2s_0)-1)\kappa_3}<v_0+c$. If the dyadic simple lower limit were at most $s_0$, the trace inequality in Section~\ref{sec:orbits}, with the odd-order lower bound~\eqref{eq:odd-dyadic}, would give
\[
 \kappa_1-1+\kappa\le 2s_0\bigl[v_0(2-v_0)-2(1-v_0)(v_0+c-m(s_0))\bigr].
\]
The correction on the right is nonpositive, whereas~\eqref{eq:margin-trace} and $A_1\le\kappa_1$ give $\kappa_1-1+\kappa>2s_0v_0(2-v_0)$. This contradiction proves $\liminf\mathcal S/\mathcal N>s_0$.

To pass from the dyadic bounds to cumulative bounds, choose in each case a number strictly between the corresponding bound in~\eqref{eq:main-proportions} and the dyadic lower limit. Passing to half-open dyadic intervals changes each count by at most $O_\pi(\log T)=o(\mathcal N)$, so the bound with the intermediate number holds on every such interval once its lower endpoint is sufficiently large. Sum over the disjoint dyadic intervals ending at $X$ and descending by successive factors of two until the lower endpoint is bounded. The omitted initial interval contains $O_\pi(1)$ zeros, so the intermediate number remains a lower bound for the cumulative lower limit. The same local zero bound permits undoing the fixed imaginary twist. Finally, each distinct odd-order zero contributes at least one to the count of all critical-line zeros with multiplicity.
\end{proof}

\appendix
\section{Certificate for the mean-square bound}\label{app:moment}
This appendix gives the coefficient recurrences and the interval calculation
for $C_{\rm poly}$ in Proposition~\ref{prop:cap}. All inputs from the
coefficient tables are exact rationals. The supplementary material provides
an executable form of the finite comparisons in the three appendices.

For a one-variable polynomial $p$, write
$\mathcal I(p)\coloneqq\sum_{i\ge0}[x^i]p/(i+1)$. Set
$e_i=[x^i]f_0(1+x)$, $\ell_i=[x^i]f_0(\xi x)$,
and $u_i=[x^i]f_0(1-\xi x)$, with coefficients outside the polynomial
ranges equal to zero. The exact axis coefficients $k_{d,0}$ of
$K_{f_0}$ are
\begin{align*}
 k_{d,0}&=\xi^{d-1}\bigl(\mathcal I(f_0 f_0^{(d)}/d!)-S_d\bigr),
 & S_0&=0,&
 S_d&=\frac1d\sum_{i=0}^{d-1}
      \frac{(-1)^i e_i e_{d-1-i}}{\binom{d-1}{i}}\quad(d\ge1).
\end{align*}
The term $S_d$ is the coefficient from the strip at the moving upper
endpoint, evaluated by the beta integral. Starting at $k_{d,0}$ and
using $i+j=d-1$ in order of increasing $j$, apply
\[
 k_{i,j+1}=-\frac{\ell_i\ell_j+u_i u_j+(i+1)k_{i+1,j}}{j+1},
\]
which is \eqref{eq:kernel-recurrence}. The degree is $387$. The untruncated
array is symmetric and satisfies
\[
 k_{0,0}=\mathcal I(f_0^2)/\xi,\qquad
 k_{1,0}=\mathcal I(f_0 f_0')-f_0(1)^2,\qquad
 k_{1,1}=\xi\mathcal I((f_0')^2).
\]
For the contraction put $b_{ij}=10^{-42}\operatorname{sgn}(k_{ij})
\lfloor10^{42}|k_{ij}|\rfloor$. With $\epsilon_t,\epsilon_u\in\{0,1\}$,
the kernel array used for a pair of weights is
\[
 b^{(\epsilon_t,\epsilon_u)}_{ij}
 =(-1)^{\epsilon_t+\epsilon_u}(i+1)^{\epsilon_t}(j+1)^{\epsilon_u}
 b_{i+\epsilon_t,j+\epsilon_u}.
\]
Here the first index records a multiplication by $a$ on the right and the
second a multiplication by $b$ on the left. This is the coefficient formula
for applying $(-\partial_t)^{\epsilon_t}(-\partial_u)^{\epsilon_u}$.

For each product in \eqref{eq:diagonal-kernel}, split $D_b A$ into $A_z$
and $bA$ and do the corresponding split on the right. A local term has
zero shift; a convolution term has a shift in the second coordinate on the
left; a denominator integral has a shift in the first. Interchange these
coordinates on the right. All polynomial weights are obtained by ordinary
multiplication, using $H(z-v)=\sum_i(-v)^iH^{(i)}(z)/i!$ for a convolution
weight and the binomial substitution for $\widetilde H_2(z,\upsilon+v)$.
The factors $(1-z)^j/j$, $(1-z)^4/24$, and the covariance coefficients are
exactly those of \eqref{eq:diagonal-kernel} and its defining formulas.

For clarity, consider a pair of weight monomials with powers $m,n$ in
the respective shift variables and product coefficient $p(z)$, leaving
any common-coordinate power $\upsilon^e$ separate. If both shifts lie in
the same kernel coordinate, replace its power $l$ by
$\sum_{i+j=l}\binom li v^i(v')^j$ in the two shift variables $v,v'$.
If the shifts lie in different coordinates, use the coefficient array
in the corresponding order. For a missing shift, set that shift to zero
and omit its monomial integration. These rules give coefficients of
$v^i(v')^j$ for the substituted kernel. Integrating the first variable up
to $\ell_v$ gives the factor $\ell_v^{i+m+1}/(i+m+1)$, and integrating the
second up to $\ell_{v'}$ gives the factor $\ell_{v'}^{j+n+1}/(j+n+1)$.
When the two limits agree, the result is a sum of powers $\ell_v^D$ with
polynomial coefficients in $z$. For a common denominator coordinate,
both limits are $r(z)-\upsilon$. Multiply by $\upsilon^e$, where $e$ now
includes the additional power $1$ or $3$ from the shared prime factor.
Integration in $\upsilon$ then gives
\[
 \upsilon^e(r(z)-\upsilon)^D\ 
 \longmapsto\ \frac{r(z)^{e+D+1}}{(e+D+1)\binom{e+D}{e}}.
\]
The two-prime contribution has the additional factor $1/12$.
On the lower half interval all nonlocal limits agree, with $r(z)=z$.
A power $z^h$ gives $2^{-h-1}/(h+1)$. On the upper half, a power $z^h$
gives $(1-2^{-h-1})/(h+1)$ and a monomial $z^h(1-z)^D$ gives
$\mathcal I_{1/2}(h,D)$ with the recurrence in Section~\ref{sec:final}.
One may group the polynomial coefficients in $z$ over the rationals
before carrying out these integrations.

The remaining terms have different upper limits $z$ and $1-z$ on the
upper half. Both shifts then occupy the same kernel coordinate. For this
coordinate let $k^{\mathrm{ax}}_\ell$ denote its degree-$\ell$ coefficient in the signed kernel
array, with the other coordinate set to zero. If $p_m(z)$ and $p'_n(z)$ are
the coefficients of the two weight polynomials in the shift variables,
the value at $z$ after integrating out those variables is the finite sum
\begin{equation}\label{eq:appendix-mixed}
 \sum_{i,j\ge0}\binom{i+j}{i}k^{\mathrm{ax}}_{i+j}
 \left(\sum_m\frac{p_m(z)z^{i+m+1}}{i+m+1}\right)
 \left(\sum_n\frac{p'_n(z)(1-z)^{j+n+1}}{j+n+1}\right).
\end{equation}
The degree is at most $409$, as in the proof of Proposition~\ref{prop:cap}.
If $x_h$ is the $h$th root of $\mathcal P_{216}$, in increasing order,
the contribution is the weighted sum of \eqref{eq:appendix-mixed} at
$z_h=(3+x_h)/4$ with weights
\[
 \lambda_h=\frac{1}{2(1-x_h^2)\mathcal P_{216}'(x_h)^2}.
\]
For example, the nodes can be isolated using the Legendre recurrence
$(n+1)\mathcal P_{n+1}=(2n+1)x\mathcal P_n-n\mathcal P_{n-1}$ with initial
polynomials $1,x$. The node and weight enclosures on $[-1,1]$, before the
affine change of variable and the division of the weights by four, have
radii less than $2.54\cdot10^{-116}$ and $3.97\cdot10^{-118}$, respectively.
Because the quadrature is exact through degree $431$, the enclosures need
only account for arithmetic errors.

Using $384$-bit enclosing arithmetic for the four contractions and their
sum gives the ball \eqref{eq:moment-ball}. Its upper endpoint plus
$10^{-12}$ is strictly below $1169.3134475$. In fact, the difference is
greater than $5.07\cdot10^{-7}$, as asserted in Proposition~\ref{prop:cap}.

\section{Certificate for the trace intervals}\label{app:traces}
This appendix gives the exact comparisons for the five intervals in
\eqref{eq:trace-intervals}. It uses the ordered-word rule of
Proposition~\ref{prop:rule} with the point restrictions in
Section~\ref{sec:final}.

For a formal polynomial $A$ in the limiting operators, let
$\coeff_{\mathtt{w}}(A)$ be its coefficient at the word $\mathtt{w}$. Write
$\mathtt{w}^*$ for the word in reverse order with every letter adjointed,
and let $\Orb(\mathtt{w})$ be the orbit generated by cyclic rotation and
adjoint. All words in an orbit have the same trace, so its weight is
$\sum_{\mathtt{w}'\in\Orb(\mathtt{w})}\coeff_{\mathtt{w}'}(A)$. Polynomial
multiplication concatenates words. Thus the coefficient at $\mathtt{w}'$ in a
product is the sum of the products of coefficients over all splits
$\mathtt{w}'=\mathtt{w}_1\mathtt{w}_2$. Apply this rule to
\[
 A\in\{\mathcal Y_\infty,\ \mathcal Y_\infty^2,\ \mathcal J_\infty,\
       \mathcal J_\infty^2,\ \mathcal J_\infty K_\infty\}.
\]
A word without translation letters has value $1-i/8$, where $i$ is the
largest multiplication index in the word, or zero if there is none.
An odd number of translation letters gives zero. To pair an even number,
pair the first unused translation letter in turn with each other unused
letter and apply the same rule to the remainder. For two, four, and six
translations this gives $1,3,15$ pairings, respectively. Sum over both
signs for the first step of each pair, taking the opposite sign for the
second step. The step cap is the smaller of the caps for the two letters.

For a fixed pairing with $d$ pairs and fixed signs, write $x_i$ for the
magnitude of the $i$th pair. Start at the zero affine form and update the
position by the signed $x_i$ at each translation. Record the old and new
positions and insert the extra points of Section~\ref{sec:final} at the
appropriate letters. The final form is zero. If $h_+$ and $h_-$ are the
extremal forms at $x$, the length of admissible starting positions is
$(1-h_+(x)+h_-(x))_+$. The quantity to integrate over the box of step caps
is this length times $x_1\cdots x_d$.

For $d=1,2$, remove duplicate forms. For each ordered pair $h_+,h_-$
of distinct forms, intersect the step-cap box with the half-spaces
\[
 h\le h_+,\qquad h_-\le h\quad\text{for each recorded form }h,\qquad
 h_+-h_-\le1.
\]
If $d=1$, a nonempty resulting interval $[a,b]$ with $h_+-h_-=\eta_0+\eta_1x$
contributes $(1-\eta_0)(b^2-a^2)/2-\eta_1(b^3-a^3)/3$. If $d=2$,
clip the cyclically ordered box vertices by each half-plane. For edge endpoints
$\mathbf v_-,\mathbf v_+$ on opposite sides with signed cut values
$f_-,f_+$, the retained portion ends at the intersection point
$(f_-\mathbf v_+-f_+\mathbf v_-)/(f_--f_+)$. Keep the vertices on the cut
and those satisfying the inequality. Triangulate the resulting polygon by joining one vertex to
the nonincident edges.

For $d=3$ the step caps are all one and the recorded forms are linear.
For each ordered pair of recorded forms $h,h'$, take the exact coefficient
vector $r$ defined by $h(x)-h'(x)=r\cdot x$. The admissible range of the
forms is at most one if and only if all these vectors satisfy $r\cdot x\le1$.
Since $x$ is coordinatewise nonnegative, the inequality is redundant if
$r$ has no positive component or if $r$ is dominated coordinatewise by
another vector. Discard such vectors and denote the remaining set by
$\mathcal R_{\mathrm{fac}}$. For $r\in\mathcal R_{\mathrm{fac}}$, choose a
coordinate $i$ at which $r$ attains its largest component, so that $r_i>0$.
Write $\widehat r$ for the two coordinates complementary to $i$. On $r\cdot x=1$, project onto those two coordinates and clip the
unit square by
\[
 \widehat r\cdot\widehat x\le1,
 \qquad (r_i\widehat s-s_i\widehat r)\cdot\widehat x\le r_i-s_i
       \quad(s\in\mathcal R_{\mathrm{fac}}\setminus\{r\}).
\]
These inequalities impose $x_i\ge0$ and $s\cdot x\le1$ after lifting by
$x_i=(1-\widehat r\cdot\widehat x)/r_i$. The bounds $x_j\le1$ also follow
from the point differences at the individual steps. Triangulate the
polygon, lift the triangles to the facet, and join each lifted triangle
to the origin. Coordinate-plane faces have zero volume when joined to
the origin, and the remaining facets give all the required pieces.

For a resulting simplex with vertices $q_0,\dots,q_d$, let $g_i$ be the
value of the admissible length at $q_i$. These values are
$1-h_+(q_i)+h_-(q_i)$ in dimension two and $(1,0,0,0)$ for the tetrahedra.
The contribution is the rational number
\[
 \frac{|\det(q_1-q_0,\dots,q_d-q_0)|}{(2d+1)!}
 \sum_{i_0,\dots,i_d=0}^d
     g_{i_0}\prod_{k=1}^d(q_{i_k})_k
     \prod_{j=0}^d\bigl(\#\{k: i_k=j\}\bigr)! .
\]
Indeed, in barycentric coordinates the length and each of the $d$ step
magnitudes is linear, so their product expands into monomials of degree
$d+1$. The beta integral gives the displayed factorials term by term.
Degenerate simplices contribute zero.

As checks on the normalization, the empty word has value $1$ and the
values at $K_\infty^2$, $\mathcal F_\infty^*\mathcal F_\infty$,
$\mathcal F_\infty^2$, and $X_\infty^2$ are respectively
$1/3,1/12,1/27,1/27$. The pairing calculation is also invariant under
rotation and adjoint for the words
$\mathcal F_\infty^* K_\infty\mathcal F_\infty X_\infty K_\infty\mathcal F_\infty$
and $\mathcal F_\infty^* K_\infty\mathcal F_\infty\mathcal M_{1,\infty}$.
Summing the rational contributions with the word coefficients and taking
floors gives
\[
\begin{array}{c|r}
 A & \lfloor 10^{19}\mathfrak t_\infty(A)\rfloor\\\hline
 \mathcal Y_\infty   & 9403422458230671417\\
 \mathcal Y_\infty^2 & 9308105109861048269\\
 \mathcal J_\infty   & 12792612855667408947\\
 \mathcal J_\infty^2 & 16386233948243105753\\
 \mathcal J_\infty K_\infty & -82728365232020529
\end{array}
\]
Equivalently, if $N/D$ is the resulting trace fraction with $D>0$ and
$m$ is the displayed integer, the exact comparisons are
$mD\le10^{19}N<(m+1)D$. These give \eqref{eq:trace-intervals}.

\section{Certificate for the scalar comparisons}\label{app:scalars}
This appendix verifies the signs and strict comparisons used in the proof
of Theorem~\ref{thm:main}. We use the exact parameters from
Section~\ref{sec:final} and the endpoints in \eqref{eq:trace-intervals},
with each upper endpoint obtained by adding $10^{-19}$.

The lower bound for $2y-y_2$ uses $y_L$ and $y_{2,U}$. The mean
$a_2j+2c$ increases with $j$. The variance expression increases with
$j_2$ and decreases with both $j$ and $j_K$, since $a_2>0$, $j_L>0$,
and $c<0$. Using these monotonicities in
\eqref{eq:trace-statistics} gives $A_1,L_2,B_2,L_3,U_3$ as defined in
Section~\ref{sec:final}. Direct comparison of the rational parameters gives
$0<s_0<1/4$, $2/3\le v_0<1$, and $c\le v_0$. The sign $D_*>0$
allows the lower bound $v_0+c-\kappa_2\ge D_*$ to be squared, while the
factor $1/(2s_0)-1$ multiplying $U_3$ is positive.

For the exponential, direct substitution gives $a_*\coloneqq R(1-\kappa)>0$.
Let $\mathsf e_0=1$ and $\mathsf e_i=a_*\mathsf e_{i-1}/i$ for $1\le i\le99$.
These are the first one hundred terms of the Taylor series for $e^{a_*}$.
Every omitted term is positive, so $\sum_{i=0}^{99}\mathsf e_i$ is a strict lower bound for $e^{a_*}$.

The following rational comparisons use a common positive denominator for
each row. In each row the scaled expression is strictly between the stated
integer and its successor.
\[
\begin{array}{l|r|r}
 \text{expression} & \text{scale} & \text{lower integer}\\\hline
 L_2 & 10^3 &589\\
 L_3 & 10^5 &48\\
 D_* & 10^3 &101\\
 D_*^2-(1/(2s_0)-1)U_3 &10^{17}&624\\
 A_1-1+\kappa-2s_0v_0(2-v_0) &10^{14}&313\\
 \sum_{i=0}^{99}\mathsf e_i-B_* &10^9&576
\end{array}
\]
For a fraction $N/D$ with $D>0$, the check at scale $S$ and lower integer
$m$ is $mD<SN<(m+1)D$. The first three rows give the needed positivity;
the remaining rows give \eqref{eq:margin-square}--\eqref{eq:margin-exp}.

\end{document}